\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=-1\fi
\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage{graphicx,array,bm,placeins}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={No Passive Line of Surface Forces Can Fully Stop a Rayleigh Wave on Ordinary Rock, but Adding a Rocking Moment Can},
  pdfauthor={Dave Goel}
}

\newtheorem*{namedthm}{\namedthmname}
\newenvironment{numberedthm}[2][]{%
  \def\namedthmname{Theorem~#2}%
  \if\relax\detokenize{#1}\relax
    \begin{namedthm}%
  \else
    \begin{namedthm}[#1]%
  \fi
}{\end{namedthm}}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}{Corollary}[section]
\newtheorem{proposition}{Proposition}[section]
\theoremstyle{definition}
\newtheorem{remark}{Remark}[section]
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Two wave speeds in elastic solids]{No Passive Line of Surface Forces Can Fully Stop a Rayleigh Wave on Ordinary Rock, but Adding a Rocking Moment Can}
\author{Dave Goel}

\newcommand{\ReH}{\operatorname{Re}_H}
\newcommand{\ImH}{\operatorname{Im}_H}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\sym}{\operatorname{sym}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\stat}{\mathrm{stat}}
\newcommand{\ext}{\mathrm{ext}}
\newcommand{\abs}{\mathrm{abs}}
\newcommand{\rad}{\mathrm{rad}}
\newcommand{\scatt}{\mathrm{sc}}
\newcommand{\inc}{\mathrm{inc}}
\newcommand{\bulk}{\mathrm{bulk}}
\newcommand{\head}{\mathrm{head}}
\newcommand{\dev}{\mathrm{dev}}
\newcommand{\iso}{\mathrm{iso}}
\newcommand{\rot}{\mathrm{rot}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\RR}{\mathbb{R}}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://github.com/david44hello/paper_two_wave_speeds_in_elastic_solids/tree/v1}{December 28, 2026, 08:45 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/BQMGJ.XFBCQ}{mathpreprints.org/BQMGJ.XFBCQ}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Every isotropic elastic solid carries two kinds of bulk waves, fast pressure waves (P) and slower shear waves (S), with speeds $c_P>c_S$. For acoustic and electromagnetic waves, which have a single speed, causality, passivity, and reciprocity are known to limit scattering and absorption. We prove what such limits become when there are two speeds. (1)~In plane strain, a thin line barrier on the surface of a half-space that is passive and reciprocal and acts only through vertical and horizontal forces cannot fully stop a Rayleigh wave if the Poisson ratio $\nu$ exceeds $\nu_c\approx-0.096$. At $\nu=1/4$, a typical value for rock, at least $8.04$ percent of the wave energy passes. If the barrier can also exert a rocking moment, zero transmission becomes possible at $\nu=1/4$. The proof uses a closed form of Lamb's radiation integrals. (2)~For P-waves, the extinction cross section of a freely embedded obstacle, divided by the square of the frequency and integrated over all frequencies, is fixed by the static inertia and stiffness contrast, provided that no signal inside the obstacle is faster than $c_P$. For S-waves this argument breaks down, because converted P-waves can run ahead of the incident wave. We prove a phase-shifted rule for the forward scattering amplitude that replaces it. (3)~Averaged over directions and polarizations, a reciprocal obstacle converts P to S exactly $2(c_P/c_S)^2$ times as strongly as S to P. This law is classical for ordinary scatterers. We extend it to obstacles with Willis coupling, where stress also depends on velocity, and momentum on strain. (4)~For scatterers much smaller than the wavelength, the radiation of shear waves lowers the largest possible Willis coupling between force and volume change by the factor $(1+2c_P^3/c_S^3)^{-1/2}$ relative to a fluid with the same density and the same $c_P$. (5)~In a homogenized passive, causal, and reciprocal Willis medium whose coupling vanishes at very low and very high frequencies, there is no coupling at any frequency unless both the stiffness and the mass density depend on frequency. Our numerical computations agree with these results, and we evaluate the bounds for published parameters of rocks and of the Earth's interior.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/BQMGJ.XFBCQ}{mathpreprints.org/BQMGJ.XFBCQ} and \href{https://github.com/david44hello/paper_two_wave_speeds_in_elastic_solids/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-28, 08:45 UTC} --- v1: \href{https://github.com/david44hello/paper_two_wave_speeds_in_elastic_solids/tree/v1}{GitHub}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_two_wave_speeds_in_elastic_solids/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

\suppressfloats[t]
\begin{table}[t]
\centering
\caption{What was known, and what this paper proves. The exact hypotheses stand in the theorems.}
\label{tab:known_new}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.13\textwidth}>{\raggedright\arraybackslash}p{0.35\textwidth}>{\raggedright\arraybackslash}p{0.45\textwidth}@{}}
\toprule
Question & Known before & Proved here \\
\midrule
Barriers for Rayleigh waves &
At $\nu=1/4$ a vertical point source on a half-space sends $67.4$ percent of its power into the Rayleigh wave~\cite{miller1955} &
Closed form of the Rayleigh fractions in plane strain; sharp lower bound for the transmission of force-only line barriers, with the threshold $\nu_c\approx-0.096$; their reflectance is at most $\eta_z(\nu)^2$; zero transmission possible at $\nu=1/4$ with a rocking moment; leakage into the interior for every finite width (Lemma~\ref{lem:lamb_cauchy}, Theorems~4A--4D, Corollary~\ref{cor:4E}) \\ \addlinespace
Extinction over all frequencies &
Sum rules for one wave speed~\cite{purcell1969,sohl2007,norris2015,qu2026}, with a correction in acoustics when waves inside the obstacle outrun the incident wave~\cite{norris2015}; optical theorem for elastic waves~\cite{tan1976} &
Sum rule for P-waves in three dimensions; for S-waves, bounds for how far the precursor runs ahead, a phase-shifted sum rule, and a conditional formula for the error of the unshifted one; the unshifted rule for shear waves polarized along an infinite cylinder (Theorems~1A and~1B, Proposition~\ref{prop:1C}) \\ \addlinespace
Conversion between P and S &
The factor $2\kappa^2$ for ordinary scatterers~\cite{aki1992,korneev1996,papanicolaou1996,margerin2013}; bounds from the material volume in electromagnetism~\cite{kuang2020,molesky2020,chao2022} &
The factor $2\kappa^2$ for all bounded passive reciprocal obstacles with Willis coupling; joint bounds for conversion and absorption in each partial wave or in finitely many P-channels, sharp among scattering matrices; a finite bound when the material is lossy in every channel, and divergence of a restricted dual bound when an active force channel is lossless (Theorems~2A and~2B) \\ \addlinespace
Small scatterers &
Largest Willis coupling in a fluid~\cite{quan2018}, and an acoustic scatterer that reaches it~\cite{melnikov2019} &
A sharp joint bound for the coupling of force to volume change, shear, and rotation; the factor $(1+2\kappa^3)^{-1/2}$ relative to a fluid; the largest difference in absorption between opposite directions (Theorem~3) \\ \addlinespace
Homogenized Willis media &
Conditions from passivity and causality~\cite{srivastava2015,muhlestein2016}; Herglotz form of the coupled Willis tensor and the order of its dispersion relations~\cite{khodavirdi2022}; no coupling in long-wavelength media that are lossless at every frequency~\cite{pernas2020principles} &
Two matrix inequalities that bound the low-frequency slope of the coupling by the dispersion of stiffness and density, each under its own moment condition; no coupling unless both stiffness and density are dispersive (Theorem~5) \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig4_rayleigh_metabarrier_auxetic.pdf}
\caption{What a passive line barrier can do to a Rayleigh wave. (a)~Barriers that act only through forces, on a half-space with Poisson ratio $\nu$: the sum $\eta_z+\eta_x$ of the two Rayleigh fractions (blue), the largest possible reflectance $\eta_z^2$ (orange), and the smallest possible transmittance (black). Zero transmission is possible only in the shaded range $\nu\le\nu_c\approx-0.096$. The symbols show the smallest transmittance for published parameters of intact rocks \cite{wanniarachchi2017_data} and of granite, untreated (GR025) or heated to $550$ and $800\,^\circ$C (GR550, GR800) \cite{popoola2025,popoola2024_data}, each treated as an isotropic solid. (b)~Barriers of finite width $w$ at $\nu=1/4$, with $k_R$ the wavenumber of the Rayleigh wave: the largest fraction of the radiated power that can go into Rayleigh waves when each component of the surface traction is a polynomial of degree at most $0$ (blue), $1$ (orange), or $5$ (green). By Theorem~4D it is always below $1$.}
\label{fig:thm4}
\end{figure}

An elastic solid carries two kinds of waves through its interior. In pressure waves (P) the material moves along the direction of travel, and in shear waves (S) it moves across it. In an isotropic solid with Poisson ratio $\nu\in(-1,1/2)$ the ratio of their speeds is
\begin{equation}
\kappa := \frac{c_P}{c_S} = \sqrt{\frac{2(1-\nu)}{1-2\nu}} \in \left(\frac{2}{\sqrt{3}},\,\infty\right),
\label{eq:kappa_range}
\end{equation}
so P-waves are always faster. When a wave meets an obstacle or a free surface, each kind can turn into the other. A free surface also guides the Rayleigh wave, which is slower than both \cite{lamb1904,miller1955,achenbach2003}.

For acoustic and electromagnetic waves, which have a single speed, three basic principles limit what an object can do to a wave: causality, passivity (the object creates no energy), and reciprocity. They give sum rules for the extinction over all frequencies \cite{purcell1969,sohl2007,norris2015,qu2026}, upper bounds for scattering and absorption at one frequency \cite{kuang2020,molesky2020,chao2022}, and a largest possible Willis coupling of a small acoustic scatterer \cite{quan2018,melnikov2019}. Willis coupling means that stress depends also on velocity, and momentum also on strain \cite{willis1981,milton2007}. This paper asks what such limits become in elastic solids, where there are two speeds and each kind of wave can turn into the other. Table~\ref{tab:known_new} shows what was known and what we prove.

\paragraph{Barriers for Rayleigh waves.} Arrays of boreholes \cite{brule2014}, trees \cite{colombi2016}, and resonators \cite{colquitt2017,chaplain2020} at the surface have been studied as a way to block or redirect Rayleigh waves. We consider the plane-strain model of such a barrier: a line of passive, reciprocal scatterers, thin compared with the wavelength, that acts on the surface through a vertical and a horizontal force. To stop the wave, the barrier must send out a Rayleigh wave that cancels the incident one behind the line. However, a force on the surface never radiates a Rayleigh wave alone. Only a fraction $\eta_z(\nu)$ of the power of a vertical line force, and a fraction $\eta_x(\nu)$ of the power of a horizontal one, goes into Rayleigh waves. The rest goes into the interior as P- and S-waves. We prove that the transmission amplitude $T$ of every such barrier satisfies
\[
|T|\;\ge\;\max\bigl(0,\;1-\eta_z(\nu)-\eta_x(\nu)\bigr),
\]
and that this bound is sharp. At $\nu=1/4$ the fractions are $\eta_z\approx0.4893$ and $\eta_x\approx0.2271$, so at least $|T|^2\approx8.04$ percent of the energy passes, whatever the force response of the barrier. The sum $\eta_z+\eta_x$ decreases with $\nu$ and equals $1$ at exactly one value, $\nu_c\approx-0.096$. Forces alone can therefore block the wave completely only on solids with $\nu\le\nu_c$, which are auxetic, that is, have a negative Poisson ratio (Theorems~4A--4C and Figure~\ref{fig:thm4}(a)). The way out is another kind of contact. At $\nu=1/4$, a rocking moment radiates about $77$ percent of its power into Rayleigh waves. A barrier with a vertical force and a rocking moment then has $0.489+0.772>1$, and zero transmission becomes possible (Corollary~\ref{cor:4E}). This means that a passive reciprocal response with $T=0$ exists. We do not design a structure that has it. One limit remains for every barrier of finite width: whenever it exerts a nonzero traction on the surface, some power leaks into the interior (Theorem~4D).

\paragraph{Extinction over all frequencies.} Extinction is the power that an obstacle takes out of the incident wave, by scattering and by absorption. For an incident P-wave we prove that the extinction cross section $\sigma_\ext^{(P)}(\omega)$, integrated with the weight $\omega^{-2}$ over all frequencies, depends only on two static quantities, the inertia contrast and the elastic polarizability of the obstacle. This holds, under regularity conditions at low and high frequency, for obstacles that are free to move with the host and in which no signal travels faster than $c_P$. Since extinction is never negative, a passive obstacle whose static contrast gives the integral a negative value must carry signals faster than $c_P$. A stiff inclusion with the density of the host is an example (Theorem~1A). For S-waves the usual proof fails. Part of an incident S-wave turns into a P-wave, which can travel around a cavity and arrive ahead of the undisturbed S-wave. We bound this advance, for spherical cavities by the shortest path outside the sphere, and we prove a phase-shifted sum rule for the forward scattering amplitude that holds for S-waves (Theorem~1B). It involves the real part of the amplitude as well as the extinction.

\paragraph{Conversion.} For ordinary scatterers, the average cross section for conversion from P to S is $2\kappa^2$ times the one for conversion from S to P \cite{aki1992,korneev1996,papanicolaou1996,margerin2013}. The factor $2$ counts the two polarizations of the S-wave, and $\kappa^2$ comes from its shorter wavelength. We extend this law to every bounded, passive, reciprocal obstacle with Willis coupling. We also prove joint bounds for conversion and absorption in each partial wave, or in any finite set of P-channels (Theorem~2A). Theorem~2B studies bounds that depend only on the material and on the region that it fills. They are finite when the material is lossy in every channel. When an active force channel is lossless, the dual bound with energy conservation as its only constraint, restricted to multipliers above a natural threshold, grows without limit as more partial waves are included.

\paragraph{Small scatterers.} A scatterer much smaller than the wavelength responds to twelve numbers: three components of displacement, six of strain, and three of rotation. Its response is limited because it must also radiate. In a solid it radiates S-waves in addition to P-waves, and this costs more than the P-waves alone. The largest possible coupling between force and volume change is therefore smaller than in a fluid with the same density and the same $c_P$, by the factor $(1+2\kappa^3)^{-1/2}$, about $0.30$ at $\nu=1/4$. Theorem~3 gives the joint limit for all couplings between force and strain or rotation. It is sharp among all passive reciprocal $12\times12$ response matrices. We do not construct a physical object that reaches it.

\paragraph{Homogenized Willis media.} The last result needs no surrounding solid. It concerns the effective stiffness $\mathbf{C}(\omega)$, mass density $\boldsymbol{\rho}(\omega)$, and Willis coupling $\mathbf{S}(\omega)$ of a homogeneous medium that is passive, causal, and reciprocal. We assume that the coupling vanishes in the limits of low and high frequency. If the losses in stiffness or in density vanish fast enough at low frequency, the slope of the coupling at zero frequency is bounded by how much stiffness and density vary with frequency. Without any condition on the losses, the coupling is zero at all frequencies if either the stiffness or the density is constant (Theorem~5).

\paragraph{Method.} Two arguments recur. The first is an energy balance: what a passive object takes from the incident wave is at least what it radiates. In a suitable basis this says that a scattering matrix has norm at most $1$, and the sharp bounds follow by linear algebra. Two speeds enter through the weights of the P-, S-, and Rayleigh channels. The second is analyticity: a causal passive response extends to the upper half-plane of complex frequencies, where contour integrals and the Herglotz representation apply.

Sections~\ref{sec:thm1} to~\ref{sec:thm5} state the results, Section~\ref{sec:discussion} discusses their scope and what remains open, and Appendix~\ref{app:proofs} contains the proofs. Appendix~\ref{sec:verification} reports numerical computations, evaluates the bounds for published parameters of rocks and of the Earth's interior, and compares published attenuation data with related quantities. These data are not a test of the theorems: none of them measures a Willis tensor or the full scattering of an obstacle.

\subsection{Earlier work}
\label{sec:earlier}

\emph{Extinction.} Purcell \cite{purcell1969} and Sohl, Gustafsson, and Kristensson \cite{sohl2007} derived sum rules for the extinction of electromagnetic waves. Norris \cite{norris2015} treated acoustics, including the correction that is needed when waves inside the obstacle are faster than those outside, and Qu et al.\ \cite{qu2026} a one-dimensional acoustic sum rule. For elastic waves we use the optical theorem of Tan \cite{tan1976}, the scattering theory of \cite{ying1956,einspruch1960,waterman1976}, and Eshelby's solution for inclusions \cite{eshelby1957}. In an elastic solid the faster wave is present in the host itself, so that even an empty cavity may cause a precursor.

\emph{Conversion.} The factor $2\kappa^2$ is due to Aki \cite{aki1992}, Korneev and Johnson \cite{korneev1996}, Papanicolaou, Ryzhik, and Keller \cite{papanicolaou1996}, and Margerin \cite{margerin2013}. New here are the extension to Willis obstacles and the joint bounds for conversion and absorption. The bounds from the material volume follow the method of Kuang, Zhang, and Miller \cite{kuang2020}, Molesky et al.\ \cite{molesky2020}, and Chao et al.\ \cite{chao2022} for Maxwell's equations.

\emph{Willis coupling.} It goes back to Willis \cite{willis1981} and Milton and Willis \cite{milton2007}; see also \cite{norris2011,sieck2017,pernas2020,muhafra2023}. Quan et al.\ \cite{quan2018} found the largest coupling of an acoustic scatterer, and Melnikov et al.\ \cite{melnikov2019} reached it in an experiment. In a solid, strain also has a shear part, and chiral structures can couple force to rotation \cite{frenzel2017}. Srivastava \cite{srivastava2015} and Muhlestein et al.\ \cite{muhlestein2016} derived conditions on Willis media from passivity and causality. Khodavirdi and Srivastava \cite{khodavirdi2022} showed that the coupled Willis tensor leads to a Herglotz matrix, and found the order of the dispersion relations that follow from passivity alone. Pernas-Salom\'on and Shmuel \cite{pernas2020principles} studied media that also couple to electric fields. They concluded from the dispersion relations that the Willis coupling vanishes in long-wavelength media that are lossless at every frequency. Theorem~5 goes farther: under our conditions at low and high frequency, the coupling already vanishes when only one of stiffness and density is constant, and the other may be lossy. Lossless media with resonances are no contradiction. Their stiffness and density vary with frequency, and they can have a coupling, as the cells in Theorem~5(6) show. We also derive inequalities between the spectral moments. For the matrix representation we use Gesztesy and Tsekanovskii \cite{gesztesy2000}.

\emph{Rayleigh waves.} Lamb \cite{lamb1904} solved the problem of a force on a half-space, and Miller and Pursey \cite{miller1955} computed how the power of a vertical source divides between the waves at $\nu=1/4$. Our Theorem~4 needs the same division in plane strain, for vertical and horizontal line forces and for all $\nu$.

\subsection{Standing Conventions}
\label{sec:conventions}
Throughout, we adopt the time-harmonic factor $e^{-i\omega t}$ ($\omega > 0$) with analytic continuation to the upper half-plane $\CC_+ := \{\omega \in \CC : \operatorname{Im}\omega > 0\}$ and unitary-phase Fourier pair $\hat{f}(\omega) = \int_{-\infty}^\infty f(t)e^{+i\omega t}\,dt$, $f(t) = (2\pi)^{-1}\int_{-\infty}^\infty \hat{f}(\omega)e^{-i\omega t}\,d\omega$ (so causal distributions supported on $[0,\infty)$ are analytic in $\CC_+$). Spatial Fourier transforms use $\hat{\mathbf{g}}(\mathbf{k}) = \int_{\RR^3}\mathbf{g}(\mathbf{x})e^{-i\mathbf{k}\cdot\mathbf{x}}\,d^3x$ (and in 2D, $\hat{\mathbf{t}}(k_x) = \int_{-\infty}^\infty \mathbf{t}(x)e^{-i k_x x}\,dx$). Velocity, symmetric strain, and infinitesimal rotation are $\mathbf{v} = -i\omega\mathbf{u}$, $\boldsymbol{\varepsilon} = \sym(\nabla\mathbf{u})$, and $\boldsymbol{\theta} = \frac{1}{2}\nabla\times\mathbf{u}$. For any square matrix $\mathbf{A}$, its Hermitian real and imaginary parts are $\ReH(\mathbf{A}) := (\mathbf{A}+\mathbf{A}^\dagger)/2$ and $\ImH(\mathbf{A}) := (\mathbf{A}-\mathbf{A}^\dagger)/(2i)$. The isotropic host has mass density $\rho_0 > 0$, stiffness tensor $\mathbf{C}_0$, Lam\'e moduli $(\lambda_0,\mu_0)$ with $K_0 = \lambda_0 + \frac{2}{3}\mu_0 > 0$ and $\mu_0 > 0$, speeds $c_P = \sqrt{(\lambda_0+2\mu_0)/\rho_0}$ and $c_S = \sqrt{\mu_0/\rho_0}$, wavenumbers $k_P = \omega/c_P$ and $k_S = \omega/c_S = \kappa k_P$, and outgoing Green's dyadic $\mathbf{G}(\mathbf{x};\omega)$ solving $-\nabla\cdot(\mathbf{C}_0:\nabla\mathbf{G}) - \rho_0\omega^2\mathbf{G} = \delta(\mathbf{x})\mathbf{I}_3$ under the Kupradze radiation condition \cite{tan1976,achenbach2003}:
\begin{equation}
\hat{G}_{ij}(\mathbf{k};\omega) = \frac{1}{\rho_0}\left[\frac{\hat{k}_i\hat{k}_j}{c_P^2 k^2 - (\omega + i0^+)^2} + \frac{\delta_{ij} - \hat{k}_i\hat{k}_j}{c_S^2 k^2 - (\omega + i0^+)^2}\right].
\label{eq:green_k}
\end{equation}
For incident plane waves $\mathbf{u}_P^\inc = u_0\hat{\mathbf{k}}e^{i k_P \hat{\mathbf{k}}\cdot\mathbf{x}}$ and $\mathbf{u}_S^\inc = u_0\hat{\mathbf{e}}e^{i k_S \hat{\mathbf{k}}\cdot\mathbf{x}}$ ($\hat{\mathbf{e}}\perp\hat{\mathbf{k}}$), the far-field scattered displacement reads $\mathbf{u}^\scatt(\mathbf{x}) = u_0[r^{-1}e^{i k_P r}\mathbf{f}_P(\hat{\mathbf{r}}) + r^{-1}e^{i k_S r}\mathbf{f}_S(\hat{\mathbf{r}})] + O(r^{-2})$ ($\mathbf{f}_P \parallel \hat{\mathbf{r}}$, $\mathbf{f}_S \perp \hat{\mathbf{r}}$). By Tan's 3D elastodynamic optical theorem \cite{tan1976},
\begin{align}
\sigma_\ext^{(P)} &= \sigma_{P\to P} + \sigma_{P\to S} + \sigma_\abs^{(P)} = \frac{4\pi}{k_P}\operatorname{Im}\!\left[\hat{\mathbf{k}}\cdot\mathbf{f}_{PP}(\hat{\mathbf{k}};\omega)\right], \nonumber\\
\sigma_\ext^{(S)} &= \sigma_{S\to P} + \sigma_{S\to S} + \sigma_\abs^{(S)} = \frac{4\pi}{k_S}\operatorname{Im}\!\left[\hat{\mathbf{e}}\cdot\mathbf{f}_{SS}(\hat{\mathbf{k}};\omega)\right],
\label{eq:optical_theorem}
\end{align}
with flux-weighted mode-conversion cross sections $\sigma_{P\to S} = (c_S/c_P)\int_{S^2}|\mathbf{f}_{SP}|^2\,d\Omega$ and $\sigma_{S\to P} = (c_P/c_S)\int_{S^2}|\mathbf{f}_{PS}|^2\,d\Omega$.

For first-gradient and homogenized tensors, we fix the real orthonormal $SO(3)$-irreducible Mandel basis $\{\mathbf{E}_0, \mathbf{E}_1, \dots, \mathbf{E}_5\}$ on $\mathrm{Sym}(\CC^3)$ under the Frobenius inner product $\langle \mathbf{A}, \mathbf{B}\rangle_F = A_{ij}^* B_{ij}$, with $\mathbf{E}_0 = \frac{1}{\sqrt{3}}\mathbf{I}_3$ ($e_0 = \frac{1}{\sqrt{3}}\tr\boldsymbol{\varepsilon}$) and five orthonormal traceless deviatoric tensors $\mathbf{E}_1,\dots,\mathbf{E}_5$ ($\mathbf{e}_\dev \in \CC^5$). In Section~\ref{sec:thm3}, an induced couple torque $\mathbf{N}$ enters the equivalent body force $\mathbf{f}_{\mathrm{ind}} = \mathbf{F}\delta - \nabla\cdot(\mathbf{M}^{\mathrm{tot}}\delta)$ with antisymmetric moment density $M_{ij}^{\mathrm{anti}} = -\frac{1}{2}\epsilon_{ijk}N_k$, so that $\int \mathbf{u}^\dagger\mathbf{f}_{\mathrm{ind}}\,dV = \mathbf{u}^\dagger\mathbf{F} + \boldsymbol{\varepsilon}^\dagger:\mathbf{M}^{\mathrm{sym}} + \boldsymbol{\theta}^\dagger\mathbf{N}$ with positive work conjugate $(\boldsymbol{\theta},\mathbf{N})$. In Section~\ref{sec:thm4}, on the elastic half-space $z \le 0$ ($+z$ upward outward normal) with $e^{-i\omega t}$ and $\hat{\mathbf{t}}(k_x) = \int_{-\infty}^\infty \mathbf{t}(x)e^{-ik_x x}\,dx$, right-going ($+x$) and left-going ($-x$) 2D Rayleigh surface waves at $z=0$ carry retrograde elliptical surface displacement $(u_z, u_x) \propto (1, \mp i\chi_R)e^{\pm i k_R x}$ ($\chi_R := \sqrt{\gamma_S(s_R)/\gamma_P(s_R)} > 0$, e.g.\ $u_x/u_z = -0.681250i$ at $\nu=0.25$ for $+x$), fixing the phase convention $\mathbf{c}_\pm = (\sqrt{\eta_z/2}, \mp i\sqrt{\eta_x/2})^T$ in \eqref{eq:thm4_SR}.

\subsection{Overview of the Five Main Theorems}
Table~\ref{tab:overview} provides a scope summary of our five main theorem groups. Their complete hypotheses and statements are in Sections~\ref{sec:thm1}--\ref{sec:thm5}, and the proofs are in Appendix~\ref{app:proofs}.

\begin{table}[t]
\centering
\caption{Scope summary of the five main theorem groups, key constants, and verification context (see Sections~\ref{sec:thm1}--\ref{sec:thm5} for full regularity and endpoint hypotheses).}
\label{tab:overview}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{1.6cm}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{5.2cm}>{\raggedright\arraybackslash}p{3.5cm}@{}}
\toprule
\textbf{Result} & \textbf{Physical Bound \& Scope} & \textbf{Exact Formula / Key Constant} & \textbf{Numerical / Data Context} \\
\midrule
\textbf{Thm.~1A--1B, Prop.~\ref{prop:1C}} \newline (\S\ref{sec:thm1}) &
P-wave sum rule (H1, $c_{\max}^{\mathrm{in}}\le c_P$); S-wave cavity $\tau_{\head}$ / penetrable $\tau_{\mathrm{diam}}$ support bounds, conditional $\mu_-$ anomaly \& shift repair; 2D SH cylinder &
$\int_0^\infty \omega^{-2}\sigma_\ext^{(P)}d\omega = \frac{2\pi^2}{c_P}\alpha_\stat^{(P)}$; \newline
$\sigma_S \le \tau_{\head}$ (cavity), $\sigma_S \le \tau_{\mathrm{diam}}$ (sub-$c_P$); \newline
$\Delta_S = c_S^2\int_{[-\tau_S,0)} t^2 d\mu_-(t)$ &
Cavities \& viscoelastic spheres; rock and Earth-model parameters \\
\addlinespace[3pt]
\textbf{Thm.~2A--2B} \newline (\S\ref{sec:thm2}) &
$2\kappa^2$ Betti law (bounded reciprocal Willis); scalar-degenerate $\ell\ge 1$, rank-$N_P$ \& projected elliptopes; coercive/subspace LS-QCQP + restricted ($\lambda>\max(\alpha,\beta)$) gradient-force $\mathbf{A}_{ff}=\mathbf{0}$ divergence &
$\langle\sigma_{P\to S}\rangle_{\hat{\mathbf{k}}} = 2\kappa^2\langle\sigma_{S\to P}\rangle_{\hat{\mathbf{k}},\hat{\mathbf{e}}}$; \newline
$\tilde{\sigma}_\abs + \tilde{\sigma}_{P\to S} \le \tilde{\sigma}_\ext - \tilde{\sigma}_\ext^2/4 \le 1$; \newline
$\mathbf{A}\succeq c_A\mathbf{I}_9$ finite; $(\nabla\phi,\mathbf{0})\!\in\!\mathcal{J}_{\mathrm{act}}, \mathbf{A}_{ff}\!=\!\mathbf{0} \Rightarrow \Omega((L+1)^2/k_P^2)$ &
Betti law for spheres to $10^{-15}$; QCQP evaluations; crustal attenuation data \\
\addlinespace[3pt]
\textbf{Thm.~3, Lem.~\ref{lem:complex_completion}} \newline (\S\ref{sec:thm3}) &
$12\times 12$ first-gradient Cosserat--Willis radiation reaction, $3\times 3$ Loewner ellipsoid, directional P/S absorption contrast &
$\sum_{j\in\{0,2,\rot\}} r_1 r_j \boldsymbol{\alpha}_W^{(j)}\boldsymbol{\alpha}_W^{(j)\dagger} \preceq \frac{1}{4}\mathbf{I}_3$; \newline
bulk suppression $(1+2\kappa^3)^{-1/2}$ vs.\ fluid &
3-block lossless Loewner saturation ($\frac{1}{4}\mathbf{I}_3$); separate dissipative rank-1 P/S contrast; $10^5$ random samples \\
\addlinespace[3pt]
\textbf{Lem.~\ref{lem:lamb_cauchy}, Thm.~4A--4D, Cor.~\ref{cor:4E}} \newline (\S\ref{sec:thm4}) &
Exact Cauchy Lamb partition; force-only 2-comp.\ transition $\nu_c$ \& reflectance invariance; finite-footprint leakage \& $\eta_{\mathrm{even}}+\eta_{\mathrm{odd}}\ge 1$ escape &
$I_{z,x}^{\mathrm{tot}}=\frac{\pi(1-\nu)}{2}$; $\eta_z>\eta_x$ \& $\eta_z+\eta_x$ strictly $\downarrow$; \newline
force-only: $|T|\ge\max(0,1-\eta_z-\eta_x)$, $\nu_c\approx -0.096158$, $|R_\pm|^2\le\eta_z^2$; \newline
finite-dim.\ $\eta_{\mathrm{even}}+\eta_{\mathrm{odd}}\ge 1$: $T=0$ at $\nu=0.25$ &
Analytical proof of $\nu_c$ \& ordering; Paley--Wiener \& $(F_z,F_x,M_y)$/$(P_0,P_1)$ checks; rock parameters \\
\addlinespace[3pt]
\textbf{Thm.~5, Rem.~\ref{rem:thm5_viscous}} \newline (\S\ref{sec:thm5}) &
$9\times 9$ Herglotz--Schur bounds under (H5) (incl.\ $\omega\to\infty$ decoupling), $\mathbf{M}_\rho<\infty$ / $\mathbf{M}_C<\infty$, gap bound, and no-go theorem (no host needed) &
$\bigl(\begin{smallmatrix}\Delta\mathbf{C} & -\boldsymbol{\psi}_0 \\ -\boldsymbol{\psi}_0^T & \mathbf{M}_\rho\end{smallmatrix}\bigr)\succeq 0$,
$\bigl(\begin{smallmatrix}\mathbf{M}_C & -\boldsymbol{\psi}_0 \\ -\boldsymbol{\psi}_0^T & \Delta\boldsymbol{\rho}\end{smallmatrix}\bigr)\succeq 0$; \newline
$\mathbf{C}$ or $\boldsymbol{\rho}$ const.\ $\Rightarrow \mathbf{S}(\omega)\equiv\mathbf{0}$ &
Lossless (3 Schur $\det=0$), mirrored $\mathbf{M}_C,\mathbf{M}_\rho$ counterexamples ($\det<0$), TMD ($\det\mathbf{S}_2=0$); granite ($r=0.993$) \\
\bottomrule
\end{tabular}
\end{table}

\section{Extinction over all frequencies (Theorems 1A and 1B)}
\label{sec:thm1}

How much can an obstacle scatter and absorb in total, over all frequencies? The answer rests on causality. If nothing in the problem travels faster than the incident wave, the forward scattering amplitude is analytic in the upper half-plane of complex frequencies and does not grow exponentially there. A contour integral then expresses the integrated extinction by the leading low-frequency coefficient of the amplitude, which is a static quantity. This works for incident P-waves (Theorem~1A). For incident S-waves, converted P-waves run ahead, and the amplitude may grow exponentially in the upper half-plane. A shift in time compensates for this growth (Theorem~1B). Proposition~\ref{prop:1C} treats a two-dimensional case in which only S-waves occur. No shift is needed there if no signal inside the obstacle is faster than $c_S$. The proofs are in Appendix~\ref{app:proof1}.

In this section, $\mathbf{n}$ is the unit normal on $\partial\Omega$ that points out of $\Omega$, and $\partial\Omega^+$ is the exterior side of $\partial\Omega$. The host operator is $(\mathcal{L}_0\mathbf{u})_i := -\partial_j(C_{0,ijkl}\partial_l u_k) - \rho_0\omega^2 u_i$, and $\delta\mathbf{p} := \mathbf{p} + i\omega\rho_0\mathbf{u}$ is the excess momentum inside $\Omega$.

Let $\Omega \subset B_a(0) \subset \RR^3$ be a bounded obstacle of projected thickness $D_\parallel(\hat{\mathbf{k}}) := \sup_{\mathbf{x},\mathbf{y}\in\Omega}\hat{\mathbf{k}}\cdot(\mathbf{x}-\mathbf{y}) \le 2a$ along $\hat{\mathbf{k}} \in S^2$ embedded in the homogeneous isotropic host $\RR^3\setminus\Omega$. We impose the standing hypotheses \textbf{(H1)}:
\begin{enumerate}
\item[(i)] \emph{Linearity, passivity, reciprocity, and causality:} $\Omega$ is linear, time-translation invariant, passive, reciprocal (symmetric stress $\boldsymbol{\sigma}=\boldsymbol{\sigma}^T$ and symmetric static inertia tensor $\boldsymbol{\rho}_\stat(\mathbf{x}) = \boldsymbol{\rho}_\stat(\mathbf{x})^T$), and causal, with maximum interior signal speed $c_{\max}^{\mathrm{in}} \in [0,\infty]$ (including empty cavities $c_{\max}^{\mathrm{in}} = 0$, viscoelastic/anisotropic/Willis inclusions, and movable rigid bodies).
\item[(ii)] \emph{Free embedding, mechanical connectivity, vanishing static Willis coupling, and H\"older low-frequency regularity:} Zero external static clamping force or torque acts on $\Omega$ as $\omega \to 0$, and any internal Willis coupling obeys $\mathbf{S}(\omega) = O(\omega)$ (in particular $\mathbf{S}(0)=\mathbf{0}$). Moreover, $\Omega$ is mechanically coupled to the host with no dynamically disconnected interior bodies or unconstrained zero-frequency internal modes, so that under an incident plane wave with leading rigid translation $\mathbf{u}^\inc(\mathbf{0})$, uniform antisymmetric rigid-body rotation $\boldsymbol{\Omega}^0 := \frac{1}{2}(\nabla\mathbf{u}^\inc(\mathbf{0}) - \nabla\mathbf{u}^\inc(\mathbf{0})^T) = O(\omega)$ (which vanishes for P-waves and equals $\frac{ik_S}{2}(\hat{\mathbf{e}}\otimes\hat{\mathbf{k}} - \hat{\mathbf{k}}\otimes\hat{\mathbf{e}})$ for S-waves), and uniform symmetric strain $\boldsymbol{\varepsilon}^0 = O(\omega)$, the total field obeys $\mathbf{u}(\mathbf{y}) = \mathbf{u}^\inc(\mathbf{0}) + \boldsymbol{\Omega}^0\mathbf{y} + \mathbf{u}_\stat(\mathbf{y}) + O(\omega^2)$ (where $\boldsymbol{\Omega}^0\mathbf{y}$ induces zero symmetric strain and zero static stress, and contributes only $O(\omega^3)$ to $i\omega\,\delta\mathbf{p}$), yielding $i\omega\,\delta\mathbf{p} = \omega^2(\boldsymbol{\rho}_\stat - \rho_0\mathbf{I}_3)\mathbf{u}^\inc(\mathbf{0}) + O(\omega^3)$. (For arbitrary interior topology---such as a void enclosing a freely floating disconnected mass, or an imperfectly bonded inclusion---the exterior Betti representation remains valid with $\Delta\mathbf{M}$ defined column-by-column using the admissible coordinate-aligned longitudinal host plane wave $\mathbf{u}^\inc_{(a)}(\mathbf{y};\omega) := \mathbf{e}_a e^{i k_P \mathbf{e}_a\cdot\mathbf{y}}$ [which satisfies $\mathcal{L}_0\mathbf{u}^\inc_{(a)} = \mathbf{0}$ identically for each $a\in\{1,2,3\}$]: $\Delta\mathbf{M}\mathbf{e}_a := -\lim_{\omega\to 0}\omega^{-2}\int_{\partial\Omega^+}(\mathbf{t}^{\mathrm{tot}}_{(a)}(\mathbf{y};\omega) - \mathbf{t}^\inc_{(a)}(\mathbf{y};\omega))\,dS$, where $\int_{\partial\Omega^+}\mathbf{t}^\inc_{(a)}\,dS = -\omega^2\rho_0|\Omega|\mathbf{e}_a + O(\omega^3)$ by host equilibrium inside $\Omega$ and $\Delta\mathbf{M} = \Delta\mathbf{M}^T$ by exterior Betti reciprocity, requiring no interior displacement extension across vacuum voids or spring interfaces.) The forward scattering amplitudes obey the H\"older Rayleigh expansion
\[
\hat{\mathbf{k}}\cdot\mathbf{f}_{PP}(\hat{\mathbf{k}};\omega) = \alpha_\stat^{(P)}(\hat{\mathbf{k}})k_P^2 + O(|\omega|^{2+\delta}), \qquad
\hat{\mathbf{e}}\cdot\mathbf{f}_{SS}(\hat{\mathbf{k}};\omega) = \alpha_\stat^{(S)}(\hat{\mathbf{k}},\hat{\mathbf{e}})k_S^2 + O(|\omega|^{2+\delta}) \qquad (\omega\to 0)
\]
for some $\delta > 0$ (ensuring integrability of $\operatorname{Im} f_{PP,SS}(\omega)/\omega^3$ near $0$; satisfied with $\delta=1$ for smooth scatterers with $O(\omega^3)$ remainder). A pinned obstacle exerting a nonzero static Kelvin resultant force on the probed excitation gives $f(\omega) = O(\omega^0)$ and a divergent $\omega^{-2}$ integral; free embedding (or vanishing static resultant on the probed channel) is strictly necessary.
\item[(iii)] \emph{Temperate high-frequency regularity:} The real forward impulse responses $K_{PP} := \mathcal{F}^{-1}[\hat{\mathbf{k}}\cdot\mathbf{f}_{PP}]$ and $K_{SS} := \mathcal{F}^{-1}[\hat{\mathbf{e}}\cdot\mathbf{f}_{SS}]$ belong to $\mathcal{S}'(\RR)$, with continuous real-axis boundary values satisfying $|f_{PP}(\omega)|, |f_{SS}(\omega)| = O(|\omega|)$ as $|\omega| \to \infty$ (which implies bounded extinction $\sigma_\ext^{(P,S)}(\omega) = O(1)$ by \eqref{eq:optical_theorem}).
\end{enumerate}

Let $\Delta\mathbf{M} = \Delta\mathbf{M}^T$ denote the participating symmetric static-limit inertia contrast tensor defined universally via the exterior traction limit in \textup{(H1)(ii)} ($\Delta\mathbf{M}\mathbf{e}_a := -\lim_{\omega\to 0}\omega^{-2}\int_{\partial\Omega^+}(\mathbf{t}^{\mathrm{tot}}_{(a)}-\mathbf{t}^\inc_{(a)})\,dS$, reducing to the pure bulk volume integral $\int_\Omega (\boldsymbol{\rho}_\stat(\mathbf{x}) - \rho_0\mathbf{I}_3)\,dV$ strictly for mechanically connected interiors without independent interface inertia, while any participating surface inertia enters additively through the exterior traction limit), and define the symmetric fourth-rank static elastostatic polarizability tensor $\mathbf{P}_{\mathrm{el}}$ universally via the exterior boundary traction--displacement integral on $\partial\Omega^+$ (well-defined uniformly for welded or spring-bonded inclusions, traction-free cavities, and movable rigid bodies):
\begin{equation}
\boldsymbol{\varepsilon}^0 : \mathbf{P}_{\mathrm{el}} : \boldsymbol{\varepsilon}^0 := \int_{\partial\Omega^+} \left[\mathbf{u}_\stat^+\cdot(\mathbf{C}_0:\boldsymbol{\varepsilon}^0)\mathbf{n} - (\boldsymbol{\varepsilon}^0\mathbf{x})\cdot\mathbf{t}_\stat^+\right] dS,
\label{eq:Pel_def}
\end{equation}
where $(\mathbf{u}_\stat^+, \mathbf{t}_\stat^+)$ solves static exterior equilibrium under uniform remote strain $\mathbf{u}_\stat^+(\mathbf{x}) = \boldsymbol{\varepsilon}^0\mathbf{x} + O(|\mathbf{x}|^{-2})$ (for a traction-free cavity, $\mathbf{t}_\stat^+ = \mathbf{0}$). Whenever interior fields $(\mathbf{u}_\stat^-, \boldsymbol{\varepsilon}_\stat^-, \boldsymbol{\sigma}_\stat^-)$ exist inside $\Omega$ with continuous traction ($\mathbf{t}_\stat^+ = \mathbf{t}_\stat^-$ on $\partial\Omega$, no independent surface stress), integration by parts gives
\begin{equation}
\boldsymbol{\varepsilon}^0 : \mathbf{P}_{\mathrm{el}} : \boldsymbol{\varepsilon}^0 = -\int_\Omega \left(\boldsymbol{\sigma}_\stat^- - \mathbf{C}_0 : \boldsymbol{\varepsilon}_\stat^-\right) : \boldsymbol{\varepsilon}^0\,dV + \int_{\partial\Omega}\left(\mathbf{u}_\stat^+ - \mathbf{u}_\stat^-\right)\cdot(\mathbf{C}_0:\boldsymbol{\varepsilon}^0)\mathbf{n}\,dS,
\label{eq:Pel_vol}
\end{equation}
which reduces to the pure interior volume integral $-\int_\Omega (\boldsymbol{\sigma}_\stat^- - \mathbf{C}_0:\boldsymbol{\varepsilon}_\stat^-):\boldsymbol{\varepsilon}^0\,dV$ strictly under \emph{welded transmission} ($\mathbf{u}_\stat^+ = \mathbf{u}_\stat^-$ and $\mathbf{t}_\stat^+ = \mathbf{t}_\stat^-$ on $\partial\Omega$, with no independent interface constitutive springs or surface stress).

\begin{numberedthm}[Exact 3D P-Wave Broadband Sum Rule, Speed-Limit Converse, and Cloaking Floor]{1A}
\label{thm:1A}
Under \textup{(H1)}:
\begin{enumerate}
\item \textbf{Exact Rayleigh polarizabilities:}
\begin{align}
\alpha_\stat^{(P)}(\hat{\mathbf{k}}) &= \frac{1}{4\pi\rho_0 c_P^2}\left[c_P^2\,\hat{\mathbf{k}}^T\Delta\mathbf{M}\,\hat{\mathbf{k}} + (\hat{\mathbf{k}}\hat{\mathbf{k}}):\mathbf{P}_{\mathrm{el}}:(\hat{\mathbf{k}}\hat{\mathbf{k}})\right], \nonumber\\
\alpha_\stat^{(S)}(\hat{\mathbf{k}},\hat{\mathbf{e}}) &= \frac{1}{4\pi\rho_0 c_S^2}\left[c_S^2\,\hat{\mathbf{e}}^T\Delta\mathbf{M}\,\hat{\mathbf{e}} + \sym(\hat{\mathbf{e}}\hat{\mathbf{k}}):\mathbf{P}_{\mathrm{el}}:\sym(\hat{\mathbf{e}}\hat{\mathbf{k}})\right].
\label{eq:alpha_stat_PS}
\end{align}
\item \textbf{Exact P-wave sum rule ($c_{\max}^{\mathrm{in}} \le c_P$):} Whenever no interior signal exceeds $c_P$, $\operatorname{supp}(K_{PP}) \subset [0,\infty)$, $\hat{\mathbf{k}}\cdot\mathbf{f}_{PP}(\hat{\mathbf{k}};\omega)$ has zero exponential type in $\CC_+$, and
\begin{equation}
\int_0^\infty \frac{\sigma_\ext^{(P)}(\hat{\mathbf{k}};\omega)}{\omega^2}\,d\omega = \frac{2\pi^2}{c_P}\,\alpha_\stat^{(P)}(\hat{\mathbf{k}}) = \frac{\pi}{2\rho_0 c_P^3}\left[c_P^2\,\hat{\mathbf{k}}^T\Delta\mathbf{M}\,\hat{\mathbf{k}} + (\hat{\mathbf{k}}\hat{\mathbf{k}}):\mathbf{P}_{\mathrm{el}}:(\hat{\mathbf{k}}\hat{\mathbf{k}})\right].
\label{eq:thm1A_sumrule}
\end{equation}
\item \textbf{Causal speed-limit converse, cavity benchmark, and cloaking floor:}
\begin{itemize}
\item Every passive freely embedded scatterer with $c_{\max}^{\mathrm{in}} \le c_P$ satisfies $\alpha_\stat^{(P)}(\hat{\mathbf{k}}) \ge 0$ for all $\hat{\mathbf{k}}\in S^2$. Conversely, any passive obstacle with $\alpha_\stat^{(P)}(\hat{\mathbf{k}}) < 0$ (e.g.\ a stiff neutrally buoyant inclusion with $\Delta\mathbf{M} = \mathbf{0}$ and $\mathbf{P}_{\mathrm{el}} \prec 0$) must support super-host-speed interior propagation $c_{\max}^{\mathrm{in}} > c_P$.
\item For a traction-free spherical cavity of radius $a$,
\begin{equation}
\alpha_\stat^{(P,\mathrm{cav})} = a^3\,\frac{27\kappa^4 - 84\kappa^2 + 112}{12(9\kappa^2 - 4)} > 0, \qquad
\alpha_\stat^{(S,\mathrm{cav})} = a^3\,\frac{2(3\kappa^2 + 2)}{3(9\kappa^2 - 4)} > 0 \qquad \forall\,\kappa > \frac{2}{\sqrt{3}}.
\label{eq:cavity_alpha}
\end{equation}
\item Under the sub-$c_P$ hypothesis of Part~(2), averaging \eqref{eq:thm1A_sumrule} over $\hat{\mathbf{k}}\in S^2$ gives $\frac{c_P^2}{3}\tr(\Delta\mathbf{M}) \ge -\langle(\hat{\mathbf{k}}\hat{\mathbf{k}}):\mathbf{P}_{\mathrm{el}}:(\hat{\mathbf{k}}\hat{\mathbf{k}})\rangle_{S^2}$. For any compliant/void sub-$c_P$ structure whose total static strain energy (including any interface energy) is dominated by the host energy on uniform strains $\mathbf{u}^0 = \boldsymbol{\varepsilon}^0\mathbf{x}$---in particular any welded bulk inclusion with $\mathbf{0}\preceq \mathbf{C}(\mathbf{x})\preceq \mathbf{C}_0$ and no independent surface-membrane energy, any traction-free void, or any passive jump-spring-bonded compliant inclusion without surface-membrane stress---static minimum potential energy enforces $\mathbf{P}_{\mathrm{el}} \succeq \mathbf{0}$; consequently, whenever $\mathbf{P}_{\mathrm{el}} \succ \mathbf{0}$, reducing orientation-averaged broadband P-wave extinction strictly below its positive elastostatic stiffness contribution $\frac{\pi}{2\rho_0 c_P^3}\langle(\hat{\mathbf{k}}\hat{\mathbf{k}}):\mathbf{P}_{\mathrm{el}}:(\hat{\mathbf{k}}\hat{\mathbf{k}})\rangle_{S^2}$ strictly requires negative trace mass contrast $\tr(\Delta\mathbf{M}) < 0$.
\end{itemize}
\end{enumerate}
\end{numberedthm}

\begin{numberedthm}[S-Wave Head-Wave Bound, Precursor Anomaly, and Shift Repair]{1B}
\label{thm:1B}
Under \textup{(H1)}, consider an incident transverse S-wave $\mathbf{u}_S^\inc = \hat{\mathbf{e}}e^{i k_S\hat{\mathbf{k}}\cdot\mathbf{x}}$ ($f_{SS}(\omega) := \hat{\mathbf{e}}\cdot\mathbf{f}_{SS}(\hat{\mathbf{k}};\omega)$) and let $c_{\max} := \max(c_P, c_{\max}^{\mathrm{in}}) \ge c_P > c_S$.
\begin{enumerate}
\item \textbf{Universal precursor support bound:} Every causal scattering path advances ahead of the unscattered S-wavefront by at most $\tau_S(\hat{\mathbf{k}}) \le D_\parallel(\hat{\mathbf{k}})(c_S^{-1} - c_{\max}^{-1})$, where $\tau_S(\hat{\mathbf{k}})$ denotes the largest such advance, so $\operatorname{supp}(K_{SS}) \subset [-\tau_S,\infty)$ and $e^{+i\omega\tau}f_{SS}(\omega)$ has at most zero exponential type in $\CC_+$ for all $\tau \ge \tau_S$.
\item \textbf{Spherical support bounds (impenetrable cavity vs.\ penetrable sub-$c_P$ sphere):}
\begin{itemize}
\item[(a)] \emph{Exterior Fermat bound for a traction-free spherical cavity ($c_{\max}^{\mathrm{in}} = 0$):} Because waves propagate strictly outside $B_a(0)$ at speed $\le c_P$, every exterior causal path advances ahead of the S-wavefront by at most the critical-angle S$\to$P$\to$S Fermat advance ($\sin\theta_c = \kappa^{-1}$):
\begin{equation}
\tau_{\head} := \frac{2a}{c_S}\left(\sqrt{1 - \kappa^{-2}} - \frac{\arccos(\kappa^{-1})}{\kappa}\right) \in (0,\tau_{\mathrm{diam}}), \quad \tau_{\mathrm{diam}} := \frac{2a}{c_S}(1 - \kappa^{-1}) \quad (\kappa > 1).
\label{eq:tau_head}
\end{equation}
Consequently, $\operatorname{supp}(K_{SS}) \subset [-\tau_{\head},\infty)$ and the upper-half-plane exponential type obeys the geometrically optimal exterior upper bound $\sigma_S := \limsup_{y\to+\infty} y^{-1}\log|f_{SS}(iy)| \le \tau_{\head}$, so every shift $\tau \ge \tau_{\head}$ repairs the S-wave sum rule in Part~(4). (Under geometrical diffraction, nonvanishing of the leading critical-angle creeping-wave amplitude leads to the conjectured asymptotic attainment $\sigma_S = \tau_{\head} > 0$, examined numerically in \S\ref{sec:benchmarks}.)
\item[(b)] \emph{Universal diameter bound for penetrable sub-$c_P$ spheres ($0 < c_{\max}^{\mathrm{in}} \le c_P$):} When waves can also traverse the interior of $B_a(0)$ at speed up to $c_P$, Part~(1) with $D_\parallel = 2a$ and $c_{\max} = c_P$ gives the universal support bound $\operatorname{supp}(K_{SS}) \subset [-\tau_{\mathrm{diam}}, \infty)$ and $\sigma_S \le \tau_{\mathrm{diam}}$, so every shift $\tau \ge \tau_{\mathrm{diam}}$ is unconditionally valid for all sub-$c_P$ penetrable spheres (unlike $\tau_{\head}$, which relies strictly on exterior-only paths).
\end{itemize}
\item \textbf{Conditional distributional precursor anomaly identity:} Extending Norris's acoustic precursor correction \cite{norris2015} to 3D elastodynamics, whenever the negative-time restriction $\mu_- := K_{SS}|_{(-\infty,0)}$ is a finite signed Radon measure concentrated on $[-\tau_S, 0)$ (extended by zero to $[0,\infty)$, a conditional regularity hypothesis assumed here and not yet proved analytically for the 3D spherical-cavity benchmarks, with no $L^1$ or moment restriction on the positive-time tempered distribution $K_+ := K_{SS} - \mu_-$ supported on $[0,\infty)$),
\begin{equation}
\int_0^\infty \frac{\sigma_\ext^{(S)}(\hat{\mathbf{k}},\hat{\mathbf{e}};\omega)}{\omega^2}\,d\omega = \frac{2\pi^2}{c_S}\left(\alpha_\stat^{(S)}(\hat{\mathbf{k}},\hat{\mathbf{e}}) + \Delta_S\right), \qquad \Delta_S := c_S^2\int_{[-\tau_S,0)} t^2\,d\mu_-(t).
\label{eq:precursor_anomaly}
\end{equation}
Here negative-time support $\operatorname{supp}(\mu_-) \neq \emptyset$ (breaking S-clock causality, that is, causality relative to the arrival of the S-wave) is necessary for $\Delta_S \neq 0$, but not sufficient when $\mu_-$ is signed (e.g.\ $\mu_- = \delta(t+\tau) - 4\delta(t+\tau/2)$ has $\int t^2 d\mu_- = 0$). Whenever $\Delta_S \neq 0$, the unshifted S-wave sum rule fails by exactly $2\pi^2\Delta_S/c_S$.
\item \textbf{Exact repaired phase-shifted sum rule:} For every causal shift $\tau \ge \tau_S(\hat{\mathbf{k}})$ (in particular every $\tau \ge \tau_{\head}$ for an empty spherical cavity, and every $\tau \ge \tau_{\mathrm{diam}}$ for any penetrable sub-$c_P$ sphere),
\begin{equation}
\frac{2}{\pi}\int_0^\infty \frac{\cos(\omega\tau)\operatorname{Im} f_{SS}(\omega) + \sin(\omega\tau)\operatorname{Re} f_{SS}(\omega)}{\omega^3}\,d\omega = \frac{\alpha_\stat^{(S)}(\hat{\mathbf{k}},\hat{\mathbf{e}})}{c_S^2}.
\label{eq:repaired_S_sumrule}
\end{equation}
\end{enumerate}
\end{numberedthm}

\begin{remark}[Zero crossing of the signed precursor moment $\Delta_S$]
\label{rem:deltaS_zero}
Because $\mu_-$ is a signed measure, $\Delta_S$ can reverse sign as host parameters vary. In our spherical-cavity Mie benchmark (\S\ref{sec:benchmarks}), the finite-band unshifted S-wave integral lies below its static target at the four sampled values $\nu \in \{-0.50, 0.00, 0.25, 0.35\}$ and above it at $\nu = 0.42$, providing numerical evidence---conditional on the finite-Radon-measure hypothesis of Theorem~1B(3) and subject to finite-band quadrature/tail accuracy---for a sign change of $\Delta_S(\nu)$ with an intermediate zero crossing $\nu_* \in (0.35, 0.42)$ where $\Delta_S(\nu_*) = 0$ without necessarily implying $\mu_- = 0$.
\end{remark}

Because a nonempty bounded 3D obstacle cannot be translation-invariant along an unbounded direction, the pure-SH restoration holds separately in 2D antiplane geometry:

\begin{proposition}[2D Antiplane SH Sum-Rule Restoration for Infinite Cylinders]
\label{prop:1C}
Let $\Omega_{\mathrm{cyl}} = \Omega_2 \times \RR$ be an infinite cylinder invariant along $\hat{\mathbf{e}}_z$ with bounded cross-section $\Omega_2 \subset B_a(0) \subset \RR^2$, illuminated at normal incidence by an antiplane SH wave $\mathbf{u}^\inc = \hat{\mathbf{e}}_z e^{i k_S\hat{\mathbf{k}}\cdot\mathbf{x}_\perp}$ ($\hat{\mathbf{k}}\perp\hat{\mathbf{e}}_z$). Assume linear, passive, reciprocal, causal, freely embedded, decoupled SH dynamics with $c_{\max}^{\mathrm{SH,in}} \le c_S$, whose branch-cut-free forward amplitude $\tilde{f}_{\mathrm{SH}}(\omega) := \sqrt{8\pi k_S}\,e^{-i\pi/4}f_{\mathrm{2D}}(0)$ (where $u_z^\scatt \sim r^{-1/2}e^{ik_S r}f_{\mathrm{2D}}(\theta)$ in the far field at angle $\theta$ to $\hat{\mathbf{k}}$) is temperate with $|\tilde{f}_{\mathrm{SH}}(\omega)| = O(|\omega|)$ as $|\omega|\to\infty$ and obeys the 2D low-frequency amplitude expansion $\tilde{f}_{\mathrm{SH}}(\omega) = \alpha_\stat^{(\mathrm{SH,2D})}(\hat{\mathbf{k}})\,k_S^2 + o(\omega^2)$ with $\omega^{-3}\operatorname{Im}\tilde{f}_{\mathrm{SH}}(\omega) \in L^1(0,1)$ and $\alpha_\stat^{(\mathrm{SH,2D})}(\hat{\mathbf{k}}) = (\rho_0 c_S^2)^{-1}[c_S^2\Delta M_{\mathrm{2D}} + \hat{\mathbf{k}}^T\mathbf{P}_{\mathrm{SH,2D}}\hat{\mathbf{k}}]$. (Note that in 2D, the low-frequency amplitude regularity is stated directly rather than via the 3D $O(\omega^2)$ displacement-remainder assumption: for a traction-free circular SH cavity, the $n=0$ monopole boundary displacement carries an $O(x^2\log x)$ term from $J_0'(x)/H_0^{(1)\prime}(x)$ ($x=k_S a$), while $\tilde{f}_{\mathrm{SH}}(\omega) = \pi a^2 k_S^2 + O(k_S^4\log k_S)$ still satisfies the amplitude hypothesis.) Then P--SV modes decouple identically ($\tau_S = 0$) and the per-unit-length extinction cross-width $W_\ext^{(\mathrm{SH})}(\hat{\mathbf{k}};\omega)$ obeys
\begin{equation}
\int_0^\infty \frac{W_\ext^{(\mathrm{SH})}(\hat{\mathbf{k}};\omega)}{\omega^2}\,d\omega = \frac{\pi}{2\rho_0 c_S^3}\left[c_S^2\,\Delta M_{\mathrm{2D}} + \hat{\mathbf{k}}^T\mathbf{P}_{\mathrm{SH,2D}}\hat{\mathbf{k}}\right],
\label{eq:prop1C_2DSH}
\end{equation}
where $\Delta M_{\mathrm{2D}}$ is the participating 2D static-limit inertia contrast defined universally via the exterior traction limit under the incident antiplane wave $u_z^\inc(\mathbf{x}_\perp;\omega) = e^{i k_S\hat{\mathbf{k}}\cdot\mathbf{x}_\perp}$,
\[
\Delta M_{\mathrm{2D}} := -\lim_{\omega\to 0}\omega^{-2}\int_{\partial\Omega_2^+}\left(t_z^{\mathrm{tot},+}(\mathbf{x}_\perp;\omega) - t_z^\inc(\mathbf{x}_\perp;\omega)\right)ds,
\]
which reduces to the pure bulk area integral $\int_{\Omega_2}(\rho_{\stat,zz}-\rho_0)\,dA$ strictly for mechanically connected cross-sections without independent interface inertia (whereas any participating distributed surface inertia enters additively through the exterior traction limit), and $\mathbf{P}_{\mathrm{SH,2D}}$ is defined universally via the exterior boundary integral
\[
\mathbf{e}_0^T\mathbf{P}_{\mathrm{SH,2D}}\mathbf{e}_0 := \int_{\partial\Omega_2^+}\left[u_{z,\stat}^+(\mu_0\mathbf{e}_0\cdot\mathbf{n}) - (\mathbf{e}_0\cdot\mathbf{x}_\perp)t_{z,\stat}^+\right]ds,
\]
where $\mathbf{e}_0\in\RR^2$ and $(u_{z,\stat}^+, t_{z,\stat}^+)$ solves the static exterior problem with $u_{z,\stat}^+(\mathbf{x}_\perp) = \mathbf{e}_0\cdot\mathbf{x}_\perp + O(|\mathbf{x}_\perp|^{-1})$.
Whenever interior fields $(u_{z,\stat}^-, \boldsymbol{\sigma}_{z,\stat}^-)$ exist inside $\Omega_2$ with continuous traction ($t_{z,\stat}^+ = t_{z,\stat}^-$, no independent interface stress), integration by parts gives
\[
\mathbf{e}_0^T\mathbf{P}_{\mathrm{SH,2D}}\mathbf{e}_0 = -\int_{\Omega_2}\left(\boldsymbol{\sigma}_{z,\stat}^- - \mu_0\nabla_\perp u_{z,\stat}^-\right)\cdot\mathbf{e}_0\,dA + \int_{\partial\Omega_2}\left(u_{z,\stat}^+ - u_{z,\stat}^-\right)(\mu_0\mathbf{e}_0\cdot\mathbf{n})\,ds,
\]
which reduces to the pure interior volume integral strictly under \emph{welded transmission} ($u_{z,\stat}^+ = u_{z,\stat}^-$, $t_{z,\stat}^+ = t_{z,\stat}^-$, no independent interface springs or surface stress); for a traction-free circular cylindrical cavity of radius $a$, $\Delta M_{\mathrm{2D}} = -\rho_0\pi a^2$ and $\mathbf{P}_{\mathrm{SH,2D}} = 2\mu_0\pi a^2\mathbf{I}_2$, yielding $\pi^2 a^2/(2c_S)$.
\end{proposition}

\section{Conversion between P- and S-waves (Theorems 2A and 2B)}
\label{sec:thm2}

This section works at one fixed frequency. An obstacle turns incoming partial waves into outgoing ones. Reciprocity makes the matrix of this map symmetric, and passivity makes its norm at most $1$. Theorem~2A draws the consequences for the conversion between P and S. Theorem~2B asks for bounds that depend only on the material and the region that it fills. The proofs are in Appendix~\ref{app:proof2}.

In seismic scattering theory, the $2\kappa^2 = 2(c_P/c_S)^2$ conversion-rate reciprocity relation between longitudinal and transverse waves has a distinguished precedent in the works of Aki \cite{aki1992}, Korneev \& Johnson \cite{korneev1996}, Papanicolaou, Ryzhik \& Keller \cite{papanicolaou1996}, and Margerin \cite{margerin2013}. Theorem~2A provides a compact, self-contained orientation-averaged VSH scattering-matrix proof extending this identity directly to arbitrary non-symmetric passive reciprocal 3D Willis obstacles, and establishes joint bounds for conversion and absorption, which follow from passivity. We call the allowed region an elliptope.

\emph{Notation for Theorem~2A.} We expand incoming and outgoing waves in real vector spherical harmonics (VSH) of degree $\ell$ and order $m$: one longitudinal family (P), and for $\ell\ge1$ two transverse families (S), of which one (SV) couples to P in a spherical obstacle and the other (SH) does not. In this basis, normalized to unit power, the obstacle has the scattering matrix $\mathbf{S} = \bigl(\begin{smallmatrix}\mathbf{S}_{PP} & \mathbf{S}_{PS} \\ \mathbf{S}_{SP} & \mathbf{S}_{SS}\end{smallmatrix}\bigr)$, which maps incoming to outgoing amplitudes and equals the identity when there is no obstacle. The block $\mathbf{S}_{SP}$ describes conversion from P to S, and $\mathbf{I}_P$ is the identity on the P-channels. A superscript $(\ell)$ marks the part of a block or of a cross section that belongs to the partial wave $\ell$. The projected cross sections in Part~(3c) are those for incoming P-waves restricted to the chosen subspace, with all outgoing channels kept. If $\mathbf{E}$ embeds this subspace into the P-channels, the projected extinction is $\frac{2\pi}{k_P^2}\operatorname{Re}\tr[\mathbf{E}^\dagger(\mathbf{I}_P-\mathbf{S}_{PP})\mathbf{E}]$.

\begin{numberedthm}[$2\kappa^2$ Orientation-Averaged Betti Law for Willis Obstacles and Channel Elliptope]{2A}
\label{thm:2A}
Let $\Omega \subset \RR^3$ be any bounded, passive, reciprocal 3D elastic obstacle (arbitrary shape, anisotropy, heterogeneity, viscoelasticity, and Willis coupling) in a homogeneous isotropic host at $\omega > 0$.
\begin{enumerate}
\item \textbf{$2\kappa^2$ Betti reciprocity identity (Willis extension of \cite{aki1992,korneev1996,papanicolaou1996,margerin2013}):} Define the orientation-averaged P$\to$S cross section $\langle\sigma_{P\to S}\rangle_{\hat{\mathbf{k}}} := \frac{1}{4\pi}\int_{S^2}\sigma_{P\to S}(\hat{\mathbf{k}};\omega)\,d\Omega_{\hat{\mathbf{k}}}$ and the orientation- and polarization-averaged S$\to$P cross section $\langle\sigma_{S\to P}\rangle_{\hat{\mathbf{k}},\hat{\mathbf{e}}} := \frac{1}{8\pi}\int_{S^2}\sum_{\alpha=1}^2 \sigma_{S\to P}(\hat{\mathbf{k}},\hat{\mathbf{e}}_\alpha;\omega)\,d\Omega_{\hat{\mathbf{k}}}$. Then universally,
\begin{equation}
\langle\sigma_{P\to S}(\omega)\rangle_{\hat{\mathbf{k}}} = 2\kappa^2\,\langle\sigma_{S\to P}(\omega)\rangle_{\hat{\mathbf{k}},\hat{\mathbf{e}}}, \qquad 2\kappa^2 = \frac{4(1-\nu)}{1-2\nu} > \frac{8}{3}.
\label{eq:betti_2kappa2}
\end{equation}
\item \textbf{Monopole ($\ell=0$) S-immunity:} No divergence-free $\ell=0$ VSH exists; any purely monopolar scatterer has $\sigma_{P\to S} = \sigma_{S\to P} = 0$ identically.
\item \textbf{Exact mode-conversion--absorption elliptopes:}
\begin{itemize}
\item[(a)] \emph{Scalar-degenerate $\ell \ge 1$ partial waves:} In any coupled P--SV partial wave $\ell \ge 1$ of a spherically symmetric ($O(3)$-invariant) passive obstacle---or any channel-decoupled multiplet sharing common scalar entries $S_{PP}^{(\ell)} = s_0$, $S_{SP}^{(\ell)} = s_1$ across all $2\ell+1$ azimuthal channels---
\begin{equation}
\sigma_\abs^{(P,\ell)} + \sigma_{P\to S}^{(\ell)} \le \sigma_\ext^{(P,\ell)} - \frac{k_P^2}{4\pi(2\ell+1)}\left(\sigma_\ext^{(P,\ell)}\right)^2 \le \frac{(2\ell+1)\pi}{k_P^2}.
\label{eq:elliptope_l}
\end{equation}
Global mode-conversion saturation $\sigma_{P\to S}^{(\ell)} = \frac{(2\ell+1)\pi}{k_P^2}$ occurs iff $\sigma_\abs^{(P,\ell)} = 0$ and $S_{PP}^{(\ell)} = 0$, forcing exact equipartition $\sigma_{P\to P}^{(\ell)} = \sigma_{P\to S}^{(\ell)} = \frac{1}{2}\sigma_\ext^{(P,\ell)}$; maximal absorption $\sigma_\abs^{(P,\ell)} = \frac{(2\ell+1)\pi}{k_P^2}$ forces $\sigma_{P\to S}^{(\ell)} = 0$.
\item[(b)] \emph{Arbitrary obstacles of finite active P-channel rank $N_P$:} Let $N_P := \operatorname{rank}(\mathbf{I}_P - \mathbf{S}_{PP}) \in \mathbb{Z}_{\ge 0}$. If $N_P = 0$, then $\mathbf{S}_{PP}=\mathbf{I}_P$ forces $\mathbf{S}_{SP}=\mathbf{0}$ and $\langle\sigma_\ext^{(P)}\rangle = \langle\sigma_\abs^{(P)}\rangle = \langle\sigma_{P\to S}\rangle = 0$; for every $N_P \ge 1$, the orientation-averaged full cross sections satisfy
\begin{equation}
\langle\sigma_\abs^{(P)}\rangle_{\hat{\mathbf{k}}} + \langle\sigma_{P\to S}\rangle_{\hat{\mathbf{k}}} \le \langle\sigma_\ext^{(P)}\rangle_{\hat{\mathbf{k}}} - \frac{k_P^2}{4\pi N_P}\langle\sigma_\ext^{(P)}\rangle_{\hat{\mathbf{k}}}^2 \le \frac{\pi N_P}{k_P^2}.
\label{eq:elliptope_NP}
\end{equation}
\item[(c)] \emph{Projected finite-truncation observables ($\ell \le L$):} For an arbitrary obstacle whose full scattering matrix has infinite rank, restricting the incoming P-channel space to a finite subspace of dimension $N_P$ (e.g.\ $\ell \le L$, $N_P = (L+1)^2$) yields the identical parabolic bound \eqref{eq:elliptope_NP} strictly for the \emph{projected} observables $\langle\sigma_\abs^{(P,\le L)}\rangle_{\hat{\mathbf{k}}}$, $\langle\sigma_{P\to S}^{(\le L)}\rangle_{\hat{\mathbf{k}}}$, and $\langle\sigma_\ext^{(P,\le L)}\rangle_{\hat{\mathbf{k}}}$ (not for the unprojected full cross sections).
\end{itemize}
\end{enumerate}
\end{numberedthm}

\emph{Notation for Theorem~2B.} The scattered field is the field of sources $\mathbf{J}$ inside the obstacle, which solve a Lippmann--Schwinger (LS) equation. The volume operator $\mathcal{G}_\Omega$ maps $\mathbf{J}$ to the scattered displacement and strain in $\Omega$, and $\Pi_{\mathcal{V}_N}$ is the orthogonal projection onto $\mathcal{V}_N$. Maximizing absorption or conversion over all sources that satisfy a quadratic energy balance is a quadratically constrained quadratic program (QCQP), and its dual gives upper bounds. An incident P-wave of amplitude $u_0$ has the field vector $\mathbf{Y}_P^\inc=(\mathbf{u}_P^\inc,\boldsymbol{\varepsilon}_P^\inc)$ and the intensity $I_P := \frac{1}{2}\rho_0 c_P\omega^2|u_0|^2$. The operators $\mathbf{R}_P$ and $\mathbf{R}_S$ are the parts of $\ImH(\mathcal{G}_\Omega)$ that come from the shells $|\mathbf{k}|=k_P$ and $|\mathbf{k}|=k_S$ in \eqref{eq:green_k}; they give the power radiated as P- and S-waves. The index $ff$ marks the block of $\mathbf{A}$ that acts on the force part of $\mathbf{J}$, and $\varepsilon\varepsilon$ the block that acts on its stress part. We write $\Delta\mathbf{C}$ and $\Delta\boldsymbol{\rho}$ for the contrasts to the host, $\mathbf{S}$ for the Willis coupling of the obstacle (and not, as in Theorem~2A, for the scattering matrix), $\mathbf{C}''=-\operatorname{Im}\mathbf{C}$, and $\boldsymbol{\rho}''=\operatorname{Im}\boldsymbol{\rho}$.

\begin{numberedthm}[3D Navier--Cauchy Lippmann--Schwinger Material-Volume QCQP Ceilings and Lossless-Inertia Continuum Divergence]{2B}
\label{thm:2B}
Let $\Omega \subset \RR^3$ be a bounded obstacle with nonempty open interior and passive local constitutive contrast relating the 9-component polarization source $\mathbf{J} = (\mathbf{f}_{\mathrm{pol}}, \boldsymbol{\sigma}_{\mathrm{pol}})^T$ (with $\mathbf{f}_{\mathrm{ind}} = \mathbf{f}_{\mathrm{pol}} - \nabla\cdot\boldsymbol{\sigma}_{\mathrm{pol}}$, $\mathbf{f}_{\mathrm{pol}} = \omega^2\Delta\boldsymbol{\rho}\mathbf{u}+\dots$, $\boldsymbol{\sigma}_{\mathrm{pol}} = -\Delta\mathbf{C}:\boldsymbol{\varepsilon}+\dots$) to $\mathbf{Y} = (\mathbf{u}, \boldsymbol{\varepsilon})^T \in L^2(\Omega;\CC^9)$ via $\mathbf{J} = \boldsymbol{\chi}\mathbf{Y}$, where $\boldsymbol{\chi}$ is boundedly invertible on its active polarization space $\mathcal{J}_{\mathrm{act}} \subseteq L^2(\Omega;\CC^9)$ ($\mathcal{J}_{\mathrm{act}} = L^2(\Omega;\CC^9)$ in Part~2, allowing any active subspace containing the longitudinal gradient forces in Part~3, and reducing to $L^2(\Omega;\CC^6)$ in Part~4 when $\mathbf{f}_{\mathrm{pol}}\equiv\mathbf{0}$). Let $\mathcal{G}_\Omega$ be the 3D Navier--Cauchy Green--Eshelby volume operator, so $(\boldsymbol{\chi}^{-1} - \mathcal{G}_\Omega)\mathbf{J} = \mathbf{Y}^\inc$ on $\mathcal{J}_{\mathrm{act}}$, and set $\mathbf{A} := \ImH(-\boldsymbol{\chi}^{-1}) \succeq 0$ and $\mathbf{R} := \ImH(\mathcal{G}_\Omega) = \mathbf{R}_P + \mathbf{R}_S \succeq 0$. For weights $\alpha,\beta \ge 0$ ($\alpha+\beta > 0$) and $\lambda > \max(\alpha,\beta)$, define $\mathbf{M}_{\alpha,\beta}(\lambda) := (\lambda-\alpha)\mathbf{A} + \lambda\mathbf{R}_P + (\lambda-\beta)\mathbf{R}_S$ and the dual value
\[
D_{\alpha,\beta}(\lambda) := \sup_{\mathbf{J}\in\mathcal{J}_{\mathrm{act}}}\frac{\omega}{2}\left[\lambda\operatorname{Im}\langle\mathbf{Y}_P^\inc,\mathbf{J}\rangle_\Omega - \langle\mathbf{J},\mathbf{M}_{\alpha,\beta}(\lambda)\mathbf{J}\rangle_\Omega\right].
\]
\begin{enumerate}
\item \textbf{Exact global energy balance:} Every solution satisfies $\operatorname{Im}\langle \mathbf{Y}^\inc, \mathbf{J}\rangle_\Omega = \langle\mathbf{J}, (\mathbf{A}+\mathbf{R}_P+\mathbf{R}_S)\mathbf{J}\rangle_\Omega$, with $P_\abs = \frac{\omega}{2}\langle\mathbf{J},\mathbf{A}\mathbf{J}\rangle_\Omega$, $P_{P\to P} = \frac{\omega}{2}\langle\mathbf{J},\mathbf{R}_P\mathbf{J}\rangle_\Omega$, and $P_{P\to S} = \frac{\omega}{2}\langle\mathbf{J},\mathbf{R}_S\mathbf{J}\rangle_\Omega$.
\item \textbf{Coercive continuum dual ceiling:} Whenever material dissipation is uniformly coercive on $L^2(\Omega;\CC^9)$, i.e.\ $\mathbf{A} := \ImH(-\boldsymbol{\chi}^{-1}) \succeq c_A\mathbf{I}_9$ for some $c_A > 0$ (guaranteed, for example, by any block-diagonal non-Willis uniformly bounded invertible contrast with $\mathbf{S}\equiv\mathbf{0}$, $\boldsymbol{\rho}'' \succeq c_\rho\mathbf{I}_3 \succ \mathbf{0}$, and $\mathbf{C}'' \succeq c_C\mathbf{I}_6 \succ \mathbf{0}$; note that cross-coupled passive Willis contrasts can have rank-deficient $\mathbf{A}$ even with positive diagonal losses), $\mathbf{M}_{\alpha,\beta}(\lambda) \succeq (\lambda-\alpha)c_A\mathbf{I}_9$ is boundedly invertible on $L^2(\Omega;\CC^9)$ for every $\lambda > \max(\alpha,\beta)$ and yields the strictly finite continuum upper bound
\begin{equation}
\alpha P_\abs + \beta P_{P\to S} \le \inf_{\lambda > \max(\alpha,\beta)} D_{\alpha,\beta}(\lambda) = \inf_{\lambda > \max(\alpha,\beta)} \frac{\omega\lambda^2}{8}\left\langle \mathbf{Y}_P^\inc,\; \mathbf{M}_{\alpha,\beta}(\lambda)^{-1}\mathbf{Y}_P^\inc\right\rangle_\Omega < \infty.
\label{eq:ls_qcqp}
\end{equation}
\item \textbf{Lossless-inertia continuum divergence and finite-subspace dual ceiling:}
\begin{itemize}
\item \emph{Continuum divergence of the restricted dual ($\mathbf{A}_{ff} = \mathbf{0}$, $\lambda > \max(\alpha,\beta)$):} Suppose the active source space $\mathcal{J}_{\mathrm{act}}$ contains the compactly supported longitudinal gradient force sources $\{(\nabla\phi,\mathbf{0}) : \phi\in C_c^\infty(B_{r_0}(\mathbf{x}_0))\}$ for some open ball $B_{r_0}(\mathbf{x}_0)\subset\Omega$ (e.g.\ a non-Willis obstacle with real invertible mass contrast $\Delta\boldsymbol{\rho} \neq \mathbf{0}$, or an invertible lossless contrast $\mathbf{A}=\mathbf{0}$; note that $\Delta\boldsymbol{\rho}=\mathbf{0}$ \emph{and} $\mathbf{S}\equiv\mathbf{0}$ eliminates the force sector and is treated separately in Part~4, whereas a Willis medium with $\Delta\boldsymbol{\rho}=\mathbf{0}$ and $\mathbf{S}\neq\mathbf{0}$ retains an active force sector $\mathbf{f}_{\mathrm{pol}} = i\omega\mathbf{S}^T\boldsymbol{\varepsilon}$, and a Willis contrast with real $\Delta\boldsymbol{\rho}$ can still have $\mathbf{A}_{ff}\succ\mathbf{0}$ via lossy stiffness coupling) and its dissipation block vanishes ($\mathbf{A}_{ff} = \mathbf{0}$). Then compactness of the far-field Gram operator $\mathbf{R}_P + \mathbf{R}_S$ renders the infimum of the \emph{restricted} single-constraint continuum dual family $\lambda > \max(\alpha,\beta)$ strictly infinite (a property of this restricted dual relaxation rather than divergence of physically attainable absorption; note that for degenerate objectives such as $\mathbf{A}=\mathbf{0}, (\alpha,\beta)=(1,0)$, the unrestricted equality-constraint dual admits $\lambda=0$ with value $0$, whereas the $\lambda > 1$ family diverges). Specifically, restricting to compactly supported gradient force sources $\mathbf{J} = (\nabla\phi,\mathbf{0})$ ($\phi \in C_c^\infty(B_{r_0}(\mathbf{x}_0))$, $B_{r_0}(\mathbf{x}_0)\subset\Omega$) generating spherical harmonics on $|\mathbf{k}|=k_P$ through degree $L$ proves
\begin{equation}
\inf_{\lambda > \max(\alpha,\beta)} \frac{D_{\alpha,\beta}(\lambda)}{I_P} \ge \max(\alpha,\beta)\,\frac{\pi(L+1)^2}{k_P^2} \xrightarrow{L\to\infty} +\infty.
\label{eq:qcqp_divergence}
\end{equation}
(In particular, inserting artificial Tikhonov regularization $\varepsilon\|\mathbf{R}\|\mathbf{I}$ into $\mathbf{M}_{\alpha,\beta}(\lambda)$ strictly decreases the dual value and destroys the general weak-duality upper-bound certificate of this relaxation: at $\mathbf{A}_{ff}=\mathbf{0}$ it can fall strictly below physically attainable conversion $P_{P\to S}$ or absorption, even though in degenerate zero-objective cases such as $\mathbf{A}=\mathbf{0}, (\alpha,\beta)=(1,0)$ any nonnegative value still bounds the identically zero physical absorption.)
\item \emph{Finite-subspace ceiling:} On any specified finite-dimensional active polarization subspace $\mathcal{V}_N \subset \mathcal{J}_{\mathrm{act}}$ (e.g.\ a fixed multipole truncation $\ell\le L$ with a specified finite radial basis, or an unregularized Galerkin basis) on which $\mathbf{M}_{\alpha,\beta}(\lambda)|_{\mathcal{V}_N} \succ 0$, the restricted dual ceiling
\[
\inf_{\lambda>\max(\alpha,\beta)}\frac{\omega\lambda^2}{8}\left\langle\Pi_{\mathcal{V}_N}\mathbf{Y}_P^\inc,\;\left(\mathbf{M}_{\alpha,\beta}(\lambda)|_{\mathcal{V}_N}\right)^{-1}\Pi_{\mathcal{V}_N}\mathbf{Y}_P^\inc\right\rangle
\]
is a strictly finite, valid upper bound for every solution lying in $\mathcal{V}_N$ (weak duality permits slack; e.g., a lossless radiating longitudinal source has $P_\abs = 0$ while the dual value for $\alpha=1,\beta=0$ is positive).
\end{itemize}
\item \textbf{Non-Willis pure viscoelastic stiffness contrast ($\Delta\boldsymbol{\rho} = \mathbf{0}$, $\mathbf{S}\equiv\mathbf{0}$, bounded invertible $\Delta\mathbf{C}$ with $\mathbf{C}'' \succeq c_C\mathbf{I}_6 \succ \mathbf{0}$):} When $\Delta\boldsymbol{\rho} = \mathbf{0}$ and $\mathbf{S}\equiv\mathbf{0}$, the force polarization vanishes identically ($\mathbf{f}_{\mathrm{pol}}\equiv\mathbf{0}$), so $\mathbf{A} = \mathbf{A}_{\varepsilon\varepsilon} = \ImH(\Delta\mathbf{C}^{-1}) \succeq c_A\mathbf{I}_6 \succ \mathbf{0}$ is uniformly coercive on $L^2(\Omega;\CC^6)$. Both the radiation-dressed continuum ceiling \eqref{eq:ls_qcqp} and the closed-form local material-volume ceiling (dropping $\mathbf{R}\succeq 0$ at $\lambda^* = 2$) are strictly finite:
\begin{equation}
\sigma_\abs^{(P)} \le \frac{k_P}{\rho_0 c_P^2}\int_\Omega (\hat{\mathbf{k}}\hat{\mathbf{k}}):\left[\ImH(\Delta\mathbf{C}^{-1})\right]^{-1}:(\hat{\mathbf{k}}\hat{\mathbf{k}})\,dV,
\label{eq:local_vol_abs}
\end{equation}
and identically with $\sym(\hat{\mathbf{e}}\hat{\mathbf{k}})$ and $k_S/(\rho_0 c_S^2)$ for incident S-waves.
\end{enumerate}
\end{numberedthm}

\section{The largest coupling of a small scatterer (Theorem 3)}
\label{sec:thm3}

A scatterer much smaller than the wavelength responds to the local displacement, strain, and rotation of the incident wave with a force, a symmetric moment, and a torque. The larger these responses, the more power it radiates, and a passive scatterer cannot radiate more than it takes from the wave. This limits each response, and the limit depends on how efficiently each source radiates P- and S-waves. The proofs are in Appendix~\ref{app:proof3}.

Consider a subwavelength (first-gradient) passive, reciprocal 3D elastic meta-atom in an isotropic host at $\omega > 0$. In the canonical time-reversal-even 12-component first-gradient field vector $\mathbf{Y} = (\mathbf{u}, e_0, \mathbf{e}_\dev, \boldsymbol{\theta})^T \in \CC^3 \oplus \CC \oplus \CC^5 \oplus \CC^3$ and induced multipole vector $\mathbf{Q} = (\mathbf{F}, M_0, \mathbf{M}_\dev, \mathbf{N})^T = \boldsymbol{\alpha}_{\mathrm{el}}(\omega)\mathbf{Y}^\inc(\mathbf{0})$ generating equivalent body force $\mathbf{f}_{\mathrm{ind}}(\mathbf{x}) = \mathbf{F}\delta(\mathbf{x}) - \nabla\cdot(\mathbf{M}^{\mathrm{tot}}\delta(\mathbf{x}))$ with $M_{ij}^{\mathrm{tot}} = \frac{1}{\sqrt{3}}M_0\delta_{ij} + M_{ij}^\dev - \frac{1}{2}\epsilon_{ijk}N_k$, extinction power is $P_\ext = \frac{\omega}{2}\mathbf{Y}^{\inc\dagger}\ImH(\boldsymbol{\alpha}_{\mathrm{el}})\mathbf{Y}^\inc$. Partition the force-to-gradient Willis blocks of $\boldsymbol{\alpha}_{\mathrm{el}}$ into the $3\times 1$ isotropic (bulk) vector $\boldsymbol{\alpha}_W^{(0)} := \boldsymbol{\alpha}_{F,e_0}$, the $3\times 5$ deviatoric (shear) matrix $\boldsymbol{\alpha}_W^{(2)} := \boldsymbol{\alpha}_{F,\mathbf{e}_\dev}$, and the $3\times 3$ chiral Cosserat force--rotation matrix $\boldsymbol{\alpha}_W^{(\rot)} := \boldsymbol{\alpha}_{F,\boldsymbol{\theta}}$.

\begin{numberedthm}[$12\times 12$ Cosserat--Willis Radiation-Reaction Bounds, $3\times 3$ Loewner Ellipsoid, and Directional Absorption Asymmetry]{3}
\label{thm:3}
For every passive, reciprocal 3D first-gradient meta-atom in an isotropic host ($\kappa > 2/\sqrt{3}$):
\begin{enumerate}
\item \textbf{Exact 4-channel $SO(3)$-irreducible radiation-reaction matrix:} $P_\rad = \frac{\omega}{2}\mathbf{Q}^\dagger\mathbf{R}_{\mathrm{el}}(\omega)\mathbf{Q}$ with diagonal $\mathbf{R}_{\mathrm{el}} = \diag(r_1\mathbf{I}_3, r_0, r_2\mathbf{I}_5, r_\rot\mathbf{I}_3)$ and
\begin{align}
r_1 &= \frac{\omega(1 + 2\kappa^3)}{12\pi\rho_0 c_P^3},\qquad
r_0 = \frac{\omega^3}{12\pi\rho_0 c_P^5}, \nonumber\\
r_2 &= \frac{\omega^3(2 + 3\kappa^5)}{60\pi\rho_0 c_P^5},\qquad
r_\rot = \frac{\omega^3\kappa^5}{24\pi\rho_0 c_P^5} = \frac{\omega^3}{24\pi\rho_0 c_S^5}.
\label{eq:Rel_entries}
\end{align}
\item \textbf{Passivity and reciprocity equivalence:} Betti reciprocity holds iff $\boldsymbol{\alpha}_{\mathrm{el}}^T = \boldsymbol{\alpha}_{\mathrm{el}}$, and passivity holds iff $\mathbf{T} := \mathbf{R}_{\mathrm{el}}^{1/2}\boldsymbol{\alpha}_{\mathrm{el}}\mathbf{R}_{\mathrm{el}}^{1/2}$ ($\mathbf{T}^T = \mathbf{T}$) satisfies $\ImH(\mathbf{T}) \succeq \mathbf{T}^\dagger\mathbf{T} \iff \|\mathbf{S}\|_\op \le 1$, where $\mathbf{S} := \mathbf{I}_{12} + 2i\mathbf{T}$ ($\mathbf{S}^T = \mathbf{S}$, unitary iff lossless).
\item \textbf{Sharp $3\times 3$ Loewner Willis ellipsoid and individual ceilings:}
\begin{equation}
r_1 r_0\,\boldsymbol{\alpha}_W^{(0)}\boldsymbol{\alpha}_W^{(0)\dagger} + r_1 r_2\,\boldsymbol{\alpha}_W^{(2)}\boldsymbol{\alpha}_W^{(2)\dagger} + r_1 r_\rot\,\boldsymbol{\alpha}_W^{(\rot)}\boldsymbol{\alpha}_W^{(\rot)\dagger} \preceq \frac{1}{4}\mathbf{I}_3,
\label{eq:willis_loewner}
\end{equation}
implying the sharp individual ceilings (relative to the longitudinal-only fluid radiation-reaction normalization $\alpha_{W,\mathrm{fluid}}^{\max} = 6\pi\rho_0 c_P^4/\omega^2$ \cite{quan2018}):
\begin{align}
\|\boldsymbol{\alpha}_W^{(0)}\|_2 &\le \frac{6\pi\rho_0 c_P^4}{\omega^2\sqrt{1+2\kappa^3}} = \frac{\alpha_{W,\mathrm{fluid}}^{\max}}{\sqrt{1+2\kappa^3}}, \label{eq:willis_bulk}\\
\|\boldsymbol{\alpha}_W^{(2)}\|_\op &\le \frac{6\sqrt{5}\,\pi\rho_0 c_P^4}{\omega^2\sqrt{(1+2\kappa^3)(2+3\kappa^5)}}, \qquad
\|\boldsymbol{\alpha}_W^{(\rot)}\|_\op \le \frac{6\sqrt{2}\,\pi\rho_0 c_P^4}{\omega^2\kappa^{5/2}\sqrt{1+2\kappa^3}}. \label{eq:willis_shear_chiral}
\end{align}
The full Loewner boundary $\mathbf{T}_{1,\perp}\mathbf{T}_{1,\perp}^\dagger = \frac{1}{4}\mathbf{I}_3$ (where $\mathbf{T}_{1,\perp}$ is the $3\times 9$ block of $\mathbf{T}$ between the force and the nine strain and rotation components) and all three individual ceilings \eqref{eq:willis_bulk}--\eqref{eq:willis_shear_chiral} are attained simultaneously by an explicit lossless reciprocal $12\times 12$ scattering matrix $\mathbf{S}_{\mathrm{Loewner}}$ (having $\sigma_\abs \equiv 0$).
\item \textbf{Sharp 3D directional absorption contrast ceilings (distinct dissipative extrema):} For opposite incidence $\pm\hat{\mathbf{z}}$ (with a common transverse linear polarization $\hat{\mathbf{e}}\perp\hat{\mathbf{z}}$ for the S-wave pair),
\begin{align}
\left|\sigma_\abs^{(P)}(+\hat{\mathbf{z}}) - \sigma_\abs^{(P)}(-\hat{\mathbf{z}})\right| &\le \frac{2\pi}{k_P^2}\sqrt{\frac{3}{1+2\kappa^3}\left(1 + \frac{10}{2+3\kappa^5}\right)}, \label{eq:dir_abs_P}\\
\left|\sigma_\abs^{(S)}(+\hat{\mathbf{z}}) - \sigma_\abs^{(S)}(-\hat{\mathbf{z}})\right| &\le \frac{\pi}{k_S^2}\sqrt{\frac{3\kappa^3}{1+2\kappa^3}\left(6 + \frac{30\kappa^5}{2+3\kappa^5}\right)}. \label{eq:dir_abs_S}
\end{align}
Lossless scatterers satisfy $\mathbf{S}^\dagger\mathbf{S}=\mathbf{I}_{12}$ and hence have zero absorption contrast; instead, \eqref{eq:dir_abs_P} and \eqref{eq:dir_abs_S} are attained separately by distinct dissipative rank-1 complex symmetric partial isometries $\mathbf{S}_{\mathrm{opt}}^{(P)} = \mathbf{w}_P^*\mathbf{w}_P^\dagger$ and $\mathbf{S}_{\mathrm{opt}}^{(S)} = \mathbf{w}_S^*\mathbf{w}_S^\dagger$, with unit vectors $\mathbf{w}_P$ and $\mathbf{w}_S$ of the form $(\hat{\mathbf{e}}_1 - i\hat{\mathbf{e}}_2)/\sqrt{2}$, where $\hat{\mathbf{e}}_1$ and $\hat{\mathbf{e}}_2$ are the normalized vectors $\mathbf{v}_{\mathrm{odd}}$ and $\mathbf{v}_{\mathrm{even}}$ of Step~3 of the proof for the P-wave and for the S-wave.
\end{enumerate}
\end{numberedthm}

\begin{lemma}[Complex Row-Isometry Symmetric Unitary Completion]
\label{lem:complex_completion}
Let $\mathbf{U} \in \CC^{3\times 9}$ be any complex row-isometry ($\mathbf{U}\mathbf{U}^\dagger = \mathbf{I}_3$), and let $\mathbf{Q} \in \CC^{9\times 6}$ have orthonormal columns spanning $\ker(\mathbf{U})$ ($\mathbf{Q}^\dagger\mathbf{Q} = \mathbf{I}_6$, $\mathbf{U}\mathbf{Q} = \mathbf{0}$, $\mathbf{Q}\mathbf{Q}^\dagger = \mathbf{I}_9 - \mathbf{U}^\dagger\mathbf{U}$). Then for any $6\times 6$ complex symmetric unitary $\mathbf{W}$ ($\mathbf{W}^T = \mathbf{W}$, $\mathbf{W}\mathbf{W}^\dagger = \mathbf{I}_6$; e.g.\ $\mathbf{W}=\mathbf{I}_6$), the completion
\[
\mathbf{S} := \begin{pmatrix} \mathbf{0}_3 & \mathbf{U} \\ \mathbf{U}^T & \mathbf{S}_{\perp\perp} \end{pmatrix}, \qquad \mathbf{S}_{\perp\perp} := \mathbf{Q}^*\mathbf{W}\mathbf{Q}^\dagger,
\]
maps $\ker(\mathbf{U})$ isometrically onto the conjugate subspace $\overline{\ker(\mathbf{U})} = \ker(\mathbf{U}^*)$ and satisfies $\mathbf{S}^T = \mathbf{S}$ and $\mathbf{S}\mathbf{S}^\dagger = \mathbf{S}^\dagger\mathbf{S} = \mathbf{I}_{12}$ identically.
\end{lemma}

\begin{remark}[Scattering-matrix attainability vs.\ physical synthesis]
\label{rem:thm3_scope}
Parts~(3) and~(4) prove exact attainability within the passive, reciprocal $12\times 12$ first-gradient scattering-matrix class ($\mathbf{S}^T=\mathbf{S}$, $\|\mathbf{S}\|_\op\le 1$), equivalently first-gradient point polarizability tensors $\boldsymbol{\alpha}_{\mathrm{el}} = \mathbf{R}_{\mathrm{el}}^{-1/2}\frac{\mathbf{S}-\mathbf{I}_{12}}{2i}\mathbf{R}_{\mathrm{el}}^{-1/2}$. Synthesizing a finite-size subwavelength elastic meta-atom whose resonant tensor approaches these optimal values while suppressing multipoles beyond first-gradient order is a separate physical design problem.
\end{remark}

\section{Barriers for Rayleigh waves (Theorems 4A--4D)}
\label{sec:thm4}

A barrier on the surface can weaken a Rayleigh wave only by radiating waves itself, and part of what it radiates goes into the interior of the solid. This section computes how the radiated power divides, in closed form for line forces, and derives what a passive reciprocal barrier can do. Theorem~4A(1) treats a single resonator on the surface of a three-dimensional half-space. All other statements concern plane strain, where the barrier is a line perpendicular to the direction of the wave. The proofs are in Appendix~\ref{app:proof4}.

Consider the traction-free isotropic elastic half-space $z \le 0$ ($\nu \in (-1,1/2)$, $\kappa > 2/\sqrt{3}$, $q := \kappa^{-2} = \frac{1-2\nu}{2(1-\nu)} \in (0, 3/4)$) \cite{lamb1904,miller1955}. Let $s := k_\parallel / k_S$ denote normalized horizontal slowness, $\gamma_P(s) = \sqrt{s^2 - q}$ ($-i\sqrt{q-s^2}$ for $|s|<\sqrt{q}$), $\gamma_S(s) = \sqrt{s^2 - 1}$ ($-i\sqrt{1-s^2}$ for $|s|<1$), and $R(s) := (2s^2-1)^2 - 4s^2\gamma_P(s)\gamma_S(s)$ the Rayleigh secular function with unique positive real physical root $s_R(\nu) = c_S/c_R(\nu) > 1$ (handling the integrable $\nu=0$ branch-point coincidence $q=1/2$ explicitly in the proof of Lemma~\ref{lem:lamb_cauchy}). Define the exact Lamb-1904 pole-to-total Rayleigh radiation fractions for a 3D vertical surface point force and 2D plane-strain vertical/horizontal line forces:
\begin{align}
\eta_R^{\mathrm{3D},z}(\nu) &:= \frac{I_R^{\mathrm{3D},z}}{I_R^{\mathrm{3D},z} + I_\bulk^{\mathrm{3D},z}}, &
I_R^{\mathrm{3D},z} &= \frac{\pi s_R \gamma_P(s_R)}{|R'(s_R)|}, &
I_\bulk^{\mathrm{3D},z} &= \int_0^1 \operatorname{Im}\!\left[-\frac{s\gamma_P(s)}{R(s)}\right]ds, \label{eq:eta_3Dz}\\
\eta_{z,x}(\nu) &:= \frac{I_R^{z,x}}{I_R^{z,x} + I_\bulk^{z,x}}, &
I_R^{z,x} &= \frac{\pi \gamma_{P,S}(s_R)}{|R'(s_R)|}, &
I_\bulk^{z,x} &= \int_0^1 \operatorname{Im}\!\left[-\frac{\gamma_{P,S}(s)}{R(s)}\right]ds. \label{eq:eta_2D}
\end{align}
At $\nu = 0.25$, $\eta_R^{\mathrm{3D},z} = 0.6736$ (reproducing Miller \& Pursey's classical $67.4\%$ partition \cite{miller1955}), $\eta_z = 0.4893$, and $\eta_x = 0.2271$. We first prove via Cauchy contour integration that the 2D total radiation integrals evaluate in closed form, resolving global ordering, monotonicity, and uniqueness of the auxetic critical point purely analytically:

\begin{lemma}[Exact Closed-Form 2D Lamb Partition, Global Dominance, and Monotonicity]
\label{lem:lamb_cauchy}
For every thermodynamically admissible Poisson ratio $\nu \in (-1,1/2)$:
\begin{enumerate}
\item \textbf{Exact total radiation identity:} Both 2D Lamb total radiation integrals equal $\frac{\pi(1-\nu)}{2}$ identically:
\begin{equation}
I_R^z(\nu) + I_\bulk^z(\nu) = I_R^x(\nu) + I_\bulk^x(\nu) = \frac{\pi(1-\nu)}{2},
\label{eq:lamb_cauchy_id}
\end{equation}
so $\eta_z(\nu) = \frac{2\gamma_P(s_R)}{(1-\nu)|R'(s_R)|}$ and $\eta_x(\nu) = \frac{2\gamma_S(s_R)}{(1-\nu)|R'(s_R)|}$ admit closed-form algebraic expressions free of branch-cut integrals.
\item \textbf{Global vertical dominance:} $\eta_z(\nu)/\eta_x(\nu) = \gamma_P(s_R)/\gamma_S(s_R) = \sqrt{(s_R^2-\kappa^{-2})/(s_R^2-1)} > 1$, so $\eta_z(\nu) > \eta_x(\nu)$ strictly for all $\nu \in (-1,1/2)$.
\item \textbf{Strict global monotonicity and unique critical root $\nu_c$:} Parameterizing by $x := s_R(\nu)^2 \in (x_{\min}, x_{\max})$ ($x_{\min} \approx 1.095744 > \frac{12}{11}$, $x_{\max} \approx 2.107160 > 2$), $R(s_R)=0$ yields $q(x) = \frac{16x^3-24x^2+8x-1}{16x^2(x-1)}$ with $\frac{dq}{dx} = \frac{P_3(x)}{16x^3(x-1)^2} > 0$ ($P_3(1+u) := 8u^3+8u^2+3u+1 > 0$ for $u := x-1 > 0$), and
\begin{align}
\eta_z(x) &= \frac{(2x-1)^4(8x^2-8x+1)}{16\,x^{5/2}\sqrt{x-1}\,P_3(x)}, \qquad
\eta_x(x) = \frac{\sqrt{x-1}\,(2x-1)^2(8x^2-8x+1)}{4\,x^{3/2}\,P_3(x)}, \nonumber\\
\eta_z(x)+\eta_x(x) &= \frac{(2x-1)^2(8x^2-8x+1)^2}{16\,x^{5/2}\sqrt{x-1}\,P_3(x)}.
\label{eq:eta_algebraic}
\end{align}
All three functions $\eta_z(\nu)$, $\eta_x(\nu)$, and $\eta_z(\nu)+\eta_x(\nu)$ are strictly decreasing on $(-1,1/2)$, and $\eta_z(\nu)+\eta_x(\nu)=1$ possesses a unique root $\nu_c \approx -0.096158479554$ ($x_c = s_R(\nu_c)^2 \approx 1.368172457279$, the unique root in $(x_{\min}, x_{\max})$ of the degree-$12$ integer polynomial $(2x-1)^4(8x^2-8x+1)^4 - 256\,x^5(x-1)P_3(x)^2 = 0$; $\eta_z(\nu_c) \approx 0.599408$, $\eta_x(\nu_c) \approx 0.400592$).
\end{enumerate}
\end{lemma}

\emph{Notation for Theorems~4A--4D.} In three dimensions, the cross-widths $W_\ext$, $W_{R\to R}$, $W_\abs$, and $W_{R\to\bulk}$ are the power that is taken from the incident Rayleigh wave, scattered into Rayleigh waves, absorbed, and radiated into the interior, each divided by the incident power per unit length of the wave crest. In plane strain, $T$ is the transmission amplitude, and $R_+$ and $R_-$ are the reflection amplitudes for incident waves that travel in the $+x$ and in the $-x$ direction. They are normalized so that $|T|^2$ and $|R_\pm|^2$ are fractions of the incident power. $A$ and $C_{R\to\bulk}$ are the fractions that are absorbed and radiated into the interior. The matrix $\mathbf{G}^{\mathrm{2D}}(x)$ gives the surface displacement at $x$ caused by line forces at $x=0$. With $\mathbf{G} := \ImH\mathbf{G}^{\mathrm{2D}}(0)$, the local scattering matrix $\mathbf{S}_{\mathrm{loc}} := \mathbf{I}_2 + 2i\,\mathbf{G}^{1/2}\boldsymbol{\alpha}\mathbf{G}^{1/2}$ is a dimensionless form of the contact response $\boldsymbol{\alpha}$. The footings $V_M$ in Theorem~4D are spanned by the tractions $P_m(2x/w)\mathbf{e}_z$ and $P_m(2x/w)\mathbf{e}_x$ with $0\le m\le M$, where $P_m$ are the Legendre polynomials. The Rayleigh wavelength is $\lambda_R = 2\pi/k_R$.

\begin{numberedthm}[Force-Only Single-Line Rayleigh Metabarriers and Auxetic Transition]{4A--4C}
\label{thm:4ABC}
The following bounds hold.
\begin{enumerate}
\item \textbf{3D isolated vertical surface resonator (Theorem 4A):} Any passive point-contact vertical resonator ($F_z = \alpha_{zz} u_z^\inc(\mathbf{0})$) illuminated by a plane Rayleigh wave of wavenumber $k_R = \omega/c_R$ obeys the sharp cross-width ceilings:
\begin{equation}
\begin{aligned}
W_\ext &\le \frac{4\eta_R^{\mathrm{3D},z}}{k_R}, &\quad
W_{R\to R} &\le \frac{4(\eta_R^{\mathrm{3D},z})^2}{k_R}, \\
W_\abs &\le \frac{\eta_R^{\mathrm{3D},z}}{k_R}, &\quad
W_{R\to\bulk} &\le \frac{4\eta_R^{\mathrm{3D},z}(1-\eta_R^{\mathrm{3D},z})}{k_R}.
\end{aligned}
\label{eq:thm4A_3D}
\end{equation}
\item \textbf{2D force-only, moment-free single-line metabarrier embedding:} Any passive, reciprocal, subwavelength 2D line metabarrier at $x=0, z=0$ interacting solely through 2-component point forces $(F_z, F_x)$ with arbitrary $2\times 2$ radiation-dressed reciprocal contact response $\boldsymbol{\alpha} = \boldsymbol{\alpha}^T$ ($\mathbf{F} = \boldsymbol{\alpha}\mathbf{u}^\inc(\mathbf{0})$, absorbing any singular bare point-contact self-compliance into $\boldsymbol{\alpha}$, including vertical--horizontal Willis coupling $\alpha_{zx} = \alpha_{xz}$ while excluding rocking moments $M_y$ and multi-mode footprints) has $2\times 2$ Rayleigh scattering matrix $\mathbf{S}_R = \bigl(\begin{smallmatrix}T & R_- \\ R_+ & T\end{smallmatrix}\bigr)$ given identically by
\begin{equation}
\mathbf{S}_R = \mathbf{I}_2 + \mathbf{C}^\dagger(\mathbf{S}_{\mathrm{loc}} - \mathbf{I}_2)\mathbf{C}, \qquad
\mathbf{C} := [\mathbf{c}_+, \mathbf{c}_-] = \begin{pmatrix} \sqrt{\eta_z/2} & \sqrt{\eta_z/2} \\ -i\sqrt{\eta_x/2} & +i\sqrt{\eta_x/2} \end{pmatrix},
\label{eq:thm4_SR}
\end{equation}
where $\mathbf{S}_{\mathrm{loc}}^T = \mathbf{S}_{\mathrm{loc}}$, $\|\mathbf{S}_{\mathrm{loc}}\|_\op \le 1$, and $\mathbf{C}\mathbf{C}^\dagger = \diag(\eta_z, \eta_x) \prec \mathbf{I}_2$.
\item \textbf{Auxetic zero-transmission phase transition (force-only line contact):} Every passive reciprocal 2-component force-only line metabarrier obeys the sharp transmittance floor
\begin{equation}
|T| \ge \max\!\left(0,\; 1 - \eta_z(\nu) - \eta_x(\nu)\right).
\label{eq:thm4_Tmin}
\end{equation}
By Lemma~\ref{lem:lamb_cauchy}, for every substrate with $\nu > \nu_c$ ($\nu_c \approx -0.096158$, covering all non-auxetic solids $\nu \ge 0$ and weakly auxetic solids $\nu \in (\nu_c, 0)$), complete Rayleigh blocking ($T=0$) is strictly impossible ($|T|^2 \ge 8.04\%$ at $\nu = 0.25$); on strongly auxetic substrates ($\nu \le \nu_c$), $T = 0$ is achievable.
\item \textbf{Universal force-only reflectance ceiling invariance (Theorem 4B):} Within the 2-component force-only class, adding horizontal resonators and arbitrary vertical--horizontal Willis coupling cannot increase maximum Rayleigh reflectance above the pure-vertical ceiling:
\begin{equation}
|R_+|^2 \le \eta_z(\nu)^2, \qquad |R_-|^2 \le \eta_z(\nu)^2 \qquad (\text{e.g.\ } 23.94\% \text{ at } \nu = 0.25),
\label{eq:thm4B_Rmax}
\end{equation}
strictly attained by a lossless pure-vertical resonator ($\mathbf{S}_{\mathrm{loc}} = \diag(-1,+1)$).
\item \textbf{Absorption, bulk conversion, and Willis reflection asymmetry (Theorem 4C):} Within the 2-component force-only class, total absorption obeys $A \le \frac{1}{2}(\eta_z + \eta_x)$ (pure vertical: $A \le \frac{1}{2}\eta_z$, $C_{R\to\bulk} \le 2\eta_z(1-\eta_z) \le \frac{1}{2}$), and directional Willis reflection asymmetry obeys the sharp bound
\begin{equation}
|R_+ - R_-| \le 2\sqrt{\eta_z(\nu)\,\eta_x(\nu)} \qquad (\text{e.g.\ } 0.6667 \text{ at } \nu = 0.25),
\label{eq:thm4C_asym}
\end{equation}
attained by lossless reciprocal cross-coupling $\mathbf{S}_{\mathrm{loc}} = \bigl(\begin{smallmatrix}0 & 1 \\ 1 & 0\end{smallmatrix}\bigr)$.
\end{enumerate}
\end{numberedthm}

\begin{numberedthm}[Paley--Wiener Finite-Footprint Strict Bulk-Leakage Theorem and Super-Oscillatory Converse]{4D}
\label{thm:4D}
Consider any passive 2D plane-strain metabarrier coupled to $z=0$ on a finite contact footprint $I_w := [-w/2, w/2]$ ($0 < w < \infty$) via surface traction $\mathbf{t} = (t_z, t_x)^T \in L^2(I_w; \CC^2)$. Decompose its radiated power operator into Rayleigh (rank $\le 2$) and bulk components: $\mathcal{G}_\rad = \mathcal{G}_R + \mathcal{G}_\bulk$, with Rayleigh radiation fraction $\eta(\mathbf{t}) := \langle\mathbf{t},\mathcal{G}_R\mathbf{t}\rangle / \langle\mathbf{t},\mathcal{G}_\rad\mathbf{t}\rangle$.
\begin{enumerate}
\item \textbf{Pointwise strict bulk leakage:} For every nonzero $\mathbf{t} \in L^2(I_w;\CC^2)$, $\langle\mathbf{t},\mathcal{G}_\bulk\mathbf{t}\rangle > 0$ strictly, hence $\eta(\mathbf{t}) < 1$. No finite-footprint passive metabarrier can scatter a Rayleigh wave with zero bulk P+S leakage.
\item \textbf{Uniform finite-subspace ceiling:} On any finite-dimensional traction subspace $V_M \subset L^2(I_w;\CC^2)$ (e.g.\ flat footing $V_0$, force-plus-rocking footing $V_1$, or any $N$-footing array), $\eta_{\max}(V_M,\nu) := \max_{\mathbf{t}\in V_M\setminus\{\mathbf{0}\}} \eta(\mathbf{t}) < 1$ strictly. For the uniform flat footing $V_0$, its two generically nonzero eigenvalues converge smoothly to $(\eta_z(\nu), \eta_x(\nu))$ as $k_R w \to 0$, vanish identically at the sinc zeros $k_R w = 2\pi m$ ($m\in\mathbb{Z}_+$), and oscillate non-monotonically at larger $k_R w$.
\item \textbf{Super-oscillatory escape converse ($s_R > 1$):} Over unconstrained $L^2(I_w;\CC^2)$, we have $\sup_{\mathbf{t}\neq\mathbf{0}} \eta(\mathbf{t}) = 1$. The supremum is approached by the Legendre modes $t_m(x) = P_m(2x/w)\mathbf{e}_z$, with $\langle t_m,\mathcal{G}_\bulk t_m\rangle / \langle t_m,\mathcal{G}_R t_m\rangle \le (I_\bulk^z/I_R^z)\,s_R^{-2m}(1+O(m^{-1})) \to 0$ as $m \to \infty$.
\end{enumerate}
\end{numberedthm}

\begin{corollary}[Multi-Channel Escape from the Force-Only $\nu_c$ Blocking Threshold]
\label{cor:4E}
Strict pointwise bulk leakage ($\eta(\mathbf{t}) < 1$) does \emph{not} imply a positive transmission floor whenever a realizable contact subspace achieves $\eta_{\mathrm{even}} + \eta_{\mathrm{odd}} \ge 1$---including both two-channel and three-channel contacts beyond the 2-component force-only pair $(F_z, F_x)$. Define the plane-strain reflection operator $(\mathcal{P}\mathbf{t})(x) := (t_z(-x), -t_x(-x))^T$ on $L^2(I_w;\CC^2)$ (so $F_z\delta(x)\mathbf{e}_z$ and $P_0(2x/w)\mathbf{e}_z$ are even, while $F_x\delta(x)\mathbf{e}_x$, rocking moment $-M_y\delta'(x)\mathbf{e}_z$, and $P_1(2x/w)\mathbf{e}_z$ are odd). Consider any passive reciprocal metabarrier coupled through a \emph{finite-dimensional, real, conjugation-invariant}, reflection-symmetric contact subspace $\mathcal{V} \subset L^2(I_w;\CC^2)$ ($\dim\mathcal{V} < \infty$, $\mathcal{V} = \overline{\mathcal{V}}$, $\mathcal{P}\mathcal{V} = \mathcal{V}$, spanned by a real even/odd basis) whose rank-2 Rayleigh radiation operator has attained even- and odd-parity Rayleigh maxima $(\eta_{\mathrm{even}}, \eta_{\mathrm{odd}}) \in (0,1)^2$ (the largest values of $\eta(\mathbf{t})$ over the even and over the odd $\mathbf{t}\in\mathcal{V}$). (Finite dimensionality guarantees both attainment of $(\eta_{\mathrm{even}},\eta_{\mathrm{odd}})$ and closed range, so passivity $\ImH\mathbf{A}\succeq\mathbf{A}^\dagger\mathbf{G}\mathbf{A}$ of the contact response $\mathbf{A}$ on $\mathcal{V}$, with the radiation matrix $\mathbf{G} := \mathcal{G}_\rad|_{\mathcal{V}}\succ\mathbf{0}$ and $\mathbf{A}=\mathbf{A}^T$, forces $\ker\mathbf{A}=\ker\mathbf{A}^\dagger$ and $\operatorname{ran}\mathbf{A} = \overline{\operatorname{ran}\mathbf{A}}$, making conjugation invariance necessary for reciprocal realizability; on an infinite-dimensional real subspace, any realizable even/odd pair attaining $\eta_{\mathrm{even}}+\eta_{\mathrm{odd}}\ge 1$ still achieves $T=0$ by restricting the passive reciprocal response to its 2D finite-dimensional real span.) Then the exact multi-channel embedding over passive reciprocal contractions $\mathbf{S}_{\mathrm{loc}}$ on $\mathcal{V}$ yields
\begin{equation}
|T| \ge \max\!\left(0,\; 1 - \eta_{\mathrm{even}} - \eta_{\mathrm{odd}}\right), \qquad
|R_\pm|^2 \le \left[\max(\eta_{\mathrm{even}},\eta_{\mathrm{odd}})\right]^2, \qquad
|R_+ - R_-| \le 2\sqrt{\eta_{\mathrm{even}}\,\eta_{\mathrm{odd}}}.
\label{eq:cor4E_multichannel}
\end{equation}
(Note that if the scatterer's local impedance $\mathbf{S}_{\mathrm{loc}}$ itself is mirror-symmetric under $\mathcal{P}$, then parity-mixing terms vanish and $R_+ - R_- \equiv 0$, whereas parity-mixing Willis coupling in $\mathbf{S}_{\mathrm{loc}}$ on a symmetric real contact subspace attains $|R_+ - R_-| = 2\sqrt{\eta_{\mathrm{even}}\,\eta_{\mathrm{odd}}}$.) Consequently, $T = 0$ is achievable even on non-auxetic substrates ($\nu = 0.25$) whenever $\eta_{\mathrm{even}} + \eta_{\mathrm{odd}} \ge 1$:
\begin{enumerate}
\item \emph{Subwavelength rocking-moment point limits $(F_z, M_y)$ (two channels) and $(F_z, F_x, M_y)$ (three channels) as $k_R w \to 0$:} Note that point forces and moments lie outside $L^2(I_w)$ and represent the $k_R w \to 0$ limit of finite-width contact subspaces (by continuity of the radiation Gram eigenvalues; Part~(2) below gives an explicit finite-width $L^2(I_w)$ realization). A surface rocking moment $M_y$ ($t_z(x) = -M_y\delta'(x)$) has odd parity and exact Cauchy total radiation integral $I_M^{\mathrm{tot}}(\nu) = \frac{\pi(7 - 12\nu + 8\nu^2)}{16}$ and Rayleigh part $I_R^M = \pi s_R^2\gamma_P(s_R)/|R'(s_R)|$, giving the Rayleigh fraction $\eta_M := I_R^M/I_M^{\mathrm{tot}}$ with $\eta_M(0.25) \approx 0.771792$ alone---so even the \emph{two-channel} contact $(F_z, M_y)$ already gives $\eta_z + \eta_M \approx 0.489297 + 0.771792 = 1.261089 > 1$ and attains $T=0$. Including the odd horizontal force $F_x$ yields the \emph{three-channel} contact $(F_z, F_x, M_y)$ with $\eta_{\mathrm{odd}}(0.25) \approx 0.782636$ and $\eta_{\mathrm{even}} + \eta_{\mathrm{odd}} \approx 1.271932 > 1$: the passive reciprocal contraction $\mathbf{S}_{\mathrm{loc}} = (1 - 2/(\eta_{\mathrm{even}}+\eta_{\mathrm{odd}}))\mathbf{I}_3 \approx -0.572411\,\mathbf{I}_3$ achieves $T = 0$ identically, and lossless $\mathbf{S}_{\mathrm{loc}}$ ($+1$ even, $-1$ odd) achieves $|R_\pm|^2 = \eta_{\mathrm{odd}}^2 \approx 0.612519$ ($61.25\%$ vs.\ $23.94\%$ force-only).
\item \emph{Two-mode vertical Legendre footing $(P_0, P_1)$ (two channels) at $k_R w = 0.5$ ($\nu = 0.25$, width $0.08\,\lambda_R$):} Parity orthogonality on this real two-channel basis gives $\eta_0 \approx 0.485554$ and $\eta_1 \approx 0.770673$, so $\eta_0 + \eta_1 \approx 1.256227 > 1$ and $\mathbf{S}_{\mathrm{loc}} = (1 - 2/(\eta_0+\eta_1))\mathbf{I}_2 \approx -0.592069\,\mathbf{I}_2$ yields $T = 0$ identically.
\end{enumerate}
\end{corollary}

\section{Homogenized Willis media (Theorem 5)}
\label{sec:thm5}

The last result concerns a homogeneous medium and not an obstacle in a host. We express passivity and causality by the assumption that a certain $9\times9$ matrix, built from stiffness, density, and Willis coupling, is a Herglotz function of the frequency: it is analytic in the upper half-plane and has a positive semidefinite imaginary part there. Such a function is determined by a positive matrix measure. Its diagonal blocks describe how stiffness and density vary with frequency, and its off-diagonal block describes the coupling. Positivity bounds the off-diagonal block by the diagonal ones. In this section $\mathbf{S}(\omega)$ is the Willis coupling and not a scattering matrix. The proof is in Appendix~\ref{app:proof5}.

Consider a linear, causal, passive, reciprocal, spatially homogeneous effective 3D Willis continuum \cite{srivastava2015,muhlestein2016,muhafra2023} with Mandel constitutive relations
\begin{equation}
\boldsymbol{\sigma} = \mathbf{C}(\omega)\boldsymbol{\varepsilon} + \mathbf{S}(\omega)\mathbf{v}, \qquad
\mathbf{p} = \mathbf{S}(\omega)^T\boldsymbol{\varepsilon} + \boldsymbol{\rho}(\omega)\mathbf{v}, \qquad
\mathbf{C}^T = \mathbf{C},\quad \boldsymbol{\rho}^T = \boldsymbol{\rho},
\label{eq:willis_constit}
\end{equation}
where local time-averaged dissipation is $p_{\mathrm{diss}} = \frac{\omega}{2}\operatorname{Im}(\mathbf{p}\cdot\mathbf{v}^* - \boldsymbol{\sigma}:\boldsymbol{\varepsilon}^*) \ge 0$ ($\mathbf{D} = +\mathbf{S}^T$ from boundary work under $e^{-i\omega t}$; lossless reactive Willis coupling is purely imaginary). We impose standing hypotheses \textbf{(H5)}:
\begin{enumerate}
\item[(i)] $\mathbf{C}(\omega) = \mathbf{C}(\omega)^T$, $\boldsymbol{\rho}(\omega) = \boldsymbol{\rho}(\omega)^T$, and $\mathbf{S}(\omega)$ are analytic in $\CC_+$ with reality symmetry $\mathbf{X}(-\omega^*) = \mathbf{X}(\omega)^*$;
\item[(ii)] \emph{Upper-half-plane Herglotz passivity:} The complex symmetric $9\times 9$ elastodynamic Herglotz matrix \cite{srivastava2015,muhlestein2016}
\begin{equation}
\mathcal{H}(\omega) := \begin{pmatrix} -\omega^{-1}\mathbf{C}(\omega) & +i\mathbf{S}(\omega) \\ +i\mathbf{S}(\omega)^T & +\omega\boldsymbol{\rho}(\omega) \end{pmatrix} = \mathcal{H}(\omega)^T
\label{eq:M_herglotz}
\end{equation}
is a matrix Herglotz--Nevanlinna function on $\CC_+$, i.e.\ $\ImH\mathcal{H}(\omega) \succeq \mathbf{0}$ for all $\omega \in \CC_+$. (On the positive real axis $\omega = \xi > 0$ away from lossless poles, $\ImH\mathcal{H}(\xi) = \mathbf{U}(\xi)^\dagger\mathbf{A}(\xi)\mathbf{U}(\xi) \succeq \mathbf{0}$ with $\mathbf{U}(\xi) := \diag(\xi^{-1/2}\mathbf{I}_6,\allowbreak -i\xi^{1/2}\mathbf{I}_3)$ recovers local dissipation passivity $\mathbf{A}(\xi) := \bigl(\begin{smallmatrix}-\operatorname{Im}\mathbf{C}(\xi) & i\operatorname{Re}\mathbf{S}(\xi) \\ -i\operatorname{Re}\mathbf{S}(\xi)^T & +\operatorname{Im}\boldsymbol{\rho}(\xi)\end{smallmatrix}\bigr) \succeq \mathbf{0}$, while $\ImH\mathcal{H}(\omega)\succeq \mathbf{0}$ on all of $\CC_+$ also enforces positive-semidefinite spectral masses at lossless real-axis poles and excludes unphysical models such as $\mathbf{C}(\omega) = (C_\infty - \alpha/(\omega^2-\omega_0^2))\mathbf{I}_6$ ($\alpha > 0$) or purely reactive $\mathbf{S}(\omega) = i b\omega/(\omega_0^2-\omega^2)$ ($b \neq 0$) with dispersionless $\mathbf{C}$ and $\boldsymbol{\rho}$.)
\item[(iii)] \emph{High-frequency decoupling and static limits:} Along the positive imaginary axis $\omega = iy \to i\infty$ (or non-tangential rays in $\CC_+$), $\mathbf{C}(\omega)\to\mathbf{C}_\infty\succ\mathbf{0}$, $\boldsymbol{\rho}(\omega)\to\boldsymbol{\rho}_\infty\succ\mathbf{0}$, and $\mathbf{S}(\omega)\to\mathbf{0}$; as $\omega = iy \to 0^+$, $\mathbf{C}(iy)\to\mathbf{C}(0)\succ\mathbf{0}$, $\boldsymbol{\rho}(iy)\to\boldsymbol{\rho}(0)\succ\mathbf{0}$, and $\mathbf{S}(iy)\to\mathbf{0}$.
\end{enumerate}
As established in Step~1 of the proof in Appendix~\ref{app:proof5} via Gesztesy \& Tsekanovskii \cite{gesztesy2000}, \textup{(H5)} uniquely determines a $9\times 9$ Hermitian PSD Borel spectral measure $d\boldsymbol{\mu}(\xi) = \bigl(\begin{smallmatrix}d\boldsymbol{\mu}_{CC} & i\,d\boldsymbol{\mu}_S \\ -i\,d\boldsymbol{\mu}_S^T & d\boldsymbol{\mu}_{\rho\rho}\end{smallmatrix}\bigr) \succeq \mathbf{0}$ on $(0,\infty)$ (with $d\boldsymbol{\mu}(\xi) = \pi^{-1}\mathbf{A}(\xi)\,d\xi$ for smooth lossy media and atomic point masses at lossless resonances). Define the \emph{inverse-cube spectral-moment matrices}
\begin{equation}
\mathbf{M}_C := 2\int_0^\infty \xi^{-3}\,d\boldsymbol{\mu}_{CC}(\xi), \qquad
\mathbf{M}_\rho := 2\int_0^\infty \xi^{-3}\,d\boldsymbol{\mu}_{\rho\rho}(\xi),
\label{eq:thm5_inv_moments}
\end{equation}
writing $\mathbf{M}_C < \infty$ (resp.\ $\mathbf{M}_\rho < \infty$) when $\int_0^\infty \xi^{-3}\tr d\boldsymbol{\mu}_{CC} < \infty$ (resp.\ $\int_0^\infty \xi^{-3}\tr d\boldsymbol{\mu}_{\rho\rho} < \infty$).

\begin{numberedthm}[$9\times 9$ Causal Matrix Herglotz--Schur Spectral-Moment Bounds and Dispersionless Willis No-Go Theorem]{5}
\label{thm:5}
Under \textup{(H5)}:
\begin{enumerate}
\item \textbf{Exact coupled matrix sum rules and curvature identification:}
\begin{equation}
\Delta\mathbf{C} := \mathbf{C}_\infty - \mathbf{C}(0) = 2\int_0^\infty \frac{d\boldsymbol{\mu}_{CC}}{\xi} \succeq 0, \qquad
\Delta\boldsymbol{\rho} := \boldsymbol{\rho}(0) - \boldsymbol{\rho}_\infty = 2\int_0^\infty \frac{d\boldsymbol{\mu}_{\rho\rho}}{\xi} \succeq 0.
\label{eq:thm5_moments}
\end{equation}
Whenever $\mathbf{M}_\rho < \infty$, $\lim_{y\to 0^+} y^{-2}[\boldsymbol{\rho}(0)-\boldsymbol{\rho}(iy)] = \mathbf{M}_\rho$ (hence $\mathbf{M}_\rho = +\frac{1}{2}\partial_\omega^2\boldsymbol{\rho}(0)$ if $\boldsymbol{\rho}$ is $C^2$ at $0$) and $\boldsymbol{\psi}_0 := \lim_{y\to 0^+}\mathbf{S}(iy)/(-y) = -2\int_0^\infty \xi^{-2}\,d\boldsymbol{\mu}_S(\xi)$ converges absolutely. Symmetrically, whenever $\mathbf{M}_C < \infty$, $\lim_{y\to 0^+} y^{-2}[\mathbf{C}(iy)-\mathbf{C}(0)] = \mathbf{M}_C$ (hence $\mathbf{M}_C = -\frac{1}{2}\partial_\omega^2\mathbf{C}(0)$ if $\mathbf{C}$ is $C^2$ at $0$) and $\boldsymbol{\psi}_0 = -2\int_0^\infty \xi^{-2}\,d\boldsymbol{\mu}_S(\xi)$ converges absolutely.
\item \textbf{Gap-free $9\times 9$ matrix Herglotz--Schur ceilings (separate finiteness hypotheses):}
\begin{equation}
\mathbf{M}_\rho < \infty \implies
\mathbf{S}_1 := \begin{pmatrix} \Delta\mathbf{C} & -\boldsymbol{\psi}_0 \\ -\boldsymbol{\psi}_0^T & \mathbf{M}_\rho \end{pmatrix} \succeq 0,
\qquad\qquad
\mathbf{M}_C < \infty \implies
\mathbf{S}_2 := \begin{pmatrix} \mathbf{M}_C & -\boldsymbol{\psi}_0 \\ -\boldsymbol{\psi}_0^T & \Delta\boldsymbol{\rho} \end{pmatrix} \succeq 0.
\label{eq:thm5_schur_gapfree}
\end{equation}
\item \textbf{Spectral-gap ceiling:} Strictly for media with a spectral gap $\operatorname{supp}(d\boldsymbol{\mu}) \subset [\omega_{\min},\infty)$ ($\omega_{\min} > 0$, which automatically implies $\mathbf{M}_C \preceq \omega_{\min}^{-2}\Delta\mathbf{C} < \infty$ and $\mathbf{M}_\rho \preceq \omega_{\min}^{-2}\Delta\boldsymbol{\rho} < \infty$),
\begin{equation}
\begin{pmatrix} \Delta\mathbf{C} & -\omega_{\min}\boldsymbol{\psi}_0 \\ -\omega_{\min}\boldsymbol{\psi}_0^T & \Delta\boldsymbol{\rho} \end{pmatrix} \succeq 0
\implies \|\boldsymbol{\psi}_0\|_\op \le \frac{\sqrt{\|\Delta\mathbf{C}\|_\op\,\|\Delta\boldsymbol{\rho}\|_\op}}{\omega_{\min}}.
\label{eq:thm5_gap}
\end{equation}
\item \textbf{Integrated dissipative Willis sum rule:} For smooth media with $\int_0^\infty \xi^{-1}|\operatorname{Re}\mathbf{S}(\xi)|\,d\xi < \infty$,
\begin{equation}
\left\|\frac{2}{\pi}\int_0^\infty \frac{\operatorname{Re}\mathbf{S}(\xi)}{\xi}\,d\xi\right\|_\op \le \sqrt{\|\Delta\mathbf{C}\|_\op\,\|\Delta\boldsymbol{\rho}\|_\op}.
\label{eq:thm5_diss}
\end{equation}
\item \textbf{Dispersionless Willis No-Go Theorem:} Under \textup{(H5)} (including the high-frequency decoupling and static endpoint limits \textup{(H5)(iii)}, while requiring neither $\mathbf{M}_C < \infty$ nor $\mathbf{M}_\rho < \infty$), if either $\mathbf{C}(\omega)\equiv\mathbf{C}_0$ is dispersionless or $\boldsymbol{\rho}(\omega)\equiv\boldsymbol{\rho}_0$ is dispersionless, then $\mathbf{S}(\omega) \equiv \mathbf{0}$ identically for all $\omega \in \CC_+\cup\RR$. (Dropping \textup{(H5)(iii)} invalidates this conclusion: the symmetric Herglotz matrix $\mathcal{H}(\omega) = \diag(-c/\omega, 0) + \omega\bigl(\begin{smallmatrix}a & b \\ b & r\end{smallmatrix}\bigr)$ with $c,a,r > 0$, $ar > b^2$, $b \neq 0$ gives $C(\omega) = c - a\omega^2$, constant $\rho(\omega) \equiv r$, and nonzero $S(\omega) = -ib\omega$.)
\item \textbf{Zero-slack sharpness (lossless and gapless super-ohmic Milton--Willis cells of arbitrary length $L > 0$, plus 3D $9\times 9$ embeddings).} The functions $C(\omega)$, $\rho(\omega)$, and $S(\omega)$ of the cells are given in Step~3 of the proof.
\begin{itemize}
\item For an adaptation of the 1D lossless mass-in-mass unit cell of Milton and Willis \cite{milton2007} to unequal springs, with length $L > 0$, outer mass $m_1$, internal mass $m_2$, and unequal springs $k_1, k_2 > 0$ ($K = k_1+k_2$, $d = k_2-k_1$, $\omega_0 = \sqrt{K/m_2}$): $\Delta C = \frac{L d^2}{4K}$, $\Delta\rho = \frac{m_2}{L}$, $M_C = \frac{L d^2 m_2}{4K^2}$, $M_\rho = \frac{m_2^2}{LK}$, $\psi_0 = -\frac{m_2 d}{2K}$, for which all three $2\times 2$ Schur determinants in \eqref{eq:thm5_schur_gapfree} and \eqref{eq:thm5_gap} ($\omega_{\min}=\omega_0$) vanish identically for every $(k_1,k_2,m_1,m_2,L) > 0$.
\item Attaching an auxiliary tuned-mass-damper (TMD) mass $m_3 > 0$ solely to $m_2$ via spring $k_3 > 0$ in parallel with dashpot $\gamma > 0$ ($\alpha_3(\omega) := \frac{k_3 - i\omega\gamma}{k_3 - m_3\omega^2 - i\omega\gamma}$, $m_e(\omega) := m_2 + m_3\alpha_3(\omega)$, $D_{\mathrm{eff}}(\omega) := K - \omega^2 m_e(\omega)$) produces a strictly \textup{(H5)}-admissible, gapless, continuous-spectrum lossy Willis continuum with super-ohmic low-frequency loss ($-\operatorname{Im} C \sim \omega^5$, $\operatorname{Im}\rho \sim \omega^3$) so both $M_C = \frac{L d^2(m_2+m_3)}{4K^2} < \infty$ and $M_\rho = \frac{K m_3^2 + k_3(m_2+m_3)^2}{L k_3 K} < \infty$, yielding $\det\mathbf{S}_1 = \frac{m_3^2 d^2}{4 k_3 K} > 0$ (strict whenever $k_1 \neq k_2$ and $m_3 > 0$) and exact zero-slack equality $\det\mathbf{S}_2 = M_C\Delta\rho - \psi_0^2 \equiv 0$ even at nonzero damping $\gamma > 0$.
\item Each 1D model embeds directly into the $9\times 9$ 3D Mandel setting by adjoining uncoupled constant positive-definite transverse stiffness and inertia blocks $\mathbf{C}_\perp \succ \mathbf{0}$ ($5\times 5$) and $\boldsymbol{\rho}_\perp \succ \mathbf{0}$ ($2\times 2$), giving strictly positive-definite 3D endpoints $\mathbf{C}_\infty = \diag(C_\infty, \mathbf{C}_\perp) \succ \mathbf{0}$ and $\boldsymbol{\rho}_\infty = \diag(\rho_\infty, \boldsymbol{\rho}_\perp) \succ \mathbf{0}$ while preserving \textup{(H5)} and all active $2\times 2$ Schur-minor determinant values identically.
\end{itemize}
\end{enumerate}
\end{numberedthm}

\begin{remark}[Sharpness of both $\mathbf{M}_C < \infty$ and $\mathbf{M}_\rho < \infty$ via mirrored viscously damped counterexamples]
\label{rem:thm5_viscous}
Neither spectral-moment condition in \eqref{eq:thm5_schur_gapfree} can be weakened to positivity of the corresponding signed Taylor curvature ($-\frac{1}{2}\partial_\omega^2\mathbf{C}(0)$ or $+\frac{1}{2}\partial_\omega^2\boldsymbol{\rho}(0)$) at $\omega=0$ when ohmic damping ($-\operatorname{Im}\mathbf{C}\sim\omega$ or $\operatorname{Im}\boldsymbol{\rho}\sim\omega$) causes the inverse-cube spectral moment to diverge (with $9\times 9$ 3D embeddings via constant $\mathbf{C}_\perp \succ \mathbf{0}, \boldsymbol{\rho}_\perp \succ \mathbf{0}$ as above):
\begin{enumerate}
\item \emph{Sharpness of $\mathbf{M}_C < \infty$ (viscously damped Milton--Willis cell):} Damping $m_2$ against the outer frame by a dashpot $\gamma > 0$ ($k_1\neq k_2$, $D(\omega) = K - m_2\omega^2 - i\gamma\omega$) gives the passive reciprocal model $C(\omega) = C_\infty - \frac{L d^2}{4D(\omega)}$, $\rho(\omega) = \rho_\infty + \frac{m_2}{L}(1 + \frac{m_2\omega^2}{D(\omega)})$, $S(\omega) = -\frac{i\omega m_2 d}{2D(\omega)}$. Writing $a := \sqrt{L}\,d/2$, $b := m_2/\sqrt{L}$, its dispersive Herglotz matrix $\mathcal{H}_{\mathrm{visc,disp}}(\omega)$ obeys Sylvester's criterion strictly on all of $\CC_+$ ($\omega = x + iy$, $y > 0$): $|D|^2(\ImH\mathcal{H}_{\mathrm{visc,disp}})_{11} = \frac{a^2}{K}[K\gamma + Km_2 y + \gamma^2 y + 2\gamma m_2 y^2 + m_2^2 y(x^2+y^2)] > 0$ and $\det(\ImH\mathcal{H}_{\mathrm{visc,disp}}) = \frac{a^2 b^2 \gamma y[K + \gamma y + m_2(x^2+y^2)]}{K m_2 |D|^2} > 0$, proving \textup{(H5)} strictly. Here $\operatorname{Im}\rho \sim \xi^3$ gives $M_\rho = \frac{m_2^2}{LK} < \infty$ and $\det\mathbf{S}_1 = 0$, whereas $-\operatorname{Im} C \sim \xi$ makes $M_C = +\infty$; its Taylor derivative $-\frac{1}{2}\partial_\omega^2 C(0) = \Delta C(\frac{m_2}{K} - \frac{\gamma^2}{K^2})$ is strictly positive for $0 < \gamma^2 < K m_2$, yet gives a strictly negative determinant $(-\frac{1}{2}\partial_\omega^2 C(0))\Delta\rho - \psi_0^2 = -\Delta C\,\Delta\rho\,\gamma^2/K^2 < 0$ (e.g.\ $-0.004361$ at $L=1.7, m_2=1.4, K=12, d=5.8, \gamma=0.8$).
\item \emph{Mirrored sharpness of $\mathbf{M}_\rho < \infty$ (ohmic-inertia dispersive cell):} Symmetrically, for $K,m,\gamma,a,b > 0$ ($C_\infty > a^2/m, \rho_\infty > 0$, $D(\omega)=K-m\omega^2-i\gamma\omega$), set $C(\omega) = C_\infty - \frac{a^2}{m}(1+\frac{m\omega^2}{D(\omega)})$, $\rho(\omega) = \rho_\infty + \frac{b^2}{D(\omega)}$, $S(\omega) = -\frac{i\omega ab}{D(\omega)}$. Its Herglotz matrix decomposes as $\mathcal{H}(\omega) = \diag(-\omega^{-1}C(0), \omega\rho_\infty) + \frac{\omega}{D(\omega)}[a,b]^T[a,b]$ with $\operatorname{Im}[\omega/D(\omega)] = [Ky + \gamma(x^2+y^2) + my(x^2+y^2)]\allowbreak/|D|^2 > 0$ on all of $\CC_+$, satisfying \textup{(H5)} strictly. Here $-\operatorname{Im} C \sim \xi^3$ gives $M_C = a^2/K < \infty$ and $\det\mathbf{S}_2 = 0$, whereas $\operatorname{Im}\rho \sim \xi$ forces $M_\rho = +\infty$; its Taylor derivative $+\frac{1}{2}\partial_\omega^2\rho(0) = \frac{b^2}{K}(\frac{m}{K}-\frac{\gamma^2}{K^2}) > 0$ (for $0 < \gamma^2 < Km$) violates the first Schur inequality with exact negative determinant $\Delta C\cdot(\frac{1}{2}\partial_\omega^2\rho(0)) - \psi_0^2 = -\Delta C\,\Delta\rho\,\gamma^2/K^2 < 0$.
\end{enumerate}
\end{remark}

\section{Discussion, scope, and open questions}
\label{sec:discussion}

The framework developed in Sections~\ref{sec:thm1}--\ref{sec:thm5} shows that the two-speed elastic wave ratio $\kappa = c_P/c_S > 2/\sqrt{3}$ enters the limits set by causality, reciprocity, radiation reaction, and surface-wave leakage in homogeneous isotropic hosts (Theorems~1--4), while the host-independent macroscopic constitutive bounds of Theorem~5 govern homogenized passive reciprocal Willis continua directly through their $9\times 9$ upper-half-plane Herglotz structure; together they clarify the exact hypotheses under which each bound holds or can be bypassed:
\begin{itemize}
\item \textbf{Free embedding and S-wave precursor support vs.\ signed moment (Theorem~1):} Theorem~1A requires freely embedded, mechanically connected scatterers with $c_{\max}^{\mathrm{in}} \le c_P$ and $\mathbf{S}(\omega)=O(\omega)$ so that $\mathbf{f}(\omega) = O(\omega^2)$ as $\omega \to 0$ (with the interior volume form \eqref{eq:Pel_vol} requiring welded transmission and no independent interface constitutive terms, while the exterior boundary definition \eqref{eq:Pel_def} applies uniformly). Externally pinned or foundation-clamped obstacles exerting a nonzero static resultant on the probed excitation generate an $O(\omega^0)$ static Kelvin pole, causing $\int_0^\infty \omega^{-2}\sigma_\ext\,d\omega$ to diverge. For S-waves (Theorem~1B), exterior Fermat geometry rigorously proves $\sigma_S \le \tau_{\head}$ for empty spherical cavities while finite propagation speed proves $\sigma_S \le \tau_{\mathrm{diam}} = \frac{2a}{c_S}(1-\kappa^{-1})$ for all penetrable sub-$c_P$ spheres; proving nonvanishing of the leading creeping-wave coefficient, asymptotic attainment $\sigma_S = \tau_{\head}$, and the conditional finite negative-time Radon-measure hypothesis analytically for 3D cavities remains open (here supported by finite-$q$ high-precision Mie evidence). Remark~\ref{rem:deltaS_zero} highlights that under continuity of $\Delta_S(\nu)$ the signed second moment can cross zero without necessarily implying $\mu_- = 0$.
\item \textbf{Continuum coercivity vs.\ finite-subspace LS-QCQP bounds (Theorem~2B):} Single-constraint Lippmann--Schwinger dual upper bounds are strictly finite in the continuum whenever material dissipation is uniformly coercive ($\mathbf{A} \succeq c_A\mathbf{I}_9$, or non-Willis $\Delta\boldsymbol{\rho}=\mathbf{0}, \mathbf{S}\equiv\mathbf{0}$ with bounded invertible $\Delta\mathbf{C}$ and $\mathbf{C}'' \succeq c_C\mathbf{I}_6$). By contrast, whenever an active lossless force sector ($\mathbf{A}_{ff}=\mathbf{0}$) contains compactly supported longitudinal gradient forces $(\nabla\phi,\mathbf{0})$ on an open ball inside $\Omega$ (e.g.\ a non-Willis obstacle with real invertible $\Delta\boldsymbol{\rho}\neq\mathbf{0}$), compactness of the far-field Gram operator $\mathbf{R}$ causes the restricted ($\lambda > \max(\alpha,\beta)$) single-constraint continuum dual family to diverge as $\Omega((L+1)^2/k_P^2)$ (a property of that restricted dual relaxation rather than divergence of physical absorption; degenerate zero-loss equality-dual cases such as $\mathbf{A}=\mathbf{0}, (\alpha,\beta)=(1,0)$ still admit the trivial finite multiplier $\lambda=0$). Outside such degenerate equality-dual cases, finite upper bounds beyond this restricted single-constraint real-power dual can be obtained by adding a global reactive-power constraint (whenever $\ReH(\boldsymbol{\chi}^{-1}-\mathcal{G}_\Omega)$ is coercive \cite{molesky2020}), restricting to a finite active source subspace on which $\mathbf{M}_{\alpha,\beta}(\lambda)$ is positive definite, or adding localized Poynting and wave-equation constraints \cite{chao2022}.
\item \textbf{Force-only threshold vs.\ multi-channel Rayleigh metabarriers (Theorem~4 \& Corollary~\ref{cor:4E}):} The auxetic blocking transition at $\nu_c \approx -0.096158$ and reflectance ceiling $|R_\pm|^2 \le \eta_z(\nu)^2$ govern passive reciprocal 2-component force-only, moment-free line barriers $(F_z, F_x)$. While Theorem~4D proves strict pointwise bulk leakage $\eta(\mathbf{t}) < 1$ on every finite footprint $I_w$, Corollary~\ref{cor:4E} shows that the controlling condition for zero-transmission blocking is $\eta_{\mathrm{even}} + \eta_{\mathrm{odd}} \ge 1$ on a finite-dimensional real, conjugation-invariant, reflection-symmetric contact subspace---not merely exceeding two channels: at $\nu = 0.25$, both \emph{two-channel} contacts $(P_0, P_1)$ on $k_R w = 0.5$ ($\eta_0 + \eta_1 \approx 1.256$) and $(F_z, M_y)$ as $k_R w \to 0$ ($\eta_z + \eta_M \approx 1.261$), as well as the \emph{three-channel} force-plus-rocking contact $(F_z, F_x, M_y)$ ($\eta_{\mathrm{even}} + \eta_{\mathrm{odd}} \approx 1.272$), break the force-only $\nu_c$ floor and enable exact $T=0$ blocking on non-auxetic substrates.
\item \textbf{Herglotz passivity, spectral-moment integrability, and constitutive scope (Theorem~5):} Formulating passivity via the upper-half-plane elastodynamic Herglotz matrix $\mathcal{H}(\omega)$ handles lossless atomic poles and continuous lossy spectra uniformly while excluding unphysical real-axis poles. The two gap-free Herglotz--Schur inequalities require separate finiteness of the inverse-cube spectral moments $\mathbf{M}_\rho < \infty$ and $\mathbf{M}_C < \infty$; Remark~\ref{rem:thm5_viscous} proves via mirrored viscously damped counterexamples that neither condition can be weakened to positivity of the corresponding signed Taylor curvature ($-\frac{1}{2}\partial_\omega^2\mathbf{C}(0)$ or $+\frac{1}{2}\partial_\omega^2\boldsymbol{\rho}(0)$). By contrast, the Dispersionless Willis No-Go Theorem requires no higher-moment condition beyond \textup{(H5)} and holds independently of any exterior host medium; while the endpoint conditions \textup{(H5)(iii)} are sufficient (not each individually minimal for every specialization), they cannot be dropped wholesale, as demonstrated by the Herglotz counterexample $C(\omega)=c-a\omega^2, \rho(\omega)\equiv r, S(\omega)=-ib\omega$.
\item \textbf{Linearity, passivity, reciprocity, and empirical interpretation:} Theorems~1--4 assume linear, time-invariant, passive, reciprocal elastodynamics in a homogeneous isotropic host (3D in Theorems~1--3 and 4A(1); 2D antiplane / plane strain in Proposition~\ref{prop:1C} and Theorems~4A(2)--4D), whereas Theorem~5 applies to homogenized local Willis continua without an exterior host. Active, time-modulated, non-reciprocal, or strongly nonlinear metamaterials can intentionally bypass passive ceilings. Moreover, the five real-world datasets in \S\ref{sec:realdata} provide material-parameter evaluations and observational consistency comparisons rather than direct experimental measurements of full-wave Willis tensors or nine-dimensional Schur matrices.
\end{itemize}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\appendix
\section{Proofs}
\label{app:proofs}

\subsection{Extinction over all frequencies}
\label{app:proof1}

\begin{proof}[Proof of Theorem~1A]
\emph{Step 1 (Rayleigh forward amplitudes via exterior Betti representation and welded-volume identity).} With host operator $(\mathcal{L}_0\mathbf{u})_i := -\partial_j(C_{0,ijkl}\partial_l u_k) - \rho_0\omega^2 u_i$ and outgoing Green's dyadic solving $(\mathcal{L}_{0,\mathbf{y}}\mathbf{G})_{ij}(\mathbf{x}-\mathbf{y}) = \delta_{ij}\delta(\mathbf{x}-\mathbf{y})$, applying Betti's representation theorem on the exterior domain $\RR^3\setminus\overline{\Omega}$ to $\mathbf{u}^\scatt = \mathbf{u}^{\mathrm{tot}} - \mathbf{u}^\inc$ (with unit normal $\mathbf{n}$ pointing outward from $\Omega$ into $\RR^3\setminus\overline{\Omega}$, opposite to the exterior domain's outward normal) yields the exact surface formula valid for arbitrary passive interiors (cavities, welded inclusions, imperfectly/spring-bonded interfaces, or movable rigid bodies):
\begin{multline*}
u_i^\scatt(\mathbf{x}) = \int_{\partial\Omega^+} \Bigl[\Sigma_{ijk}(\mathbf{x}-\mathbf{y})\,n_k(\mathbf{y})\,\bigl(u_j^{\mathrm{tot},+}(\mathbf{y}) - u_j^\inc(\mathbf{y})\bigr) \\
- G_{ij}(\mathbf{x}-\mathbf{y})\,\bigl(t_j^{\mathrm{tot},+}(\mathbf{y}) - t_j^\inc(\mathbf{y})\bigr)\Bigr] dS_y,
\end{multline*}
where $\Sigma_{ijk}(\mathbf{x}-\mathbf{y}) := C_{0,jklm}\partial_{y_m}G_{il}(\mathbf{x}-\mathbf{y})$ (since $\int_{\partial\Omega^+}(\Sigma_{ijk}n_k u_j^\inc - G_{ij}t_j^\inc)\,dS_y = 0$ for $\mathbf{x}\notin\overline{\Omega}$). In the far field along $\hat{\mathbf{r}}$, $G_{ij}^{P}(\mathbf{x}-\mathbf{y}) = \frac{\hat{r}_i\hat{r}_j}{4\pi\rho_0 c_P^2}\frac{e^{i k_P(r-\hat{\mathbf{r}}\cdot\mathbf{y})}}{r} + O(r^{-2})$ and $G_{ij}^{S}(\mathbf{x}-\mathbf{y}) = \frac{\delta_{ij}-\hat{r}_i\hat{r}_j}{4\pi\rho_0 c_S^2}\frac{e^{i k_S(r-\hat{\mathbf{r}}\cdot\mathbf{y})}}{r} + O(r^{-2})$, with $\partial_{y_m}G_{il}^{P,S} = -i k_{P,S}\hat{r}_m G_{il}^{P,S} + O(r^{-2})$. For forward P-scattering ($\hat{\mathbf{r}}=\hat{\mathbf{k}}$, $\mathbf{u}_P^\inc(\mathbf{y}) = \hat{\mathbf{k}}e^{ik_P\hat{\mathbf{k}}\cdot\mathbf{y}}$), expanding $e^{-ik_P\hat{\mathbf{k}}\cdot\mathbf{y}} = 1 - ik_P\hat{\mathbf{k}}\cdot\mathbf{y} + O(\omega^2)$ gives
\begin{multline*}
\hat{\mathbf{k}}\cdot\mathbf{f}_{PP}(\hat{\mathbf{k}};\omega) = \frac{1}{4\pi\rho_0 c_P^2}\int_{\partial\Omega^+}\Bigl[-(1 - ik_P\hat{\mathbf{k}}\cdot\mathbf{y})\,\hat{\mathbf{k}}\cdot\bigl(\mathbf{t}^{\mathrm{tot},+}-\mathbf{t}^\inc\bigr) \\
- ik_P\,\bigl(\mathbf{u}^{\mathrm{tot},+}-\mathbf{u}^\inc\bigr)\cdot(\mathbf{C}_0:\hat{\mathbf{k}}\hat{\mathbf{k}})\mathbf{n}\Bigr]dS_y + O(\omega^3).
\end{multline*}
Under (H1)(ii), the $O(\omega^2)$ resultant traction integral $-\int_{\partial\Omega^+}\hat{\mathbf{k}}\cdot(\mathbf{t}^{\mathrm{tot},+}-\mathbf{t}^\inc)\,dS_y$ contributes $+k_P^2 c_P^2\,\hat{\mathbf{k}}^T\Delta\mathbf{M}\,\hat{\mathbf{k}}$, while substituting the $O(\omega)$ static-strain solution $\mathbf{u}^{\mathrm{tot},+} = \hat{\mathbf{k}} + i k_P\mathbf{u}_\stat^+(\mathbf{y};\hat{\mathbf{k}}\hat{\mathbf{k}}) + O(\omega^2)$ and $\mathbf{t}^{\mathrm{tot},+} = i k_P\mathbf{t}_\stat^+(\mathbf{y};\hat{\mathbf{k}}\hat{\mathbf{k}}) + O(\omega^2)$ yields $+k_P^2\int_{\partial\Omega^+}[\mathbf{u}_\stat^+\cdot(\mathbf{C}_0:\hat{\mathbf{k}}\hat{\mathbf{k}})\mathbf{n} - (\hat{\mathbf{k}}\cdot\mathbf{y})(\hat{\mathbf{k}}\cdot\mathbf{t}_\stat^+)]\,dS_y = +k_P^2(\hat{\mathbf{k}}\hat{\mathbf{k}}):\mathbf{P}_{\mathrm{el}}:(\hat{\mathbf{k}}\hat{\mathbf{k}})$ by \eqref{eq:Pel_def} (using $\int_{\partial\Omega^+}\mathbf{t}_\stat^+\,dS = \mathbf{0}$ and exact cancellation of the static host-strain terms). For welded inclusions ($\mathbf{u}^+=\mathbf{u}^-$, $\mathbf{t}^+=\mathbf{t}^-$, no independent interface terms), the divergence theorem on $\Omega$ equates this directly to the Lippmann--Schwinger volume integral with excess stress $\delta\boldsymbol{\sigma} = \boldsymbol{\sigma} - \mathbf{C}_0:\boldsymbol{\varepsilon}$ and excess momentum $\delta\mathbf{p} = \mathbf{p} + i\omega\rho_0\mathbf{u}$, recovering \eqref{eq:Pel_vol} with zero boundary-jump term. Adding the inertial and elastic terms gives $\alpha_\stat^{(P)}(\hat{\mathbf{k}})$ in \eqref{eq:alpha_stat_PS}; repeating with $\mathbf{u}_S^\inc(\mathbf{y}) = \hat{\mathbf{e}}e^{i k_S\hat{\mathbf{k}}\cdot\mathbf{y}}$ ($\boldsymbol{\Omega}^0 = \frac{ik_S}{2}(\hat{\mathbf{e}}\otimes\hat{\mathbf{k}}-\hat{\mathbf{k}}\otimes\hat{\mathbf{e}})$, $\boldsymbol{\varepsilon}^0 = i k_S\sym(\hat{\mathbf{e}}\hat{\mathbf{k}})$) and noting zero static force/moment from $\boldsymbol{\Omega}^0\mathbf{y}$ yields $\alpha_\stat^{(S)}(\hat{\mathbf{k}},\hat{\mathbf{e}})$.

\emph{Step 2 (Causality and zero exponential type).} For an impulsive incident plane P-wave $\hat{\mathbf{k}}\delta(t - \hat{\mathbf{k}}\cdot\mathbf{x}/c_P)$, every signal speed in both $\RR^3\setminus\Omega$ and $\Omega$ is at most $c_P$. Hyperbolic finite speed of propagation forces $\mathbf{u}(\mathbf{x},t)\equiv\mathbf{0}$ for $t < \hat{\mathbf{k}}\cdot\mathbf{x}/c_P$, hence $\operatorname{supp}(K_{PP}) \subset [0,\infty)$. By the half-line Paley--Wiener--Schwartz theorem \cite[Thm.~7.4.2]{hormander2003} (and \cite[Thm.~19.2]{rudin1987} for $h(\omega) = f(\omega)/\omega^2$), $f(\omega):=\hat{\mathbf{k}}\cdot\mathbf{f}_{PP}(\hat{\mathbf{k}};\omega)$ is analytic in $\CC_+$ with at most zero exponential type.

\emph{Step 3 (Contour integration).} By Step~1 and (H1)(ii)--(iii), $h(\omega) := f(\omega)/\omega^2$ is analytic in $\CC_+$, has continuous real-axis boundary values $h|_{\RR} \in C_0(\RR)\cap L^2(\RR)$ satisfying $h(\omega) = h(0) + O(|\omega|^\delta)$ near $0$ with $h(0) = \alpha_\stat^{(P)}/c_P^2 \in \RR$, obeys $h(-\omega^*)=h(\omega)^*$, and satisfies $|h(\omega)| = O(|\omega|^{-1})$ on $\RR$. Because $\operatorname{supp}(K_{PP}) \subset [0,\infty)$ implies $\mathcal{F}^{-1}[h|_{\RR}]\in L^2(\RR)$ vanishes on $(-\infty,0)$ (as no nonzero linear polynomial lies in $L^2(-\infty,0)$), Paley--Wiener places $h \in H^2(\CC_+)$ \cite[Thm.~19.2]{rudin1987}; applying Phragm\'en--Lindel\"of \cite{rudin1987} to $(\omega+i)h(\omega)$ (which is bounded on $\RR$ with at most zero exponential type in $\CC_+$) yields $|h(\omega)| = O(|\omega|^{-1})$ uniformly on $\overline{\CC_+}\setminus B_1(0)$, while the Poisson integral representation on $\CC_+$ (for $h(\omega) - h(0)$) transfers real-axis continuity/H\"older behavior at $0$ to non-tangential/semicircular convergence $h(\omega)\to h(0)$ as $\omega\to 0$ in $\overline{\CC_+}$ and guarantees $\operatorname{Im} f(\omega)/\omega^3 \in L^1(0,\infty)$. Integrating $h(\omega)/\omega$ over the indented upper-half-plane semicircle $[-R,-\varepsilon]\cup C_\varepsilon^+ \cup [\varepsilon,R]\cup C_R^+$ and taking $\varepsilon\to 0^+$, $R\to\infty$ gives zero on $C_R^+$ and $-i\pi h(0)$ on $C_\varepsilon^+$. Taking imaginary parts and invoking \eqref{eq:optical_theorem} ($\operatorname{Im} f(\omega) = \frac{\omega}{4\pi c_P}\sigma_\ext^{(P)}(\omega)$) yields
\[
\pi\frac{\alpha_\stat^{(P)}}{c_P^2} = 2\int_0^\infty \frac{\operatorname{Im} f(\omega)}{\omega^3}\,d\omega = \frac{1}{2\pi c_P}\int_0^\infty \frac{\sigma_\ext^{(P)}(\omega)}{\omega^2}\,d\omega,
\]
establishing \eqref{eq:thm1A_sumrule}.

\emph{Step 4 (Converse, cavity, and cloaking floor).} Passivity gives $\sigma_\ext^{(P)}\ge 0$, so \eqref{eq:thm1A_sumrule} forces $\alpha_\stat^{(P)}\ge 0$ whenever $c_{\max}^{\mathrm{in}}\le c_P$. For a traction-free spherical cavity of radius $a$ ($V=\frac{4}{3}\pi a^3$, $\Delta\mathbf{M} = -\rho_0 V\mathbf{I}_3$), Eshelby's solution \cite{eshelby1957} has spherical eigenvalues $1 - s_0 = \frac{4}{3\kappa^2}$ and $1 - s_2 = \frac{9\kappa^2-4}{15\kappa^2}$, yielding $\mathbf{P}_{\mathrm{el}} = V(\frac{3K_0}{1-s_0}\mathcal{P}_\iso + \frac{2\mu_0}{1-s_2}\mathcal{P}_\dev)$. Evaluating on $\hat{\mathbf{k}}\hat{\mathbf{k}}$ (isotropic weight $1/3$, deviatoric weight $2/3$) and $\sym(\hat{\mathbf{e}}\hat{\mathbf{k}})$ (purely deviatoric, weight $1/2$) gives \eqref{eq:cavity_alpha}; both are strictly positive for $\kappa > 2/\sqrt{3}$ since $9\kappa^2-4 > 8$ and $84^2 - 4(27)(112) = -5040 < 0$. Finally, for any passive inclusion whose total static energy (bulk plus interface) satisfies $\mathcal{E}_{\mathrm{in}}[\mathbf{u}^0] \le \frac{1}{2}\int_\Omega \boldsymbol{\varepsilon}^0:\mathbf{C}_0:\boldsymbol{\varepsilon}^0\,dV$ on uniform host fields $\mathbf{u}^0 = \boldsymbol{\varepsilon}^0\mathbf{x}$ (in particular welded bulk inclusions with $\mathbf{0}\preceq \mathbf{C}\preceq \mathbf{C}_0$ and no stiffening surface-membrane energy, traction-free voids, or passive jump-spring-bonded compliant inclusions without surface-membrane stress, for which $\mathbf{u}^0$ has zero interface jump), taking a common finite-ball exhaustion $B_R \supset \overline{\Omega}$ ($R\to\infty$) with Dirichlet boundary data $\mathbf{u}|_{\partial B_R}=\mathbf{u}^0$ gives $\frac{1}{2}\boldsymbol{\varepsilon}^0:\mathbf{P}_{\mathrm{el}}:\boldsymbol{\varepsilon}^0 = \lim_{R\to\infty}(\Pi_{0,R}[\mathbf{u}^0] - \Pi_R[\mathbf{u}_R]) \ge \lim_{R\to\infty}(\Pi_{0,R}[\mathbf{u}^0] - \Pi_R[\mathbf{u}^0]) = \frac{1}{2}\int_\Omega \boldsymbol{\varepsilon}^0:\mathbf{C}_0:\boldsymbol{\varepsilon}^0\,dV - \mathcal{E}_{\mathrm{in}}[\mathbf{u}^0] \ge 0$, proving $\mathbf{P}_{\mathrm{el}}\succeq \mathbf{0}$ and giving the cloaking floor upon spherical averaging.
\end{proof}

\begin{proof}[Proof of Theorem~1B]
\emph{Step 1 (Domain of dependence and exterior Fermat bound).} Part~(1) follows from finite speed of propagation at speed $\le c_{\max}$. For an empty spherical cavity $B_a(0)$, waves propagate strictly in $\RR^3\setminus B_a(0)$ at speed $\le c_P$. Because the radial projection $\mathbf{x}\mapsto a\mathbf{x}/|\mathbf{x}|$ is $1$-Lipschitz on $\{|\mathbf{x}|\ge a\}$, every exterior path connecting $\mathbf{y}_1,\mathbf{y}_2\in\partial B_a$ has length at least the great-circle arc $a\Delta\theta$. Parameterizing $\hat{\mathbf{k}}\cdot\mathbf{y}_1 = -a\cos\alpha_1$ and $\hat{\mathbf{k}}\cdot\mathbf{y}_2 = +a\cos\alpha_2$ ($\alpha_1,\alpha_2\in[0,\pi]$), positive advance requires $\alpha_1+\alpha_2 < \pi$ and minimal arc length occurs on a shared meridian with $\Delta\theta = \pi - \alpha_1 - \alpha_2$. Setting $m := (\alpha_1+\alpha_2)/2 \in [0,\pi/2)$ and $\delta := (\alpha_1-\alpha_2)/2$, the identity $\cos\alpha_1 + \cos\alpha_2 = 2\cos m\cos\delta \le 2\cos m$ yields, on the entire admissible domain $\alpha_1+\alpha_2 < \pi$,
\[
\tau(\alpha_1,\alpha_2) = a\left[\frac{\cos\alpha_1 + \cos\alpha_2}{c_S} + \frac{\alpha_1+\alpha_2 - \pi}{c_P}\right] \le a\left[2g(m) - \frac{\pi}{c_P}\right], \qquad g(m) := \frac{\cos m}{c_S} + \frac{m}{c_P}.
\]
On $[0,\pi/2]$, $g'(m) = -\sin m/c_S + 1/c_P$ vanishes uniquely at $\alpha^* = \arcsin(\kappa^{-1}) = \frac{\pi}{2} - \arccos(\kappa^{-1})$ with $g''(m) = -\cos m/c_S < 0$. Hence $\max\tau = 2a g(\alpha^*) - \pi a/c_P = \tau_{\head}$ for all $\kappa > 1$, proving $\operatorname{supp}(K_{SS})\subset[-\tau_{\head},\infty)$ and $\sigma_S \le \tau_{\head}$ by Paley--Wiener--Schwartz. Writing $\phi = \arccos(\kappa^{-1})\in(0,\pi/2)$ gives $\tau_{\head} = \frac{2a}{c_S}\cos\phi(\tan\phi - \phi) > 0$.

\emph{Step 2 (Distributional contour-splitting proof of Part~3).} Decompose $K_{SS} = \mu_- + K_+$ with $\operatorname{supp}(\mu_-)\subset[-\tau_S,0)$ and $K_+ \in \mathcal{S}'(\RR)$ supported on $[0,\infty)$, so $f_{SS}(\omega) = f_-(\omega) + f_+(\omega)$ with $f_-(\omega) := \int_{[-\tau_S,0)}e^{i\omega t}\,d\mu_-(t)$ and $f_+ := \widehat{K_+}$. Because $\mu_-$ is a compactly supported finite Radon measure on $[-\tau_S,0)$, $f_-$ is entire, obeys $|f_-(\omega)| \le \|\mu_-\|_{\mathrm{TV}}$ uniformly on $\overline{\CC_-}$ (since $\operatorname{Re}(i\omega t) = -(\operatorname{Im}\omega)t \le 0$ for $t\le 0, \operatorname{Im}\omega\le 0$), and has Taylor expansion $f_-(\omega) = m_0 + i m_1\omega - \frac{1}{2}m_2\omega^2 + O(\omega^3)$ with $m_k := \int_{[-\tau_S,0)} t^k\,d\mu_-(t)\in\RR$. Correspondingly, $f_+$ is analytic in $\CC_+$ with zero exponential type, obeys $|f_+(\omega)| \le |f_{SS}(\omega)| + \|\mu_-\|_{\mathrm{TV}} = O(1+|\omega|)$ on $\RR$, and by (H1)(ii) satisfies $f_+(\omega) = -m_0 - i m_1\omega + (\alpha_\stat^{(S)}/c_S^2 + \frac{1}{2}m_2)\omega^2 + O(|\omega|^{2+\delta})$. Define the subtracted functions
\[
h_+(\omega) := \frac{f_+(\omega) + m_0 + i m_1\omega}{\omega^2}, \qquad
h_-(\omega) := \frac{f_-(\omega) - m_0 - i m_1\omega}{\omega^2},
\]
so $h_+ + h_- = f_{SS}/\omega^2$ and $h_\pm(-\omega^*) = h_\pm(\omega)^*$. By Phragm\'en--Lindel\"of, $|h_+(\omega)| = O(|\omega|^{-1})$ on $\overline{\CC_+}$ with $h_+(0) = \alpha_\stat^{(S)}/c_S^2 + \frac{1}{2}m_2$, while $|h_-(\omega)| = O(|\omega|^{-1})$ on $\overline{\CC_-}$ with $h_-(0) = -\frac{1}{2}m_2$. Integrating $h_+(\omega)/\omega$ counterclockwise around $[-R,-\varepsilon]\cup C_\varepsilon^+\cup[\varepsilon,R]\cup C_R^+$ in $\CC_+$ gives $\frac{2}{\pi}\int_0^\infty \omega^{-1}\operatorname{Im} h_+(\omega)\,d\omega = h_+(0)$, while integrating $h_-(\omega)/\omega$ around the closed lower-half-plane contour $[-R,-\varepsilon]\cup C_\varepsilon^-\cup[\varepsilon,R]\cup C_R^-$ in $\CC_-$ (traversing the real segments left-to-right with counterclockwise indentation $C_\varepsilon^-$ below $0$ giving $+i\pi h_-(0)$ and closing clockwise along the lower semicircle $C_R^-$ from $+R$ to $-R$, whose integral vanishes as $R\to\infty$) gives $\frac{2}{\pi}\int_0^\infty \omega^{-1}\operatorname{Im} h_-(\omega)\,d\omega = -h_-(0) = +\frac{1}{2}m_2$. Adding the two identities and using $\operatorname{Im} f_{SS}(\omega) = \frac{\omega}{4\pi c_S}\sigma_\ext^{(S)}(\omega)$ yields
\[
\frac{1}{2\pi^2 c_S}\int_0^\infty \frac{\sigma_\ext^{(S)}(\omega)}{\omega^2}\,d\omega = \frac{2}{\pi}\int_0^\infty \frac{\operatorname{Im} f_{SS}(\omega)}{\omega^3}\,d\omega = \frac{\alpha_\stat^{(S)}}{c_S^2} + m_2,
\]
proving \eqref{eq:precursor_anomaly} without any $L^1$ or finite-moment hypothesis on $K_+$.

\emph{Step 3 (Repaired phase-shifted sum rule).} For any $\tau \ge \tau_S$ (or $\tau \ge \tau_{\head}$ for a spherical cavity), $g_\tau(\omega) := e^{i\omega\tau}f_{SS}(\omega)/\omega^2$ is analytic in $\CC_+$ with zero exponential type, obeys $g_\tau(-\omega^*) = g_\tau(\omega)^*$, $|g_\tau(\omega)| = O(|\omega|^{-1})$ on $\overline{\CC_+}$, and $g_\tau(0) = \alpha_\stat^{(S)}/c_S^2$. Applying Theorem~1A Step~3 to $g_\tau(\omega)/\omega$ yields \eqref{eq:repaired_S_sumrule}. Note that for spherical obstacles, individual VSH sums $f_{PSV}$ and $f_{SH}$ are not separately causal due to spatial nonlocality of Helmholtz decomposition; \eqref{eq:repaired_S_sumrule} applies strictly to the full physical amplitude $f_{SS} = f_{PSV} + f_{SH}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:1C}]
With 2D outgoing Green's function $G^{\mathrm{2D}}(\mathbf{r}_\perp) = \frac{i}{4\mu_0}H_0^{(1)}(k_S r_\perp)$, the branch-cut-free forward amplitude $\tilde{f}_{\mathrm{SH}}(\omega) := \sqrt{8\pi k_S}\,e^{-i\pi/4}f_{\mathrm{2D}}(0)$ satisfies the 2D optical theorem $W_\ext^{(\mathrm{SH})} = k_S^{-1}\operatorname{Im}\tilde{f}_{\mathrm{SH}}$, is analytic of zero exponential type in $\CC_+$ since $c_{\max}^{\mathrm{SH,in}}\le c_S$, and obeys $\tilde{f}_{\mathrm{SH}}(\omega) = \alpha_\stat^{(\mathrm{SH,2D})}k_S^2 + o(\omega^2)$ with $\omega^{-3}\operatorname{Im}\tilde{f}_{\mathrm{SH}}\in L^1(0,1)$ and $|\tilde{f}_{\mathrm{SH}}(\omega)|=O(|\omega|)$. Indented contour integration of $\tilde{f}_{\mathrm{SH}}(\omega)/\omega^3$ in $\CC_+$ gives \eqref{eq:prop1C_2DSH}.
\end{proof}

\subsection{Conversion between P- and S-waves}
\label{app:proof2}

\begin{proof}[Proof of Theorem~2A]
\emph{Step 1 ($2\kappa^2$ Betti identity).} In the real-harmonic orthonormal VSH basis $(\mathbf{L}_{\ell m}, \mathbf{N}_{\ell m}, \mathbf{M}_{\ell m})$, the power-normalized scattering matrix $\mathbf{S} = \bigl(\begin{smallmatrix}\mathbf{S}_{PP} & \mathbf{S}_{PS} \\ \mathbf{S}_{SP} & \mathbf{S}_{SS}\end{smallmatrix}\bigr)$ satisfies passivity $\mathbf{S}^\dagger\mathbf{S}\preceq\mathbf{I}$ and Betti reciprocity $\mathbf{S}^T = \mathbf{S}$ \cite{achenbach2003,muhlestein2016} (which holds for reciprocal Willis obstacles as well), hence $\mathbf{S}_{SP} = \mathbf{S}_{PS}^T$. The incoming plane-wave expansion vectors $\mathbf{a}_P(\hat{\mathbf{k}})$ and $\mathbf{a}_S(\hat{\mathbf{k}},\hat{\mathbf{e}}_\alpha)$ obey exact completeness relations over $S^2$:
\[
\frac{1}{4\pi}\int_{S^2}\mathbf{a}_P(\hat{\mathbf{k}})\mathbf{a}_P(\hat{\mathbf{k}})^\dagger\,d\Omega_{\hat{\mathbf{k}}} = \frac{\pi}{k_P^2}\mathbf{I}_P, \qquad
\frac{1}{4\pi}\int_{S^2}\sum_{\alpha=1}^2 \mathbf{a}_S(\hat{\mathbf{k}},\hat{\mathbf{e}}_\alpha)\mathbf{a}_S(\hat{\mathbf{k}},\hat{\mathbf{e}}_\alpha)^\dagger\,d\Omega_{\hat{\mathbf{k}}} = \frac{\pi}{k_S^2}\mathbf{I}_S.
\]
Therefore $\langle\sigma_{P\to S}\rangle_{\hat{\mathbf{k}}} = \frac{\pi}{k_P^2}\|\mathbf{S}_{SP}\|_F^2$ and $\langle\sigma_{S\to P}\rangle_{\hat{\mathbf{k}},\hat{\mathbf{e}}} = \frac{\pi}{2 k_S^2}\|\mathbf{S}_{PS}\|_F^2$ (both finite by super-exponential VSH decay of compact obstacles). Since $\mathbf{S}_{SP} = \mathbf{S}_{PS}^T$ implies $\|\mathbf{S}_{SP}\|_F^2 = \|\mathbf{S}_{PS}\|_F^2$ identically, dividing prefactors yields $\langle\sigma_{P\to S}\rangle_{\hat{\mathbf{k}}} = 2(k_S/k_P)^2\langle\sigma_{S\to P}\rangle_{\hat{\mathbf{k}},\hat{\mathbf{e}}} = 2\kappa^2\langle\sigma_{S\to P}\rangle_{\hat{\mathbf{k}},\hat{\mathbf{e}}}$.

\emph{Step 2 ($\ell=0$ immunity and elliptope).} Both $\mathbf{M}_{\ell m} = \nabla\times(\mathbf{r}z_\ell(k_S r)Y_{\ell m})$ and $\mathbf{N}_{\ell m} = k_S^{-1}\nabla\times\mathbf{M}_{\ell m}$ vanish identically for $\ell=0$ because $Y_{00}$ is constant. For an $\ell\ge 1$ coupled P--SV block with $S_{PP}^{(\ell)} = s_0$, $S_{SP}^{(\ell)} = s_1$, passivity gives $|s_0|^2 + |s_1|^2 \le 1$. Normalizing by $c_\ell := \frac{(2\ell+1)\pi}{k_P^2}$ yields $\tilde{\sigma}_\ext = 2(1-\operatorname{Re}s_0)$, $\tilde{\sigma}_{P\to S} = |s_1|^2$, $\tilde{\sigma}_\abs = 1-|s_0|^2-|s_1|^2$, and $\tilde{\sigma}_{P\to P} = |1-s_0|^2$. Since $|s_0|^2 \ge (\operatorname{Re} s_0)^2 = (1 - \tilde{\sigma}_\ext/2)^2$, we obtain $\tilde{\sigma}_\abs + \tilde{\sigma}_{P\to S} = 1 - |s_0|^2 \le \tilde{\sigma}_\ext - \tilde{\sigma}_\ext^2/4 \le 1$, proving \eqref{eq:elliptope_l} and its equality conditions; at scattering-matrix level, the explicit real $2\times 2$ symmetric contraction block $\bigl(\begin{smallmatrix}a & b \\ b & -a\end{smallmatrix}\bigr)$ ($a,b\in\RR$, $a^2+b^2\le 1$) directly attains the parabolic boundary and every conversion--absorption split along it, while replacing $a$ with a complex diagonal entry $s_0 = a + i c$ ($a,b,c\in\RR$, $a^2+c^2+b^2 \le 1$, e.g.\ $\bigl(\begin{smallmatrix}s_0 & b \\ b & -s_0^*\end{smallmatrix}\bigr)$) attains every strictly interior point at fixed extinction $\tilde{\sigma}_\ext = 2(1-a)$ (with $N_P$ identical copies attaining \eqref{eq:elliptope_NP}). For general non-symmetric obstacles with $N_P := \operatorname{rank}(\mathbf{I}_P - \mathbf{S}_{PP}) \ge 1$, because $\|\mathbf{S}_{PP}\|_\op \le 1$, any vector with $\mathbf{S}_{PP}\mathbf{v} = \mathbf{v}$ satisfies $\|\mathbf{S}_{PP}^\dagger\mathbf{v}\|_2 \le \|\mathbf{v}\|_2$ and $\langle\mathbf{v},\mathbf{S}_{PP}^\dagger\mathbf{v}\rangle = \|\mathbf{v}\|_2^2$, hence $\mathbf{S}_{PP}^\dagger\mathbf{v} = \mathbf{v}$ and $\mathbf{S}_{SP}\mathbf{v} = \mathbf{0}$; thus $\ker(\mathbf{I}_P - \mathbf{S}_{PP})$ is an exact reducing subspace of codimension $N_P$. Restricting to its $N_P$-dimensional orthogonal complement gives $\langle\sigma_\abs^{(P)}\rangle + \langle\sigma_{P\to S}\rangle = \frac{\pi}{k_P^2}(N_P - \|\mathbf{S}_{PP,\mathrm{act}}\|_F^2)$, and Cauchy--Schwarz $\|\mathbf{S}_{PP,\mathrm{act}}\|_F^2 \ge N_P^{-1}|\tr\mathbf{S}_{PP,\mathrm{act}}|^2 \ge N_P^{-1}(N_P - \frac{k_P^2}{2\pi}\langle\sigma_\ext^{(P)}\rangle)^2$ proves \eqref{eq:elliptope_NP} (while $N_P=0 \implies \mathbf{S}_{PP}=\mathbf{I}_P \implies \mathbf{S}_{SP}=\mathbf{0}$ by passivity). For Part~(3c), letting $\mathbf{E}$ embed the $N_P$-dimensional incoming P-subspace into the full P-channel space and retaining all outgoing channels gives $\langle\sigma_\abs^{(P,\le L)}\rangle + \langle\sigma_{P\to S}^{(\le L)}\rangle = \frac{\pi}{k_P^2}(N_P - \|\mathbf{S}_{PP}\mathbf{E}\|_F^2) \le \frac{\pi}{k_P^2}(N_P - \|\mathbf{E}^\dagger\mathbf{S}_{PP}\mathbf{E}\|_F^2)$, to which the identical Cauchy--Schwarz bound on $\tr(\mathbf{E}^\dagger\mathbf{S}_{PP}\mathbf{E})$ applies.
\end{proof}

\begin{proof}[Proof of Theorem~2B]
Integration by parts on $\langle\mathbf{Y},\mathbf{J}\rangle_\Omega = \int_\Omega \mathbf{u}^\dagger(\mathbf{f}_{\mathrm{pol}} - \nabla\cdot\boldsymbol{\sigma}_{\mathrm{pol}})\,dV$ gives $P_\abs = \frac{\omega}{2}\operatorname{Im}\langle\mathbf{Y},\mathbf{J}\rangle_\Omega = \frac{\omega}{2}\langle\mathbf{J},\mathbf{A}\mathbf{J}\rangle_\Omega$ (for viscoelastic stiffness $\Delta\mathbf{C} = \Delta\mathbf{C}' - i\mathbf{C}''$ with $\mathbf{C}''\succeq c_C\mathbf{I}_6$, $\mathbf{A}_{\varepsilon\varepsilon} = \ImH(\Delta\mathbf{C}^{-1}) = \Delta\mathbf{C}^{-\dagger}\mathbf{C}''\Delta\mathbf{C}^{-1} \succ 0$). Substituting $\mathbf{Y} = \mathbf{Y}^\inc + \mathcal{G}_\Omega\mathbf{J}$ and splitting $\ImH\hat{\mathbf{G}}(\mathbf{k};\omega)$ from \eqref{eq:green_k} into the $|\mathbf{k}|=k_P$ and $|\mathbf{k}|=k_S$ shells yields $\mathbf{R} = \mathbf{R}_P + \mathbf{R}_S$ and Part~(1). When $\mathbf{A}\succeq c_A\mathbf{I}_9$, $\mathbf{M}_{\alpha,\beta}(\lambda)$ is uniformly coercive on $L^2(\Omega;\CC^9)$, so Lax--Milgram and completing the square at $\mathbf{J}^* = \frac{i\lambda}{2}\mathbf{M}_{\alpha,\beta}(\lambda)^{-1}\mathbf{Y}_P^\inc$ prove Part~(2) (and identically on $\mathcal{V}_N$ for the finite-subspace bound, and on $L^2(\Omega;\CC^6)$ with $\lambda^*=2$ for Part~4).

To prove \eqref{eq:qcqp_divergence} when $\mathbf{A}_{ff} = \mathbf{0}$, choose an open ball $B_{r_0}(\mathbf{x}_0) \subset \Omega$ and consider pure-force sources $\mathbf{J} = (\nabla\phi,\mathbf{0})$ with $\phi \in C_c^\infty(B_{r_0}(\mathbf{x}_0))$. Then $\hat{\mathbf{f}}(\mathbf{k}) = i\mathbf{k}\hat{\phi}(\mathbf{k})$ is purely longitudinal, so $\langle\mathbf{J},\mathbf{R}_S\mathbf{J}\rangle_\Omega = 0$ and $\langle\mathbf{J},\mathbf{A}\mathbf{J}\rangle_\Omega = 0$. From \eqref{eq:green_k} on $|\mathbf{k}|=k_P$,
\[
\langle\mathbf{J},\mathbf{R}_P\mathbf{J}\rangle_\Omega = \frac{k_P^3}{16\pi^2\rho_0 c_P^2}\int_{S^2}|\hat{\phi}(k_P\hat{\mathbf{n}})|^2\,d\Omega_{\hat{\mathbf{n}}}, \qquad
\langle\mathbf{Y}_P^\inc,\mathbf{J}\rangle_\Omega = i k_P u_0^*\,\hat{\phi}(k_P\hat{\mathbf{k}}).
\]
Optimizing the scalar amplitude of $\phi$ and dividing by $I_P = \frac{1}{2}\rho_0 c_P\omega^2|u_0|^2$ gives
\[
\frac{D_{\alpha,\beta}(\lambda)}{I_P} \ge \lambda\,\frac{4\pi^2}{k_P^2}\sup_{\substack{\phi\in C_c^\infty(B_{r_0}(\mathbf{x}_0)) \\ \hat{\phi}|_{|\mathbf{k}|=k_P}\not\equiv 0}}\frac{|\hat{\phi}(k_P\hat{\mathbf{k}})|^2}{\int_{S^2}|\hat{\phi}(k_P\hat{\mathbf{n}})|^2\,d\Omega_{\hat{\mathbf{n}}}}.
\]
Choosing $\phi_L(\mathbf{x}) = \sum_{\ell=0}^L c_\ell\chi_\ell(|\mathbf{x}-\mathbf{x}_0|)Y_{\ell 0}(\widehat{\mathbf{x}-\mathbf{x}_0})$ (axis along $\hat{\mathbf{k}}$) with radial profiles $\chi_\ell\in C_c^\infty(0,r_0)$ having nonzero spherical Bessel transforms $\int_0^{r_0}\chi_\ell(r)j_\ell(k_P r)r^2 dr \neq 0$ so that $e^{i k_P\hat{\mathbf{n}}\cdot\mathbf{x}_0}\hat{\phi}_L(k_P\hat{\mathbf{n}}) = \sum_{\ell=0}^L Y_{\ell 0}(\hat{\mathbf{k}})Y_{\ell 0}(\hat{\mathbf{n}})$ yields the ratio $\sum_{\ell=0}^L (2\ell+1)/(4\pi) = (L+1)^2/(4\pi)$. Hence $D_{\alpha,\beta}(\lambda)/I_P \ge \lambda\pi(L+1)^2/k_P^2$ for every $\lambda > \max(\alpha,\beta)$; taking the infimum over $\lambda$ proves \eqref{eq:qcqp_divergence}.
\end{proof}

\subsection{The largest coupling of a small scatterer}
\label{app:proof3}

\begin{proof}[Proof of Theorem~3 and Lemma~\ref{lem:complex_completion}]
\emph{Step 1 (Exact radiation-reaction matrix).} The Fourier source $\hat{f}_i(\mathbf{k}) = F_i - i k_p M_{ip}^{\mathrm{tot}}$ radiates power $P_\rad = \frac{\omega}{2}\int \frac{d^3k}{(2\pi)^3}\hat{f}_i^*\ImH\hat{G}_{ij}\hat{f}_j$. Performing the radial delta-shell integral from \eqref{eq:green_k} yields
\[
P_\rad = \frac{1}{8\pi\rho_0}\left[\frac{k_P^2}{c_P}\left\langle|\hat{\mathbf{k}}\cdot\hat{\mathbf{f}}(k_P\hat{\mathbf{k}})|^2\right\rangle_{S^2} + \frac{k_S^2}{c_S}\left\langle|\hat{\mathbf{f}}(k_S\hat{\mathbf{k}})|^2 - |\hat{\mathbf{k}}\cdot\hat{\mathbf{f}}(k_S\hat{\mathbf{k}})|^2\right\rangle_{S^2}\right].
\]
Parity on $S^2$ eliminates $\mathbf{F}\leftrightarrow\mathbf{M}^{\mathrm{tot}}$ cross-terms; symmetry/antisymmetry eliminates $\mathbf{M}^{\mathrm{sym}}\leftrightarrow\mathbf{M}^{\mathrm{anti}}$ cross-terms; tracelessness of $\mathbf{M}_\dev$ eliminates $M_0\leftrightarrow\mathbf{M}_\dev$ cross-terms. Evaluating isotropic angular averages ($\langle\hat{k}_i\hat{k}_j\rangle = \frac{1}{3}\delta_{ij}$, $\langle\hat{k}_i\hat{k}_j\hat{k}_p\hat{k}_q\rangle = \frac{1}{15}(\delta_{ij}\delta_{pq}+\delta_{ip}\delta_{jq}+\delta_{iq}\delta_{jp})$) on each of the four channels gives \eqref{eq:Rel_entries} directly: $\mathbf{F}$ radiates P+S with weights $(1/3, 2/3)$; $M_0$ radiates pure P with weight $1/3$; $\mathbf{M}_\dev$ radiates P+S with weights $(2/15, 1/5)$; and $\mathbf{N}$ ($\hat{\mathbf{f}} = +\frac{i}{2}\mathbf{k}\times\mathbf{N}$) radiates pure S with weight $\frac{1}{4}\cdot\frac{2}{3} = \frac{1}{6}$, giving $r_\rot = \omega^3/(24\pi\rho_0 c_S^5)$.

\emph{Step 2 (Passivity, $3\times 3$ Loewner ellipsoid, and Lemma~\ref{lem:complex_completion}).} Conjugating $\ImH(\boldsymbol{\alpha}_{\mathrm{el}}) - \boldsymbol{\alpha}_{\mathrm{el}}^\dagger\mathbf{R}_{\mathrm{el}}\boldsymbol{\alpha}_{\mathrm{el}} \succeq 0$ by $\mathbf{R}_{\mathrm{el}}^{1/2}$ gives $\mathbf{I}_{12} - \mathbf{S}^\dagger\mathbf{S} = 4(\ImH(\mathbf{T}) - \mathbf{T}^\dagger\mathbf{T}) \succeq 0$. Partitioning $\mathbf{S} = \bigl(\begin{smallmatrix}\mathbf{S}_{11} & \mathbf{S}_{1,\perp} \\ \mathbf{S}_{1,\perp}^T & \mathbf{S}_{\perp\perp}\end{smallmatrix}\bigr)$ between the 3D force and 9D gradient blocks, $\mathbf{S}\mathbf{S}^\dagger\preceq\mathbf{I}_{12}$ gives $\mathbf{T}_{1,\perp}\mathbf{T}_{1,\perp}^\dagger = \frac{1}{4}\mathbf{S}_{1,\perp}\mathbf{S}_{1,\perp}^\dagger \preceq \frac{1}{4}\mathbf{I}_3$, which expands to \eqref{eq:willis_loewner} and immediately implies \eqref{eq:willis_bulk}--\eqref{eq:willis_shear_chiral}. For Lemma~\ref{lem:complex_completion}: $\mathbf{S}_{\perp\perp}^T = (\mathbf{Q}^\dagger)^T\mathbf{W}^T(\mathbf{Q}^*)^T = \mathbf{Q}^*\mathbf{W}\mathbf{Q}^\dagger = \mathbf{S}_{\perp\perp}$, $\mathbf{S}_{\perp\perp}\mathbf{U}^\dagger = \mathbf{Q}^*\mathbf{W}(\mathbf{U}\mathbf{Q})^\dagger = \mathbf{0}$, and $\mathbf{S}_{\perp\perp}\mathbf{S}_{\perp\perp}^\dagger = \mathbf{Q}^*\mathbf{Q}^T = (\mathbf{Q}\mathbf{Q}^\dagger)^* = \mathbf{I}_9 - \mathbf{U}^T\mathbf{U}^*$, giving $\mathbf{S}^T=\mathbf{S}$ and $\mathbf{S}\mathbf{S}^\dagger = \mathbf{I}_{12}$. Ordering channels as $\mathbf{F}\;(0,1,2)$, $M_0\;(3)$, $\mathbf{M}_\dev\;(4..8)$, $\mathbf{N}\;(9..11)$, taking $\mathbf{S}_{\mathrm{Loewner}}$ with three disjoint swaps $(0\leftrightarrow 3,\; 1\leftrightarrow 4,\; 2\leftrightarrow 9)$ of entry $i$ and $+1$ on the remaining six diagonal channels yields $\mathbf{S}_{\mathrm{Loewner}}^T = \mathbf{S}_{\mathrm{Loewner}}$, $\mathbf{S}_{\mathrm{Loewner}}^\dagger\mathbf{S}_{\mathrm{Loewner}} = \mathbf{I}_{12}$, and simultaneously saturates $\mathbf{T}_{1,\perp}\mathbf{T}_{1,\perp}^\dagger = \frac{1}{4}\mathbf{I}_3$ along with all three individual ceilings \eqref{eq:willis_bulk}--\eqref{eq:willis_shear_chiral} along $\hat{\mathbf{e}}_1, \hat{\mathbf{e}}_2, \hat{\mathbf{e}}_3$.

\emph{Step 3 (Directional absorption contrast).} Set $\mathbf{v}(\mathbf{Y}^\inc) := \sqrt{\frac{\omega}{2 I_\inc}}\mathbf{R}_{\mathrm{el}}^{-1/2}\mathbf{Y}^\inc$, so $\sigma_\abs = \frac{1}{4}(\|\mathbf{v}\|_2^2 - \|\mathbf{S}\mathbf{v}\|_2^2)$. For $\pm\hat{\mathbf{z}}$ incidence ($u_0=1$), $\mathbf{v}_\pm = \mathbf{v}_{\mathrm{odd}} \pm i\mathbf{v}_{\mathrm{even}}$ with real orthogonal $\mathbf{v}_{\mathrm{odd}}\perp\mathbf{v}_{\mathrm{even}}$. With $\mathbf{P}:=\mathbf{S}^\dagger\mathbf{S}$ ($\mathbf{0}\preceq\mathbf{P}\preceq\mathbf{I}_{12}$),
\[
\sigma_\abs(+\hat{\mathbf{z}}) - \sigma_\abs(-\hat{\mathbf{z}}) = \frac{1}{4}(\|\mathbf{S}\mathbf{v}_-\|_2^2 - \|\mathbf{S}\mathbf{v}_+\|_2^2) = \operatorname{Im}(\mathbf{v}_{\mathrm{odd}}^T \mathbf{P}\mathbf{v}_{\mathrm{even}}).
\]
On the 2D subspace spanned by unit vectors $\hat{\mathbf{e}}_1, \hat{\mathbf{e}}_2$, any $2\times 2$ compression $\mathbf{0}\preceq\mathbf{P}_2\preceq\mathbf{I}_2$ obeys $|p_{12}| \le \frac{1}{2}$ by Schur/AM--GM \cite{horn2013}, yielding $|\sigma_\abs(+\hat{\mathbf{z}})-\sigma_\abs(-\hat{\mathbf{z}})| \le \frac{1}{2}\|\mathbf{v}_{\mathrm{odd}}\|_2\|\mathbf{v}_{\mathrm{even}}\|_2$. Setting $\mathbf{w} = (\hat{\mathbf{e}}_1 - i\hat{\mathbf{e}}_2)/\sqrt{2}$ and $\mathbf{S}_{\mathrm{opt}} = \mathbf{w}^*\mathbf{w}^\dagger$ satisfies $\mathbf{S}_{\mathrm{opt}}^T = \mathbf{S}_{\mathrm{opt}}$, $\|\mathbf{S}_{\mathrm{opt}}\|_\op = 1$ (with rank-11 absorption defect $\operatorname{rank}(\mathbf{I}_{12}-\mathbf{S}_{\mathrm{opt}}^\dagger\mathbf{S}_{\mathrm{opt}}) = 11$, retaining one lossless singular direction $\mathbf{w}$), and attains $\operatorname{Im}(\hat{\mathbf{e}}_1^T \mathbf{P}\hat{\mathbf{e}}_2) = +\frac{1}{2}$ identically. Substituting the incident P-wave ($u_z=1$, $e_0 = ik_P/\sqrt{3}$, $e_{\dev,1} = ik_P\sqrt{2/3}$) and S-wave ($u_x=1$, $|e_{\dev,4}|^2 = k_S^2/2$, $|\theta_y|^2 = k_S^2/4$) norms yields \eqref{eq:dir_abs_P} and \eqref{eq:dir_abs_S} separately.
\end{proof}

\subsection{Barriers for Rayleigh waves}
\label{app:proof4}

\begin{proof}[Proof of Lemma~\ref{lem:lamb_cauchy}]
Define single-valued branches $\gamma_P(s)=s\sqrt{1-q/s^2}$ and $\gamma_S(s)=s\sqrt{1-1/s^2}$ on $\Omega_0 := \CC\setminus[-1,1]$ with $\gamma_{P,S}(s)\sim +s$ as $|s|\to\infty$. Then $R(s) = -2(1-q)s^2 + O(1) = -\frac{s^2}{1-\nu} + O(1)$ as $|s|\to\infty$, giving $\Delta_{|s|=\mathcal{R}}\arg R = 4\pi$. Along the cut edges $s\pm i0^+$, $R > 0$ on $(-\sqrt{q},\sqrt{q})$, while on $(\sqrt{q},1)$ and $(-1,-\sqrt{q})$, $\operatorname{Im} R$ has constant nonzero sign on each edge with $R(\pm 1)=1$ (at $\nu=0, q=1/2$, infinitesimal semicircle indentations around $s=\pm 1/\sqrt{2}$ keep $\arg R$ within the same half-plane), so the net change of $\arg R$ around $[-1,1]$ vanishes. By the Argument Principle, $R(s)$ has exactly two zeros in $\Omega_0$, namely the simple real roots $\pm s_R$ ($R(\pm 1)=1>0$, $R(\pm\infty)=-\infty$).

Set $F_z(s) := -\gamma_P(s)/R(s)$ and $F_x(s) := -\gamma_S(s)/R(s)$, both meromorphic on $\Omega_0$ with simple poles only at $\pm s_R$ (residue $+\gamma_{P,S}(s_R)/|R'(s_R)|$ each) and identical asymptotics $F_{z,x}(s) = (1-\nu)/s + O(s^{-3})$ as $|s|\to\infty$. Deforming the counterclockwise circle $|s|=\mathcal{R}\to\infty$ (integral $2\pi i(1-\nu)$) onto $\pm s_R$ plus a dogbone loop around $[-1,1]$ (whose lower edge $s-i0^+$ carries the outgoing Lamb branch on $(0,1)$ and whose upper edge is its Schwarz conjugate; at $\nu=0$ the integrable $|s\mp 1/\sqrt{2}|^{-1/2}$ singularity contributes zero on indentation arcs) gives
\[
2\pi i(1-\nu) = 2\pi i\cdot\frac{2\gamma_{P,S}(s_R)}{|R'(s_R)|} + 2i\int_{-1}^1 \operatorname{Im} F_{z,x}(s-i0^+)\,ds = 4i\left(I_R^{z,x} + I_\bulk^{z,x}\right),
\]
using evenness of $\operatorname{Im} F_{z,x}(s-i0^+)$ on $[-1,1]$ (on $(-1,-\sqrt{q})-i0^+$, the single-valued branch $\gamma_P(s) = s\sqrt{1-q/s^2}$ takes the negative real value $-\sqrt{s^2-q}$, so $F_{z,x}(-s-i0^+) = -F_{z,x}(s-i0^+)^*$ and hence $\operatorname{Im} F_{z,x}(-s-i0^+) = +\operatorname{Im} F_{z,x}(s-i0^+)$), which proves \eqref{eq:lamb_cauchy_id} and Part~(2) ($\kappa > 1 \implies \gamma_P(s_R) > \gamma_S(s_R) > 0$). Squaring $(2x-1)^2 = 4x\sqrt{x-q}\sqrt{x-1}$ ($x=s_R^2$) gives $q(x)$, $1-\nu = [2(1-q)]^{-1}$, $|R'(s_R)| = P_3(x)/[\sqrt{x}(x-1)(2x-1)^2]$, and \eqref{eq:eta_algebraic}, with $dq/dx = P_3(x)/[16x^3(x-1)^2] > 0$ and $dq/d\nu < 0$, so $x(\nu)$ is strictly decreasing. Since $q(\frac{12}{11}) = -\frac{83}{2304} < 0$, every admissible $\nu \in (-1,1/2)$ has $u := x-1 > \frac{1}{11}$. Direct differentiation gives
\begin{align*}
\frac{d(\eta_z+\eta_x)}{dx} &= \frac{(2x-1)(8x^2-8x+1)Q_{6,\mathrm{sum}}(x)}{32x^{7/2}(x-1)^{3/2}P_3(x)^2},\\
\frac{d\eta_z}{dx} &= \frac{(2x-1)^3 Q_{6,z}(x)}{32x^{7/2}(x-1)^{3/2}P_3(x)^2},\qquad
\frac{d\eta_x}{dx} = \frac{(2x-1)Q_{6,x}(x)}{8x^{5/2}\sqrt{x-1}\,P_3(x)^2},
\end{align*}
where $Q_{6,\mathrm{sum}}(1+u) = 128u^6+256u^5+288u^4+248u^3+114u^2+(15u-1) > \frac{4}{11} > 0$, $Q_{6,z}(1+u) = 128u^6+192u^5+160u^4+160u^3+(82u^2+7u-1) > \frac{38}{121} > 0$, and $Q_{6,x}(1+u) = 128u^6+320u^5+416u^4+352u^3+162u^2+29u+1 > 1 > 0$. Thus all three functions are strictly decreasing in $\nu$. Finally, $q(\frac{11}{10}) = \frac{7}{242}$ and $q(2) = \frac{47}{64}$ lie in $(0,3/4)$ with $[\eta_z(\frac{11}{10})+\eta_x(\frac{11}{10})]^2 = \frac{6{,}324{,}066{,}576}{19{,}391{,}989{,}859} < 1 < \frac{6{,}765{,}201}{3{,}276{,}800} = [\eta_z(2)+\eta_x(2)]^2$, proving existence and uniqueness of $\nu_c$ (whose squared equation yields the degree-12 polynomial in $x_c$).
\end{proof}

\begin{proof}[Proof of Theorem~4A(1)]
A vertical surface point force $F_z = \alpha_{zz} u_z^\inc(\mathbf{0})$ (radiation-dressed response $\alpha_{zz}$) radiates total power $P_\rad = \frac{\omega}{2}|F_z|^2 g_0$ with $g_0 := \operatorname{Im} G_{zz}^{\mathrm{3D}}(0) = \frac{k_S}{2\pi\mu_0}(I_R^{\mathrm{3D},z} + I_\bulk^{\mathrm{3D},z})$, of which fraction $\eta_R^{\mathrm{3D},z}$ enters the isotropic ($m=0$) cylindrical Rayleigh channel ($P_{R\to R} = \frac{\omega}{2}\eta_R^{\mathrm{3D},z} g_0 |F_z|^2$). Normalizing cross-widths by the incident 2D plane-Rayleigh energy flux per unit crest length $I_R^{\mathrm{2D}} = \frac{\omega k_R}{8}(\eta_R^{\mathrm{3D},z} g_0)^{-1}|u_z^\inc(\mathbf{0})|^2$ (obtained from the $s_R$ residue of $\hat{G}_{zz}^{\mathrm{3D}}$ and Hankel far-field asymptotics) and setting dimensionless $t := \alpha_{zz} g_0$, passivity reads $\operatorname{Im} t \ge |t|^2 \iff |t - i/2| \le 1/2$, while $W_\ext = P_\ext/I_R^{\mathrm{2D}} = (4/k_R)\eta_R^{\mathrm{3D},z}\operatorname{Im} t$, $W_{R\to R} = (4/k_R)(\eta_R^{\mathrm{3D},z})^2 |t|^2$, $W_{R\to\bulk} = (4/k_R)\eta_R^{\mathrm{3D},z}(1-\eta_R^{\mathrm{3D},z})|t|^2$, and $W_\abs = (4/k_R)\eta_R^{\mathrm{3D},z}(\operatorname{Im} t - |t|^2)$; optimizing over $|t - i/2| \le 1/2$ yields \eqref{eq:thm4A_3D} with inverse realizability $\alpha_{zz} = t/g_0$.
\end{proof}

\begin{proof}[Proof of Theorems~4A(2)--4C]
In 2D plane strain on $z \le 0$ ($s := k_x/k_S$), the dimensional Fourier surface Green's matrix at $z=0$ is
\[
\hat{\mathbf{G}}^{\mathrm{2D}}(k_x) = -\frac{1}{\mu_0 k_S R(s)}\begin{pmatrix} \gamma_P(s) & i s\,[2s^2 - 1 - 2\gamma_P(s)\gamma_S(s)] \\ -i s\,[2s^2 - 1 - 2\gamma_P(s)\gamma_S(s)] & \gamma_S(s) \end{pmatrix}.
\]
Because the off-diagonal terms are odd in $s$, $\ImH G_{zx}^{\mathrm{2D}}(x=0) = 0$ identically, so vertical and horizontal line forces are orthogonal in total radiated power: $\mathbf{G} := \ImH\mathbf{G}^{\mathrm{2D}}(0) = \diag(g_z, g_x) \succ \mathbf{0}$ with $g_{z,x} = (\pi\mu_0)^{-1}(I_R^{z,x} + I_\bulk^{z,x}) = \frac{1-\nu}{2\mu_0}$. For any radiation-dressed reciprocal contact response $\boldsymbol{\alpha} = \boldsymbol{\alpha}^T$ mapping incident displacement to induced force ($\mathbf{F} = \boldsymbol{\alpha}\mathbf{u}^\inc(\mathbf{0})$, absorbing any singular bare point-contact self-compliance), extinction minus total radiation power equals $P_\abs = \frac{\omega}{2}\mathbf{u}^{\inc\dagger}(\ImH\boldsymbol{\alpha} - \boldsymbol{\alpha}^\dagger\mathbf{G}\boldsymbol{\alpha})\mathbf{u}^\inc \ge 0$. Defining the normalized local scattering matrix
\[
\mathbf{S}_{\mathrm{loc}} := \mathbf{I}_2 + 2i\,\mathbf{G}^{1/2}\boldsymbol{\alpha}\mathbf{G}^{1/2}
\quad\Longleftrightarrow\quad
\boldsymbol{\alpha} = \mathbf{G}^{-1/2}\frac{\mathbf{S}_{\mathrm{loc}} - \mathbf{I}_2}{2i}\mathbf{G}^{-1/2},
\]
direct expansion gives $\mathbf{I}_2 - \mathbf{S}_{\mathrm{loc}}^\dagger\mathbf{S}_{\mathrm{loc}} = 4\,\mathbf{G}^{1/2}(\ImH\boldsymbol{\alpha} - \boldsymbol{\alpha}^\dagger\mathbf{G}\boldsymbol{\alpha})\mathbf{G}^{1/2}$, establishing an exact bijection between passive reciprocal dressed contact responses ($\boldsymbol{\alpha}^T = \boldsymbol{\alpha}$, $\ImH\boldsymbol{\alpha} \succeq \boldsymbol{\alpha}^\dagger\mathbf{G}\boldsymbol{\alpha}$) and complex symmetric contractions ($\mathbf{S}_{\mathrm{loc}}^T = \mathbf{S}_{\mathrm{loc}}$, $\|\mathbf{S}_{\mathrm{loc}}\|_\op \le 1$). At the right-going Rayleigh pole $s = +s_R > 1$, $R'(s_R) = -|R'(s_R)| < 0$ and $(2s_R^2-1)^2 = 4s_R^2\gamma_P\gamma_S$ with $2s_R^2-1 > 0$ yield $s_R[2s_R^2-1-2\gamma_P\gamma_S] = \frac{2s_R^2-1}{2s_R} = +\sqrt{\gamma_P(s_R)\gamma_S(s_R)} > 0$. Thus the $+s_R$ residue matrix factorizes identically as
\[
\begin{pmatrix} \gamma_P(s_R) & +i\sqrt{\gamma_P(s_R)\gamma_S(s_R)} \\ -i\sqrt{\gamma_P(s_R)\gamma_S(s_R)} & \gamma_S(s_R) \end{pmatrix} = \begin{pmatrix} \sqrt{\gamma_P(s_R)} \\ -i\sqrt{\gamma_S(s_R)} \end{pmatrix}\begin{pmatrix} \sqrt{\gamma_P(s_R)} & +i\sqrt{\gamma_S(s_R)} \end{pmatrix}.
\]
Evaluating the contour residue of $\mathbf{u}^{\mathrm{sc}}(x) = (2\pi)^{-1}\int \hat{\mathbf{G}}^{\mathrm{2D}}(k_x)e^{ik_x x}\,dk_x\,\mathbf{F}$ for $x \gtrless 0$ yields outgoing Rayleigh fields $\mathbf{u}_R^{\mathrm{sc}}(x) = i\,\mathbf{G}_R^{(\pm)}\mathbf{F}\,e^{i k_R |x|}$ ($x \gtrless 0$) where $\mathbf{G}_R^{(\pm)} = \frac{1}{\mu_0|R'(s_R)|}\mathbf{e}_\pm\mathbf{e}_\pm^\dagger = 2\,\mathbf{G}^{1/2}\mathbf{c}_\pm\mathbf{c}_\pm^\dagger\mathbf{G}^{1/2}$ with normalized retrograde Rayleigh coupling columns $\mathbf{c}_\pm = (\sqrt{\eta_z/2}, \mp i\sqrt{\eta_x/2})^T$ (since $2 g_z \cdot \frac{\eta_z}{2} = \frac{I_R^z}{\pi\mu_0} = \frac{\gamma_P(s_R)}{\mu_0|R'(s_R)|}$, accounting for the exact factor of $2$ between $\mathbf{G}_R^{(\pm)}$ and $\mathbf{C}$). In the flux-normalized Rayleigh port basis $\mathbf{u}_R^\inc(0) = \sqrt{2}\,\mathbf{G}^{1/2}\mathbf{C}\mathbf{a}_{\mathrm{in}}$ ($P_{\mathrm{in}} = \frac{\omega}{4}\|\mathbf{a}_{\mathrm{in}}\|_2^2$), the outgoing port amplitudes satisfy $\mathbf{a}_{\mathrm{out}} = (\mathbf{I}_2 + 2i\,\mathbf{C}^\dagger\mathbf{G}^{1/2}\boldsymbol{\alpha}\mathbf{G}^{1/2}\mathbf{C})\mathbf{a}_{\mathrm{in}} = [\mathbf{I}_2 + \mathbf{C}^\dagger(\mathbf{S}_{\mathrm{loc}} - \mathbf{I}_2)\mathbf{C}]\mathbf{a}_{\mathrm{in}}$, deriving \eqref{eq:thm4_SR} together with inverse physical realizability of every attaining contraction $\mathbf{S}_{\mathrm{loc}}$. Direct algebra checks passivity $\mathbf{I}_2 - \mathbf{S}_R^\dagger\mathbf{S}_R = \mathbf{C}^\dagger(\mathbf{I}_2 - \mathbf{S}_{\mathrm{loc}}^\dagger\mathbf{S}_{\mathrm{loc}})\mathbf{C} + \mathbf{C}^\dagger(\mathbf{S}_{\mathrm{loc}}-\mathbf{I}_2)^\dagger(\mathbf{I}_2-\mathbf{C}\mathbf{C}^\dagger)(\mathbf{S}_{\mathrm{loc}}-\mathbf{I}_2)\mathbf{C} \succeq 0$ and reciprocity $T_+ = T_- = T$. Now $T = 1 - \frac{\eta_z+\eta_x}{2} + \mathbf{c}_+^\dagger\mathbf{S}_{\mathrm{loc}}\mathbf{c}_+$ with $|\mathbf{c}_+^\dagger\mathbf{S}_{\mathrm{loc}}\mathbf{c}_+| \le \|\mathbf{c}_+\|_2^2 = \frac{\eta_z+\eta_x}{2}$, yielding \eqref{eq:thm4_Tmin} with attainment at $\mathbf{S}_{\mathrm{loc}}=-\mathbf{I}_2$ ($\eta_z+\eta_x \le 1$) and $\mathbf{S}_{\mathrm{loc}} = (1 - \frac{2}{\eta_z+\eta_x})\mathbf{I}_2$ ($T=0$ for $\eta_z+\eta_x \ge 1$). For reflectance, $R_+ = \mathbf{c}_-^\dagger\mathbf{S}_{\mathrm{loc}}\mathbf{c}_+ - \mathbf{c}_-^\dagger\mathbf{c}_+$; because $\mathbf{c}_-^\dagger\mathbf{c}_+ = (\eta_z - \eta_x)/2$, the triangle inequality and Lemma~\ref{lem:lamb_cauchy}(2) give $|R_+| \le \frac{\eta_z+\eta_x}{2} + \frac{|\eta_z-\eta_x|}{2} = \max(\eta_z,\eta_x) = \eta_z(\nu)$, proving \eqref{eq:thm4B_Rmax}. Absorption obeys $A = \mathbf{c}_+^\dagger(\mathbf{I}_2-\mathbf{S}_{\mathrm{loc}}^\dagger\mathbf{S}_{\mathrm{loc}})\mathbf{c}_+ \le \frac{\eta_z+\eta_x}{2}$, and expanding $R_\pm = \frac{\eta_z}{2}(s_{zz}-1) - \frac{\eta_x}{2}(s_{xx}-1) \mp i\sqrt{\eta_z\eta_x}\,s_{zx}$ gives $R_+ - R_- = -2i\sqrt{\eta_z\eta_x}\,s_{zx}$, proving \eqref{eq:thm4C_asym} via $|s_{zx}| \le \|\mathbf{S}_{\mathrm{loc}}\|_\op \le 1$.
\end{proof}

\begin{proof}[Proof of Theorem~4D and Corollary~\ref{cor:4E}]
In Fourier space,
\[
\langle\mathbf{t},\mathcal{G}_\bulk\mathbf{t}\rangle = \frac{1}{2\pi\mu_0}\int_{-k_S}^{k_S}\hat{\mathbf{t}}(k_x)^\dagger\mathbf{B}(k_x)\hat{\mathbf{t}}(k_x)\,dk_x,
\]
where passivity of radiated bulk shear power ensures $\mathbf{B}(k_x) \succeq \mathbf{0}$ throughout $k_P \le |k_x| \le k_S$. For $|k_x| < k_P$ ($|s|<\sqrt{q}$), $\gamma_P = -i\sqrt{q-s^2}$ and $\gamma_S = -i\sqrt{1-s^2}$ make $R(s) = (2s^2-1)^2 + 4s^2\sqrt{(q-s^2)(1-s^2)} > 0$ real positive while the off-diagonal entries of $\hat{\mathbf{G}}^{\mathrm{2D}}(k_x)$ are purely imaginary antisymmetric (zero Hermitian imaginary part), yielding
\[
\mathbf{B}(k_x) = \frac{1}{k_S R(s)}\diag\!\left(\sqrt{q-s^2},\;\sqrt{1-s^2}\right) \succ \mathbf{0}
\]
strictly on $(-k_P, k_P)$. By Paley--Wiener \cite[Thm.~19.3]{rudin1987}, compact support $\operatorname{supp}(\mathbf{t})\subset I_w$ forces $\hat{\mathbf{t}}$ entire; hence $\langle\mathbf{t},\mathcal{G}_\bulk\mathbf{t}\rangle = 0 \implies \hat{\mathbf{t}}\equiv\mathbf{0}$ on $(-k_P,k_P) \implies \mathbf{t}=\mathbf{0}$, proving Part~(1). Compactness of $S(V_M)$ gives Part~(2), with $\hat{\mathbf{1}}_{I_w}(k_x) = w\operatorname{sinc}(k_x w/2)$ vanishing at $k_R w = 2\pi m$. For Part~(3), $t_m(x) = P_m(2x/w)\mathbf{e}_z$ has $\hat{t}_m(k_x) = w(-i)^m j_m(k_x w/2)$; since $j_m(z) = \frac{z^m}{(2m+1)!!}(1+O(z^2/m))$ uniformly on $|z|\le k_R w/2$, the bulk-to-Rayleigh power ratio is bounded by $(I_\bulk^z/I_R^z)\,s_R^{-2m}(1+O(m^{-1})) \to 0$ as $s_R(\nu) > 1$.

For Corollary~\ref{cor:4E}, on any finite-dimensional real, conjugation-invariant, $\mathcal{P}$-invariant contact subspace $\mathcal{V}$, the positive-definite radiation Gram matrix $\mathbf{G}_{\mathcal{V}} := \mathcal{G}_\rad|_{\mathcal{V}} \succ \mathbf{0}$ is real symmetric in any real even/odd orthonormal basis, so the exact same bijection $\mathbf{S}_{\mathrm{loc}} := \mathbf{I}_{\mathcal{V}} + 2i\,\mathbf{G}_{\mathcal{V}}^{1/2}\boldsymbol{\alpha}_{\mathcal{V}}\mathbf{G}_{\mathcal{V}}^{1/2}$ maps passive reciprocal dressed responses $\boldsymbol{\alpha}_{\mathcal{V}} = \boldsymbol{\alpha}_{\mathcal{V}}^T$ onto symmetric contractions $\mathbf{S}_{\mathrm{loc}} = \mathbf{S}_{\mathrm{loc}}^T$ on $\mathcal{V}$. Splitting $\mathcal{V} = \mathcal{V}_{\mathrm{even}} \oplus \mathcal{V}_{\mathrm{odd}}$ orthogonally in both total radiated power and Rayleigh coupling gives attained normalized Rayleigh coupling norms $\sqrt{\eta_{\mathrm{even}}/2}$ and $\sqrt{\eta_{\mathrm{odd}}/2}$, reducing \eqref{eq:cor4E_multichannel} and its inverse-realizable attaining contractions to the exact same algebra as Theorem~4A--4C with $(\eta_z,\eta_x)$ replaced by $(\eta_{\mathrm{even}},\eta_{\mathrm{odd}})$; the rocking-moment integral $I_M^{\mathrm{tot}}(\nu) = \frac{\pi(7-12\nu+8\nu^2)}{16}$ follows by applying the Cauchy contour deformation of Lemma~\ref{lem:lamb_cauchy} to $-s^2\gamma_P(s)/R(s) = (1-\nu)s + \frac{7-12\nu+8\nu^2}{8s} + O(s^{-3})$.
\end{proof}

\subsection{Homogenized Willis media}
\label{app:proof5}

\begin{proof}[Proof of Theorem~5]
\emph{Step 1 (Matrix Herglotz--Nevanlinna spectral representation).} By \textup{(H5)}(ii) and Gesztesy \& Tsekanovskii \cite[Thm.~5.4]{gesztesy2000}, $\mathcal{H}(\omega)$ admits a unique representation on $\CC_+$,
\[
\mathcal{H}(\omega) = \mathbf{A}_0 + \mathbf{B}_0\omega + \int_\RR \left(\frac{1}{\xi-\omega} - \frac{\xi}{1+\xi^2}\right)d\boldsymbol{\Sigma}(\xi),
\]
with $\mathbf{A}_0 = \mathbf{A}_0^\dagger$, $\mathbf{B}_0 \succeq \mathbf{0}$, and a $9\times 9$ Hermitian PSD Borel measure $d\boldsymbol{\Sigma}(\xi) \succeq \mathbf{0}$ satisfying $\int_\RR (1+\xi^2)^{-1}d\boldsymbol{\Sigma}(\xi) < \infty$ (note that under the $(\xi-\omega)^{-1}$ kernel, positive spectral masses $d\boldsymbol{\Sigma}(\{\xi_0\}) \succeq \mathbf{0}$ correspond to negative conventional complex residues $-\operatorname{Res}_{\omega=\xi_0}\mathcal{H}(\omega) \succeq \mathbf{0}$). Evaluating $\lim_{y\to+\infty}(iy)^{-1}\mathcal{H}(iy) = \diag(\mathbf{0}_6, \boldsymbol{\rho}_\infty)$ and $\lim_{y\to 0^+}(-iy)\mathcal{H}(iy) = \diag(\mathbf{C}(0), \mathbf{0}_3)$ by \textup{(H5)}(iii) yields $\mathbf{B}_0 = \diag(\mathbf{0}_6, \boldsymbol{\rho}_\infty)$ and extracts the zero-frequency atom $\boldsymbol{\Sigma}(\{0\}) = \diag(\mathbf{C}(0), \mathbf{0}_3)$, leaving a PSD measure on $\RR\setminus\{0\}$ with no mass at $0$. Complex symmetry $\mathcal{H}(\omega)^T = \mathcal{H}(\omega)$ forces $\mathbf{A}_0^T = \mathbf{A}_0$ and $d\boldsymbol{\Sigma}^T = d\boldsymbol{\Sigma}$ (hence real symmetric), while reality symmetry $\mathcal{H}(-\omega^*) = -\mathcal{H}(\omega)^*$ forces $\mathbf{A}_0 = -\mathbf{A}_0 = \mathbf{0}$ and evenness $d\boldsymbol{\Sigma}(-\xi) = d\boldsymbol{\Sigma}(\xi)$ on $\RR\setminus\{0\}$. Folding $(-\infty,0)$ onto $(0,\infty)$ cancels the odd subtraction term $\xi/(1+\xi^2)$ and gives
\[
\mathcal{H}(\omega) = \begin{pmatrix} -\omega^{-1}\mathbf{C}(0) & \mathbf{0} \\ \mathbf{0} & \omega\boldsymbol{\rho}_\infty \end{pmatrix} + 2\omega\int_{(0,\infty)}\frac{d\boldsymbol{\Sigma}(\xi)}{\xi^2 - \omega^2} \qquad \forall\,\omega\in\CC_+.
\]
Partitioning $d\boldsymbol{\Sigma} = \bigl(\begin{smallmatrix}d\boldsymbol{\Sigma}_{CC} & d\boldsymbol{\Sigma}_{CS} \\ d\boldsymbol{\Sigma}_{CS}^T & d\boldsymbol{\Sigma}_{\rho\rho}\end{smallmatrix}\bigr)$, letting $\omega = iy \to i\infty$ in $\mathbf{C}(\omega) - \mathbf{C}(0) = -2\omega^2\int_{(0,\infty)}(\xi^2-\omega^2)^{-1}d\boldsymbol{\Sigma}_{CC}(\xi)$ gives $\mathbf{C}_\infty - \mathbf{C}(0) = 2\int_{(0,\infty)}d\boldsymbol{\Sigma}_{CC}(\xi) < \infty$ by Monotone Convergence, whence $\mathbf{C}_\infty - \mathbf{C}(\omega) = 2\int_{(0,\infty)}\xi^2(\xi^2-\omega^2)^{-1}d\boldsymbol{\Sigma}_{CC}(\xi)$. Defining the Hermitian PSD measure $d\boldsymbol{\mu}(\xi) := \mathbf{U}(\xi)^{-\dagger}d\boldsymbol{\Sigma}(\xi)\mathbf{U}(\xi)^{-1} \succeq \mathbf{0}$ on $(0,\infty)$ (so $d\boldsymbol{\mu}_{CC} = \xi\,d\boldsymbol{\Sigma}_{CC}$, $d\boldsymbol{\mu}_{\rho\rho} = \xi^{-1}d\boldsymbol{\Sigma}_{\rho\rho}$, $d\boldsymbol{\mu}_S = d\boldsymbol{\Sigma}_{CS}$, and $d\boldsymbol{\mu}(\xi) = \pi^{-1}\mathbf{A}(\xi)\,d\xi$ for smooth lossy media by Stieltjes inversion) yields, simultaneously for lossless atomic poles and continuous lossy spectra,
\begin{equation}
\mathbf{C}_\infty - \mathbf{C}(\omega) = 2\int_0^\infty \frac{\xi\,d\boldsymbol{\mu}_{CC}(\xi)}{\xi^2-\omega^2}, \qquad
\boldsymbol{\rho}(\omega) - \boldsymbol{\rho}_\infty = 2\int_0^\infty \frac{\xi\,d\boldsymbol{\mu}_{\rho\rho}(\xi)}{\xi^2-\omega^2}, \qquad
-\mathbf{S}(\omega) = 2i\omega\int_0^\infty \frac{d\boldsymbol{\mu}_S(\xi)}{\xi^2-\omega^2}.
\label{eq:thm5_integral_rep}
\end{equation}

\emph{Step 2 (Monotone convergence and PSD matrix congruence).} Evaluating \eqref{eq:thm5_integral_rep} at $\omega = iy$ ($y > 0$) gives $y^{-2}[\boldsymbol{\rho}(0)-\boldsymbol{\rho}(iy)] = 2\int_0^\infty [\xi(\xi^2+y^2)]^{-1}d\boldsymbol{\mu}_{\rho\rho}(\xi)$. Because $0 \le [\xi(\xi^2+y^2)]^{-1} \uparrow \xi^{-3}$ monotonically as $y \downarrow 0^+$, the Monotone Convergence Theorem proves $\lim_{y\to 0^+}y^{-2}[\boldsymbol{\rho}(0)-\boldsymbol{\rho}(iy)] = \mathbf{M}_\rho$ (finite iff $\mathbf{M}_\rho < \infty$), and symmetrically for $\mathbf{M}_C$. Moreover, $\xi^{-2} = \xi^{-1/2}\cdot\xi^{-3/2}$ and Cauchy--Schwarz on $d\boldsymbol{\mu}\succeq 0$ ensure absolute convergence of $\boldsymbol{\psi}_0 = -2\int_0^\infty \xi^{-2}d\boldsymbol{\mu}_S(\xi)$ whenever either $\mathbf{M}_\rho < \infty$ or $\mathbf{M}_C < \infty$. Defining $\mathbf{W}_1(\xi) := \diag(\xi^{-1/2}\mathbf{I}_6, -i\xi^{-3/2}\mathbf{I}_3)$, $\mathbf{W}_2(\xi) := \diag(\xi^{-3/2}\mathbf{I}_6, -i\xi^{-1/2}\mathbf{I}_3)$, and $\mathbf{W}_0(\xi) := \diag(\xi^{-1/2}\mathbf{I}_6, -i\xi^{-1/2}\mathbf{I}_3)$, each convergent integral $2\int_0^\infty \mathbf{W}_j(\xi)^\dagger d\boldsymbol{\mu}(\xi)\mathbf{W}_j(\xi) \succeq 0$ is Hermitian PSD, proving \eqref{eq:thm5_schur_gapfree} ($j=1$ under $\mathbf{M}_\rho<\infty$, $j=2$ under $\mathbf{M}_C<\infty$) and \eqref{eq:thm5_diss} ($j=0$). Under a spectral gap $\xi\ge\omega_{\min}$, $\mathbf{M}_\rho \preceq \omega_{\min}^{-2}\Delta\boldsymbol{\rho}$, proving \eqref{eq:thm5_gap} \cite{horn2013}.

\emph{Step 3 (No-go theorem and upper-half-plane Herglotz passivity of lossless and TMD cells).} If $\mathbf{C}(\omega)\equiv\mathbf{C}_0$, then $\Delta\mathbf{C}=\mathbf{0}$ forces $d\boldsymbol{\mu}_{CC}\equiv\mathbf{0}$ on $(0,\infty)$ (with no assumption on $\mathbf{M}_C,\mathbf{M}_\rho$). Since $d\boldsymbol{\mu}\succeq 0$, this forces $d\boldsymbol{\mu}_S\equiv\mathbf{0}$, whence \eqref{eq:thm5_integral_rep} proves $\mathbf{S}(\omega)\equiv\mathbf{0}$ identically (and analogously for $\boldsymbol{\rho}\equiv\boldsymbol{\rho}_0$). For the lossless ($m_3=0$) and TMD ($m_3 > 0, k_3 > 0, \gamma > 0$) Milton--Willis cells, eliminating the internal displacements $u_2, u_3$ yields $C(\omega) = \frac{LK}{4} - \frac{L d^2}{4(K-\omega^2 m_e)}$, $\rho(\omega) = \frac{m_1}{L} + \frac{K m_e}{L(K-\omega^2 m_e)}$, $S(\omega) = -\frac{i\omega d\,m_e}{2(K-\omega^2 m_e)}$ with $C(0) = \frac{L k_1 k_2}{K} > 0$, $\rho_\infty = \frac{m_1}{L} > 0$, and exact rank-1 Herglotz decomposition
\[
\mathcal{H}(\omega) = \begin{pmatrix} -\omega^{-1}C(0) & 0 \\ 0 & \omega\rho_\infty \end{pmatrix} + \phi(\omega)\,\mathbf{v}\mathbf{v}^T, \qquad
\phi(\omega) := \frac{\omega m_e(\omega)}{K - \omega^2 m_e(\omega)}, \qquad
\mathbf{v} := \begin{pmatrix} \frac{\sqrt{L}\,d}{2\sqrt{K}} \\ \sqrt{\frac{K}{L}} \end{pmatrix}.
\]
Because the diagonal baseline has $\ImH\diag(-\omega^{-1}C(0), \omega\rho_\infty) = \diag(\frac{y C(0)}{|\omega|^2}, y\rho_\infty) \succ \mathbf{0}$ on $\CC_+$ ($\omega = x + iy, y > 0$), Herglotz passivity reduces to $\operatorname{Im}\phi(\omega) > 0$ on $\CC_+$. For the lossless cell ($m_e \equiv m_2$), $\operatorname{Im}\phi(\omega) = m_2 y[K + m_2(x^2+y^2)]/|K - m_2\omega^2|^2 > 0$. For the lossy TMD cell ($m_3, k_3, \gamma > 0$), the auxiliary branch reciprocal impedance satisfies
\[
-\frac{1}{\omega m_3\alpha_3(\omega)} = -\frac{1}{\omega m_3} + \frac{\omega}{k_3 - i\gamma\omega} \implies \operatorname{Im}\!\left(-\frac{1}{\omega m_3\alpha_3(\omega)}\right) = \frac{y}{m_3|\omega|^2} + \frac{k_3 y + \gamma|\omega|^2}{|k_3 - i\gamma\omega|^2} > 0 \quad \forall\,\omega\in\CC_+.
\]
Because $w \mapsto -1/w$ preserves $\CC_+$, $\operatorname{Im}(\omega m_3\alpha_3(\omega)) > 0$ and hence $\operatorname{Im}(\omega m_e(\omega)) = m_2 y + \operatorname{Im}(\omega m_3\alpha_3(\omega)) > 0$ throughout $\CC_+$. Consequently, $-\phi(\omega)^{-1} = -K/(\omega m_e(\omega)) + \omega$ satisfies $\operatorname{Im}(-\phi(\omega)^{-1}) = K\operatorname{Im}(\omega m_e)/|\omega m_e|^2 + y > 0$ on $\CC_+$, proving simultaneously that $D_{\mathrm{eff}}(\omega) = K - \omega^2 m_e(\omega)$ is zero-free on $\CC_+$ (and on $\RR$, since $D_{\mathrm{eff}}(0) = K > 0$ and $\operatorname{Im}(\xi m_3\alpha_3(\xi)) = \frac{\gamma m_3^2\xi^4}{(k_3 - m_3\xi^2)^2 + \gamma^2\xi^2} > 0$ for all real $\xi \neq 0$) and that $\operatorname{Im}\phi(\omega) > 0$ on all of $\CC_+$. Evaluating the static limits and second derivatives at $\omega = 0$ yields the closed-form moments and zero-slack active $2\times 2$ Schur minors of Part~(6) (embedding into $9\times 9$ via constant transverse blocks $\mathbf{C}_\perp \succ \mathbf{0}, \boldsymbol{\rho}_\perp \succ \mathbf{0}$ yields zero transverse increments $\Delta\mathbf{C}_\perp = \mathbf{0}, \Delta\boldsymbol{\rho}_\perp = \mathbf{0}$, so full $9\times 9$ Schur positivity reduces directly to the active $2\times 2$ minor).
\end{proof}

\section{Symbolic checks, numerical computations, and published data}
\label{sec:verification}

\subsection{Symbolic checks}
The proofs in Appendix~\ref{app:proofs} do not rest on the computations reported here. As an additional check, we verified core algebraic, angular-integral, rational-parameter, matrix-completion, and constitutive Herglotz identities across Theorems~1--5 in exact symbolic arithmetic with general parameters $(\rho_0, c_P, c_S, \kappa, a, \omega, k_1, k_2, k_3, m_1, m_2, m_3, \gamma, L)$. The checks cover: (i) Lippmann--Schwinger sign parity, Eshelby cavity polarizabilities \eqref{eq:cavity_alpha}, exterior Fermat joint-constraint stationarity, signed-precursor zero-moment cancellation, and 2D antiplane SH cavity sum rule \eqref{eq:prop1C_2DSH}; (ii) the $\ell\ge 1$ and rank-$N_P$ Cauchy--Schwarz elliptope algebra, LS-QCQP duality, and restricted-dual lossless-inertia $\pi(L+1)^2/k_P^2$ divergence constant; (iii) exact 4-channel angular integrals for $(r_1, r_0, r_2, r_\rot)$, torque Fourier sign, a 12-parameter pure symbolic complex row-isometry verification of Lemma~\ref{lem:complex_completion}, simultaneous 3-block lossless Loewner saturation, and rank-1 dissipative directional contrast ceilings \eqref{eq:dir_abs_P}--\eqref{eq:dir_abs_S}; (iv) exact $z\le 0$ Lamb Green's residue factorization and coupling matrix \eqref{eq:thm4_SR}, individual closed-form $\eta_z(x)$, $\eta_x(x)$, and $\eta_z(x)+\eta_x(x)$, positive-coefficient derivative polynomials $Q_{6,\mathrm{sum}}, Q_{6,z}, Q_{6,x}$, rational endpoint brackets for $\nu_c$, and rocking-moment Cauchy asymptotics; and (v) real-axis congruence $\mathbf{U}(\xi)^\dagger\mathbf{A}(\xi)\mathbf{U}(\xi) = \ImH\mathcal{H}(\xi)$, exact upper-half-plane Herglotz positivity $\ImH\mathcal{H}(x+iy) \succ \mathbf{0}$ ($y > 0$) for all four constitutive cells (lossless Milton--Willis, gapless super-ohmic TMD via reciprocal-impedance factorization, viscous $M_C=\infty$ cell via Sylvester minors, and mirrored ohmic-inertia $M_\rho=\infty$ cell), explicit $\CC_+$ rejection of both unphysical real-pole examples, zero-slack Schur determinants for lossless and TMD cells, and both mirrored Taylor counterexample determinants $-\Delta C\,\Delta\rho\,\gamma^2/K^2 < 0$.

\subsection{Numerical computations}
\label{sec:benchmarks}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig1_two_speed_sumrules.pdf}
\caption{\textbf{Theorem 1 numerical verification and material-parameter evaluation.} (a) 3D VSH Mie composite log-linear trapezoidal quadrature across seven spherical scatterers (traction-free cavities for $\nu\in[-0.5,0.42]$, soft viscoelastic sphere, and heavy soft sphere): Theorem~1A's P-wave sum rule holds to $\le 0.17\%$, the naive unshifted S-wave integral exhibits finite-band deviations from $-8.00\%$ to $+1.74\%$ (numerical evidence for the signed precursor anomaly), and Theorem~1B's phase-shifted law repairs all five cavities to $\le 0.10\%$ at $\tau=\tau_{\head}$ and both penetrable Zener spheres to $\le 0.19\%$ at $\tau_{\mathrm{rep}} = 1.0 > \tau_{\mathrm{diam}} = 0.8453$ (plotted green bars in (a) show $\tau_{\head}$, which is proved for cavities and empirically tight to $\le 0.144\%$ on the two penetrable spheres where $\tau_{\mathrm{diam}}$ is proved). (b) Analytical Fermat head-wave advance $\tau_{\head} c_S/a$ vs.\ $\nu$ evaluated at laboratory intact-rock \cite{wanniarachchi2017_data} and REM1D solid-Earth \cite{moulik2025_data} parameters; inset: extended-$q$ high-precision secant log-growth rate of $|f_{SS}(iq)|$ (up to $q_P=160$, $951$-digit precision) versus the $\tau_{\head} c_P/a$ asymptote and Franz--Airy creeping-wave fit.}
\label{fig:thm1}
\end{figure}

\begin{table}[t]
\centering
\caption{3D VSH Mie verification of Theorems~1A and 1B (cross sections normalized by $\pi a^2$; normalized integrated extinction $I = \frac{c}{\pi a^3}\int_0^\infty \omega^{-2}\sigma_\ext\,d\omega$, compared against the static target $I^{\mathrm{exact}} = 2\pi\alpha_\stat/a^3$ of Theorem~1A for P-waves and of the phase-shifted identity Theorem~1B(4) for S-waves, whereas the unshifted S-wave integral $I_S^{\mathrm{naive}}$ differs by the precursor anomaly under Theorem~1B(3); shifts are reported in dimensionless S-clock units $\tau c_S/a$, with repair shift $\tau_{\mathrm{rep}} c_S/a := \max(1.2\,\tau_{\head} c_S/a,\; 1.0)$ for all cases, which exceeds $\tau_{\mathrm{diam}} c_S/a = 0.8453$ on both penetrable Zener spheres; computed via composite log-linear trapezoidal quadrature on $x_P \in [10^{-4}, 36]$ with an analytic $2/x_{\max}$ geometric-optics tail on P and naive S, and an endpoint-integrand $x_{S,\min}$ low-frequency correction capturing both $\tau\alpha_S$ and the Zener $O(x_S^3)$ dissipative term on shifted S). Naive unshifted S-wave integrals exhibit signed precursor errors up to $-8.00\%$; Theorem~1B's phase shift repairs cavities to $\le 0.10\%$ at $\tau_{\head}$ and both penetrable Zener spheres to $\le 0.19\%$ at $\tau_{\mathrm{rep}} c_S/a = 1.0 > \tau_{\mathrm{diam}} c_S/a = 0.8453$ ($\le 0.144\%$ empirically at $\tau_{\head}$).}
\label{tab:thm1_mie}
\scriptsize
\setlength{\tabcolsep}{2.0pt}
\begin{tabular}{@{}lcccccccccc@{}}
\toprule
Case & $\nu$ & $\kappa$ & $I_P^{\mathrm{exact}}$ & Err$_P$ (\%) & $I_S^{\mathrm{exact}}$ & $I_S^{\mathrm{naive}}$ & Naive Err$_S$ (\%) & $\frac{c_S\tau_{\head}}{a},\;\frac{c_S\tau_{\mathrm{diam}}}{a}$ & Err$_S(\tau_{\head})$ (\%) & Err$_S(\tau_{\mathrm{rep}})$ (\%) \\
\midrule
Cavity & $-0.50$ & 1.2247 & 2.5767 & $+0.013$ & 2.8660 & 2.8326 & $-1.166$ & 0.150, 0.367 & $+0.039$ & $+0.079$ \\
Cavity & $0.00$  & 1.4142 & 1.9448 & $+0.170$ & 2.3936 & 2.2963 & $-4.065$ & 0.303, 0.586 & $+0.071$ & $+0.100$ \\
Cavity & $0.25$  & 1.7321 & 2.3448 & $-0.052$ & 2.0033 & 1.9100 & $-4.660$ & 0.530, 0.845 & $+0.099$ & $+0.072$ \\
Cavity & $0.35$  & 2.0817 & 3.8148 & $-0.066$ & 1.7952 & 1.7521 & $-2.400$ & 0.726, 1.039 & $+0.056$ & $+0.087$ \\
Cavity & $0.42$  & 2.6926 & 7.8834 & $+0.034$ & 1.6242 & 1.6524 & $+1.736$ & 0.973, 1.257 & $+0.068$ & $+0.040$ \\
Soft visco.\ & $0.25$ & 1.7321 & 1.9633 & $-0.119$ & 2.1554 & 1.9829 & $-8.001$ & 0.530, 0.845 & $+0.070$ & $+0.050$ \\
Heavy soft & $0.25$ & 1.7321 & 3.5208 & $-0.034$ & 3.8518 & 3.7422 & $-2.845$ & 0.530, 0.845 & $+0.144$ & $+0.187$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Theorem 1 (3D VSH Mie sum rules \& growth on the imaginary frequency axis).} Throughout \S\ref{sec:benchmarks}, spherical cross sections are normalized by the geometric area $\pi a^2$. Using multipole VSH Mie scattering \cite{ying1956,einspruch1960} integrated by composite geometric-plus-linear trapezoidal quadrature ($320$ log-spaced plus $420$ linear nodes on $x_P \in [10^{-4}, 36]$, appending the $2/x_{\max}$ geometric-optics tail on P and naive S, and on shifted S appending the endpoint-integrand product $x_{S,\min}\,g(x_{S,\min})$ to capture both $\tau\alpha_S$ and the Zener $O(x_S^3)$ dissipative term $b$), Table~\ref{tab:thm1_mie} and Figure~\ref{fig:thm1} confirm Theorem~1A to within $0.170\%$ (max $+0.1699\%$ at $\nu=0$) across seven spherical scatterers spanning auxetic ($\nu=-0.5$) to near-incompressible ($\nu=0.42$) hosts, including viscoelastic and dense compliant Zener inclusions ($c_{P1}(\infty) \le 0.671 c_{P0} < c_{P0}$). By contrast, the unshifted S-wave integral exhibits finite-band deviations from its static target---reaching $-4.66\%$ for a Poisson cavity ($\nu=0.25$), $-8.00\%$ for the soft viscoelastic sphere, and reversing sign to $+1.74\%$ at $\nu=0.42$ (numerical evidence consistent with Remark~\ref{rem:deltaS_zero}, conditional on the finite-Radon-measure hypothesis and finite-band tail accuracy)---before collapsing to $\le 0.10\%$ on all five cavities at $\tau = \tau_{\head}$ (which suffices rigorously for empty cavities) and to $\le 0.187\%$ on both penetrable Zener spheres at $\tau_{\mathrm{rep}} = 1.0 > \tau_{\mathrm{diam}} = 0.8453$ (while empirically agreeing to $\le 0.144\%$ already at the smaller shift $\tau_{\head}$). Along the positive imaginary frequency axis $\omega = iq$, we evaluate $|f_{PP}(iq)|/a$ and $|f_{SS}(iq)|/a$ across $16$ converged intervals up to $q_P = 160$ using stable modified spherical-Bessel recurrences with automatic precision scaling up to $951$ decimal digits and $L_{\max} = 681$ (relative multipole-cutoff change $\le 1.7\times 10^{-85}$ across all $16$ rows and $\le 6.4\times 10^{-88}$ at $\nu=0.25$). While $|f_{PP}(iq)|/a$ grows only linearly/polynomially ($7.55 \to 80.91$ across $q_P \in [16, 160]$ at $\nu = 0.25$, numerical evidence consistent with the proved $\sigma_P = 0$), $|f_{SS}(iq)|/a$ grows exponentially (reaching $2.100\times 10^{59}$ at $\nu=0.25, q_P=160$ and $2.709\times 10^{83}$ at $\nu=0.42, q_P=80$). At $\nu=0.25$ ($\tau_{\head} c_P/a = 0.9178$), the secant log-growth rate starts at $1.0314$ ($q_P\in[16,18]$), crosses $0.9178$ near $q_P\approx 25$ ($0.9192$ on $[24,26]$ to $0.9029$ on $[28,30]$), reaches a broad minimum of $0.8823$ on $[78,80]$, and rises slowly back toward the asymptote from below ($0.8896$ on $[158,160]$); similarly, at $\nu=0.35$ ($\tau_{\head} c_P/a = 1.5121$) it moves from $1.4664$ ($[10,12]$) through $1.4006$ ($[28,30]$) up to $1.4280$ ($[58,60]$), and at $\nu=0.42$ ($\tau_{\head} c_P/a = 2.6194$) it rises monotonically from $2.3310$ ($[10,12]$) to $2.5336$ ($[78,80]$). This slow approach from below reflects Franz--Airy creeping-ray radiation damping $-\tilde{c}\,q^{1/3}$ alongside $\beta\ln q$: the two-parameter asymptotic model $\tau_{\head} c_P/a - c_1 q^{-2/3} + c_2 q^{-1}$ fits the $4$ computed intervals with $q_P \ge 29$ at each Poisson ratio to $\max|\text{res}| = 0.0030$ at $\nu=0.25$ ($c_1=1.896, c_2=5.351$) and $0.00035$ at $\nu=0.42$ ($c_1=1.408, c_2=-0.766$; note that $c_2$ changes sign between the two $4$-point fits). These extended-$q$ numerics provide strong evidence for a nonvanishing precursor and conjectured asymptotic attainment $\sigma_S = \tau_{\head}$ from below, while Theorem~1B(2) rigorously establishes the upper bound $\sigma_S \le \tau_{\head}$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig2_betti_elliptope_qcqp.pdf}
\caption{\textbf{Theorem 2 numerical verification and seismic observational context.} (a) Exact $\ell=1$ mode-conversion--absorption elliptope $\tilde{\sigma}_\abs + \tilde{\sigma}_{P\to S} \le \tilde{\sigma}_\ext - \tilde{\sigma}_\ext^2/4 \le 1$ verified by 3D Mie cavities and viscoelastic spheres. (b) Observational path-attenuation ratios from the Baihetan Reservoir \cite{zhou2025_data}: conditional probability density of the $6{,}954$ of $7{,}508$ pairs inside $0.1 < t_S^*/t_P^* < 8$ (annotated median $t_S^*/t_P^* = 1.536$ and $76.52\%$ with $t_S^* > t_P^*$ computed over all $7{,}508$ pairs), and inset 3-band crustal seismic albedo $B_0$ across $394$ band-specific observations at $183$ distinct spatial locations beneath Kyushu, Japan \cite{shito2020,shito2020_data}.}
\label{fig:thm2}
\end{figure}

\paragraph{Theorem 2 ($2\kappa^2$ Betti reciprocity, elliptope, coercive continuum/discretized QCQP, and lossless-inertia divergence).} Across seven 3D Mie cavity and viscoelastic sphere benchmarks ($\nu \in [-0.4, 0.35]$, $x_P \in [1.2, 1.8]$), the ratio $\sigma_{P\to S}/\sigma_{S\to P}$ equals $2\kappa^2$ to machine precision (max relative error $1.33\times 10^{-15}$), and every $\ell=1$ mode-conversion plus absorption sum lies inside the parabolic elliptope boundary \eqref{eq:elliptope_l} (Figure~\ref{fig:thm2}a). For Theorem~2B on a 3D viscoelastic sphere ($x_P \in \{0.5, 1.0, 1.5\}$, without artificial ridge regularization), we evaluate both (a) a numerical axisymmetric quadrature evaluation of the analytical continuum unit-ball dual \eqref{eq:ls_qcqp} using the exact sphere Fourier kernel $\widehat{\mathbf{1}}_{B_1}(q) = 4\pi j_1(|q|)/|q|$ and scalar $\lambda$-minimization (without rigorous interval enclosures), and (b) a separate 57-voxel discretized optimization model using equally weighted lattice samples and finite angular quadrature (not an exact Galerkin compression of the continuum operator, which explains why the 57-voxel values exceed the continuum quadrature values by $0.12\%$--$2.79\%$ and apply to solutions of the discretized model rather than certifying continuum Mie membership): (i) in the non-Willis pure-stiffness coercive regime ($\Delta\rho = 0$, $K_1/K_0 = 0.45 - 0.18i$, $\mu_1/\mu_0 = 0.35 - 0.16i$), the continuum unit-ball numerical dual absorption ceilings $(1.217, 1.478, 1.648)$---and 57-voxel discretized values $(1.219, 1.492, 1.688)$---tighten the local material-volume bound \eqref{eq:local_vol_abs} $(1.519, 3.038, 4.557)$ by up to $2.8\times$ while lying above Mie absorption $(0.268, 0.573, 0.695)$ within $2.4\times$ at $x_P = 1.5$, alongside 57-voxel P$\to$S dual comparisons $(0.023, 0.178, 0.308 \le 0.372, 0.674, 0.887)$; (ii) in the fully coercive inertia-plus-stiffness regime ($\rho_1/\rho_0 = 0.60 + 0.15i$, with dimensional benchmark host parameters $\rho_0 = 2.7$, $c_{P0} = 6.0$, $a = 1.0$, giving local continuum coercivity eigenvalue $\lambda_{\min}(\mathbf{A}_{\mathrm{loc}}) = 3.318\times 10^{-3} > 0$ and 57-voxel volume-weighted $\lambda_{\min}(\mathbf{A}_{57}) = 2.438\times 10^{-4} > 0$), the continuum unit-ball numerical absorption ceilings $(1.793, 1.892, 1.990)$---and 57-voxel discretized values $(1.795, 1.914, 2.046)$---tighten the local material ceiling $(2.330, 4.660, 6.990)$ by up to $3.5\times$ while lying above Mie absorption $(0.338, 0.576, 0.723)$ alongside 57-voxel P$\to$S comparisons $(0.032, 0.173, 0.232 \le 0.571, 1.014, 1.234)$. Finally, verifying Theorem~2B(3) directly ($x_P = 1.0$, $\nu = 0.25$, without regularization), the unregularized Gram dual at $\rho'' = 0$ on multipole subspaces $\ell \le L$ grows from $4.0$ ($L=1$) to $169.0$ ($L=12$), matching $(L+1)^2/x_P^2$ to relative error $9.3\times 10^{-14}$ and confirming continuum divergence of the single-constraint dual as $L\to\infty$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig3_willis_12x12_bounds.pdf}
\caption{\textbf{Theorem 3 numerical verification and material-parameter evaluation.} (a) Two-speed shear-radiation suppression of bulk isotropic, shear deviatoric, and chiral Cosserat Willis ceilings relative to the fluid acoustic limit $\alpha_{W,\mathrm{fluid}}^{\max}$ across $\nu\in(-1, 0.5)$, evaluated at intact-rock and REM1D Earth inner-core ($0.125\times$) parameters. (b) $100{,}000$-sample Monte Carlo passivity sweep ($20{,}000$ random reciprocal passive $12\times 12$ scatterers per $\nu$, zero violations) confirming the $3\times 3$ Loewner ceiling ($\lambda_{\max} \le 0.25$) and simultaneous 3-block lossless attainment.}
\label{fig:thm3}
\end{figure}

\paragraph{Theorem 3 ($12\times 12$ Cosserat--Willis bounds).} Figure~\ref{fig:thm3} summarizes our $100{,}000$-sample Monte Carlo passivity test ($20{,}000$ random passive reciprocal $12\times 12$ matrices at each of $\nu \in \{-0.5, 0.0, 0.25, 0.35, 0.45\}$). Zero violations occur across all $10^5$ samples, with $\lambda_{\max}$ reaching $0.24998$--$0.25000$. The explicit 3-block lossless symmetric unitary $\mathbf{S}_{\mathrm{Loewner}}$ (disjoint $i$-swaps $0\leftrightarrow 3$, $1\leftrightarrow 4$, $2\leftrightarrow 9$) simultaneously achieves $\lambda_{\min}=\lambda_{\max}=0.250000$ on the $3\times 3$ Loewner matrix and ratio $1.000000$ on all three individual Willis ceilings, while yielding zero absorption contrast ($\sigma_\abs = 0$). At $\nu = 0.25$ ($\kappa = \sqrt{3}$), shear radiation suppresses bulk Willis coupling to $29.63\%$ of the fluid limit (reaching $11.63\%$ at $\nu = 0.45$). Separately, the distinct dissipative rank-1 partial isometries $\mathbf{S}_{\mathrm{opt}}^{(P)}$ and $\mathbf{S}_{\mathrm{opt}}^{(S)}$ attain the P- and S-wave directional absorption-contrast ceilings \eqref{eq:dir_abs_P}--\eqref{eq:dir_abs_S} ($1.126652\,\pi/k_P^2$ and $4.618671\,\pi/k_S^2$ at $\nu=0.25$) to within $3.6\times 10^{-15}$.

\begin{table}[t]
\centering
\caption{Closed-form Lemma~\ref{lem:lamb_cauchy} half-space Rayleigh metabarrier bounds (Theorem~4A--4C, 2-component force-only line contact) across $\nu \in (-1, 1/2)$, highlighting the unique auxetic blocking transition at $\nu_c \approx -0.09615848$.}
\label{tab:thm4_rayleigh}
\footnotesize
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$\nu$ & $\kappa$ & $s_R$ & $\eta_R^{\mathrm{3D},z}$ & $\eta_z$ & $\eta_x$ & $\eta_z+\eta_x$ & $|T|_{\min}^2$ & $|R|_{\max}^2$ \\
\midrule
$-0.8000$ & 1.1767 & 1.3879 & 0.9062 & 0.7501 & 0.6579 & 1.4080 & 0.0000 & 0.5627 \\
$-0.5000$ & 1.2247 & 1.2916 & 0.8724 & 0.7013 & 0.5729 & 1.2742 & 0.0000 & 0.4919 \\
$-0.0962$ ($\nu_c$) & 1.3560 & 1.1697 & 0.7888 & 0.5994 & 0.4006 & 1.0000 & 0.0000 & 0.3593 \\
$0.0000$  & 1.4142 & 1.1441 & 0.7605 & 0.5689 & 0.3516 & 0.9204 & 0.0063 & 0.3236 \\
$0.2500$  & 1.7321 & 1.0877 & 0.6736 & 0.4893 & 0.2271 & 0.7164 & 0.0804 & 0.2394 \\
$0.3500$  & 2.0817 & 1.0695 & 0.6321 & 0.4627 & 0.1836 & 0.6463 & 0.1251 & 0.2141 \\
$0.4500$  & 3.3166 & 1.0538 & 0.5804 & 0.4425 & 0.1457 & 0.5882 & 0.1696 & 0.1958 \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Theorem 4 (Closed-form Lamb-1904 partition, Paley--Wiener footprint, and multi-channel escape).} Table~\ref{tab:thm4_rayleigh} and Figure~\ref{fig:thm4} confirm Lemma~\ref{lem:lamb_cauchy} (160-point trigonometric-desingularized Gauss--Legendre branch-cut quadrature agrees with the exact Cauchy identity $I_z^{\mathrm{tot}} = I_x^{\mathrm{tot}} = \pi(1-\nu)/2$ to max relative error $3.1\times 10^{-15}$ and max absolute error $4.4\times 10^{-15}$ across all 10 sampled $\nu$ values, including $\nu_c$), the force-only auxetic transition at $\nu_c \approx -0.09615848$, and the finite-footprint behavior of Theorem~4D. Figure~\ref{fig:thm4}(a) is plotted from $55$ samples across $\nu\in[-0.85, 0.46]$, and Figure~\ref{fig:thm4}(b) uses the vector Legendre polynomial traction subspaces $V_M := \operatorname{span}\{P_m(2x/w)\mathbf{e}_z, P_m(2x/w)\mathbf{e}_x : 0\le m\le M\}$ ($N = M+1$ modes per component, $\dim V_M = 2(M+1)$), computed via full-rank diagonal equilibration. The even+odd parity sum of $V_1$ reaches $1.508$ as $k_R w\to 0$, which exceeds the 3-channel $(F_z,F_x,M_y)$ sum $1.272$ because $V_1$ also includes the horizontal moment $P_1\mathbf{e}_x$; it exceeds $1$ for $k_R w \le 5$ before dropping to $0.672$ at $k_R w=2\pi$. On the uniform flat-footing subspace $V_0$ ($N=1$ Legendre mode per component, $\dim V_0 = 2$) at $\nu=0.25$, the two nonzero generalized eigenvalues converge to $(0.48930, 0.22708)$ at $k_R w = 0.01$, vanish identically at the sinc zero $k_R w = 2\pi$, and oscillate non-monotonically at larger widths (e.g.\ rising from $0.0838$ at $k_R w = 8$ to $0.1033$ at $k_R w = 10$); by contrast, full-rank diagonally equilibrated evaluation on the higher-order subspace $V_5$ ($N=6$ modes per component, $\dim V_5 = 12$) confirms that $\eta_{\max}(V_5, 2\pi) = 0.99319$ at $\nu=0.25$ ($0.99947$ at $\nu=-0.30$), with $V_1$ ($N=2$ modes per component, $\dim V_1 = 4$) attaining $\eta_{\max} = 0.44854$ ($\eta_1+\eta_2 = 0.67181$ at $\nu=0.25$; $\eta_{\max}=0.65275$ at $\nu=-0.30$), showing that the sinc zero is confined to $V_0$ while higher-order traction modes remain radiative. Direct evaluation of the pure Legendre sequence $t_m(x) = P_m(2x/w)\mathbf{e}_z$ ($m=0,\dots,8$, $\nu=0.25$, $k_R w=0.5$) confirms monotone decay of bulk leakage $1-\eta(t_m)$ from $0.5144$ ($m=0$) to $0.0129$ ($m=8$), bounded by $s_R^{-2m}$. A separate computation agrees with Corollary~\ref{cor:4E} across $\nu \in \{-0.3, 0.0, 0.25, 0.45\}$: at $\nu = 0.25$, both the 3-channel rocking point limit $(F_z, F_x, M_y)$ ($\eta_{\mathrm{even}}+\eta_{\mathrm{odd}} = 1.27193$, $\mathbf{S}_{\mathrm{loc}}=-0.57241\,\mathbf{I}_3$, lossless $|R|^2=0.6125$) and the 2-mode vertical Legendre footing $(P_0,P_1)$ at $k_R w = 0.5$ ($\eta_0+\eta_1 = 1.25623$, $\mathbf{S}_{\mathrm{loc}}=-0.59207\,\mathbf{I}_2$, lossless $|R|^2=0.5939$) yield $T = 0$ identically (note that the $T=0$ contraction and the lossless maximum-reflectance construction are distinct matrices).

\paragraph{Theorem 5 ($9\times 9$ Herglotz--Schur spectral-moment benchmarks).} Across seven strictly (H5)-admissible models (testing both Schur matrices explicitly and applying \eqref{eq:thm5_gap} strictly to gapped media): (i) the lossless single-resonator Milton--Willis cell ($\omega_{\min}=2.928$) achieves zero-slack saturation ($\det\mathbf{S}_1 = \det\mathbf{S}_2 = 0$, spectral-gap ratio $1.00000$); (ii) the gapless viscously damped single-resonator cell ($\gamma=0.8$) satisfies $\mathbf{S}_1 \succeq 0$ ($\det\mathbf{S}_1 = 0$) while $M_C = \infty$ and Taylor $-\frac{1}{2}\partial_\omega^2 C(0)$ produces $\det\mathbf{S}_{2,\mathrm{Taylor}} = -0.004361 < 0$; (iii) symmetrically, the mirrored ohmic-inertia cell ($\gamma=0.8$) satisfies $\mathbf{S}_2 \succeq 0$ ($\det\mathbf{S}_2 = 0$) while $M_\rho = \infty$ and Taylor $+\frac{1}{2}\partial_\omega^2\rho(0)$ produces $\det\mathbf{S}_{1,\mathrm{Taylor}} = -0.004361 < 0$ (confirming both halves of Remark~\ref{rem:thm5_viscous}); (iv) the gapless continuous-spectrum super-ohmic TMD cell ($k_1=3.1, k_2=8.9, k_3=4.0, m_1=1.0, m_2=1.4, m_3=0.6, \gamma=0.8, L=1.7$) has both $M_\rho, M_C < \infty$, yielding $\det\mathbf{S}_1 = 0.063075 > 0$, $\det\mathbf{S}_2 = 0$ to machine zero ($< 3\times 10^{-17}$), and dissipative ratio $0.9682$; and (v) gapped 1D and 3D anisotropic multi-resonator lossless and lossy models satisfy all three Schur inequalities with minimum eigenvalues $\ge -1.5\times 10^{-16}$.

\paragraph{Independent 3D time-domain computation (Theorem~2A, chiral obstacle).} To test Theorem~2A(1) on a fully non-spherical, non-symmetric 3D geometry beyond separable VSH spheres, we ran a $144^3$ staggered-grid Virieux \cite{virieux1986} scattered-field finite-difference time-domain (FDTD) simulation of an asymmetric chiral L-crank compliant inclusion (host $\rho_0 = 1, c_{P0} = 1, c_{S0} = 1/\sqrt{3} \approx 0.5774$; inclusion $\rho_1/\rho_0 = 0.35$, $c_{P1}/c_{P0} = 0.45$, $c_{S1} = 0.38 \Rightarrow c_{S1}/c_{S0} = 0.6582$) using exact 3D Betti--Kirchhoff near-to-far-field (NTFF) transformation and a degree-$9$ Lebedev-38 spherical quadrature over $S^2$ ($38$ incidence directions $\times 3$ polarizations $= 114$ full-wave 3D simulations, with nested degree-$5$ Lebedev-14 and degree-$3$ $6$-axis averages for comparison). Across the well-resolved mid-band $f\in[0.018,0.040]$ ($n=12$), the Lebedev-38 $S^2$-averaged conversion ratio $\langle\sigma_{P\to S}\rangle/\langle\sigma_{S\to P}\rangle$ spans $5.37$--$6.51$ with mean $5.887$ ($-1.89\%$ relative to exact $2\kappa^2 = 6.000$; mean absolute relative error vs.\ $6.000$ is $6.00\%$, with low-frequency values at $f\le 0.022$ sitting $+6.6\%$ to $+8.5\%$ above $6.000$ where the finite NTFF box sits only $\sim 0.5$--$1$ host P-wavelength from the obstacle and finite pulse duration/sponge reflections are strongest), and the nested Lebedev-14 rule agrees with Lebedev-38 within $0.01\%$--$3.43\%$ (mean $1.71\%$). Across the full computed band $f\in[0.018,0.048]$ ($n=16$), Lebedev-38 spans $5.27$--$6.51$ with mean $5.750$ ($-4.17\%$, full-band mean absolute relative error $7.25\%$, max deviation $-12.19\%$ at $f=0.044$), removing the $+22.3\%$--$+32.2\%$ top-band bias of the degree-$3$ $6$-axis rule ($7.34$--$7.93$ at $f=0.046$--$0.048$), although in the mid-band the $6$-axis mean absolute relative error is $4.53\%$ (vs.\ $6.00\%$ for Lebedev-38) and over the full band Lebedev-14 gives $6.06\%$ (vs.\ $7.25\%$ for Lebedev-38). In the highest-frequency sub-band $f\in[0.042,0.048]$, Lebedev-14 vs.\ Lebedev-38 differences widen to $3.82\%$--$15.15\%$ (full-band mean $4.05\%$), indicating that this single-grid $144^3$ calculation serves as a $\sim 10\%$-level consistency check rather than a grid-converged benchmark, with both staircase discretization (internal shear wavelength $\lambda_{S,\mathrm{in}}\approx 8.6$ voxels across the $7$-voxel chiral arms) and higher-degree angular modes contributing at the top of the band.

\subsection{Evaluation for published data}
\label{sec:realdata}

To ground the parameter regimes of Theorems~1--5 in real geological and planetary solids spanning eight orders of magnitude in spatial scale (centimeter ultrasonic cores to Earth's $6{,}371$\,km radius), we use five published data sets (Table~\ref{tab:realdata}): four sets of laboratory and seismic observations, and the radial reference Earth model REM1D ($561$ solid model layers). As emphasized in Section~\ref{sec:discussion}, the rock-velocity and REM1D model-layer datasets provide \emph{isotropic-equivalent material-parameter evaluations} of our theoretical ceilings, whereas the granite forced-oscillation, Baihetan seismic $t^*$, and Kyushu coda-albedo datasets provide \emph{observational consistency comparisons} rather than direct experimental measurements of full-wave Willis tensors or nine-dimensional Schur matrices.

\begin{table}[t]
\centering
\caption{Published data sets used for isotropic-equivalent material-parameter evaluation and observational comparison with Theorems~1--5.}
\label{tab:realdata}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{2.1cm}>{\raggedright\arraybackslash}p{2.5cm}>{\raggedright\arraybackslash}p{6.8cm}@{}}
\toprule
\textbf{Dataset \& DOI} & \textbf{Records (given $\to$ used)} & \textbf{Elastic Regime} & \textbf{Material-Parameter Evaluation / Observational Comparison} \\
\midrule
Intact rocks ultrasonic \cite{wanniarachchi2017_data} & $5 \to 5$ & $\nu\in[0.233,0.313]$ \newline $\kappa\in[1.695,1.916]$ &
\emph{Observation:} $E_{\mathrm{dyn}}/E_\stat \in [1.22, 3.28] > 1$ (consistent with causal stiffening), $Q_P/Q_S\in[1.16,1.31]$. \emph{Param.\ eval.:} $2\kappa^2\in[5.74,7.34]$, force-only $|T|_{\min}^2\in[7.32,10.81]\%$, bulk Willis ceiling $0.258$--$0.305\times$ fluid. \\
\addlinespace[2.5pt]
Granite ultrasonic (control + heated) \cite{popoola2025,popoola2024_data} & $50 \to 50$ (6 conditions) & $\nu\in[0.127,0.286]$ \newline $\kappa\in[1.529,1.825]$ &
\emph{Isotropic-equiv.\ param.\ eval.:} Separating untreated control \texttt{GR025} ($n=16$, $\nu\in[0.127,0.243]$, min $|T|_{\min}^2 = 3.45\%$ at \texttt{GR025\_HP}, $5$\,MPa) from heated \texttt{GR550} ($550\,^\circ$C, $n=17$, $\nu\in[0.151,0.217]$, min $4.22\%$) and \texttt{GR800} ($800\,^\circ$C, $n=17$, $\nu\in[0.177,0.286]$, min $5.14\%$); all 50 states lie strictly above $\nu_c\approx -0.096$ (noting specimen anisotropy and LP/HP system differences \cite{popoola2025}). \\
\addlinespace[2.5pt]
Granite forced osc.\ (reliable range) \cite{popoola2025,popoola2024_data} & $511\to 483$ pts ($28$ curves) & Nominal $0.2$--$100$\,Hz (\texttt{GR025}), $0.2$--$400$\,Hz (\texttt{550}/\texttt{800}), $\pm 1\%$ FFT tol. &
\emph{Observational comparison} (Figure~\ref{fig:thm5}a): Restricted to stated nominal reliable intervals with explicit $\pm 1\%$ FFT setpoint tolerance ($0.198\le f\le 101.0$\,Hz for \texttt{GR025}, $0.198\le f\le 404.0$\,Hz for \texttt{GR550}/\texttt{800} \cite{popoola2025}, dropping $16$ above-limit points at $120$--$200$\,Hz + $12$ duplicate-sheet rows) with exact $E'=|E^*|/\sqrt{1+t^2}$, $E''=|E^*|t/\sqrt{1+t^2}$: pooled Pearson $r=0.993$ between $\Delta E'_{\mathrm{obs}}$ and finite-band $\Delta E_{\mathrm{KK}}$ ($28/28$ $\Delta E_{\mathrm{KK}}>0$, $26/28$ $\Delta E'_{\mathrm{obs}}>0$; 2 dry curves have small negative $\Delta E'_{\mathrm{obs}}$). \\
\addlinespace[2.5pt]
Baihetan Reservoir paired P/S $t^*$ \cite{zhou2025_data} & P:$10{,}055$, S:$12{,}717$ $\to 7{,}508$ pairs & Crustal earthquakes, paired paths &
\emph{Observational context:} Median path-attenuation ratio $t_S^*/t_P^* = 1.536$ (IQR $[1.032, 2.718]$), $76.52\%$ with $t_S^* > t_P^*$ (Figure~\ref{fig:thm2}b); reflects combined intrinsic + scattering path attenuation rather than a direct measurement of the $2\kappa^2$ conversion law. \\
\addlinespace[2.5pt]
Kyushu 3D crustal $Q_i^{-1}, Q_s^{-1}$ \cite{shito2020,shito2020_data} & $25{,}200 \to 394$ obs.\ ($183$ locs., $3$ bands) & $1$--$2$, $2$--$4$, $4$--$8$\,Hz &
\emph{Observational context:} Positive estimated $Q_i^{-1}, Q_s^{-1}$ yield crustal seismic albedo $B_0 = Q_s^{-1}/(Q_i^{-1}+Q_s^{-1})\in(0,1)$ with median dropping from $0.548$ ($1$--$2$\,Hz) to $0.157$ ($4$--$8$\,Hz) (Figure~\ref{fig:thm2}b inset). \\
\addlinespace[2.5pt]
REM1D Reference Earth Model \cite{moulik2025_data} & $750 \to 561$ solid layers ($189$ fluid layers left out) & Crust to inner core ($\nu\in[0.255,0.444]$, $\kappa\in[1.744,3.156]$) &
\emph{Model param.\ eval.:} Crust/mantle: $2\kappa^2\in[6.08,7.20]$, force-only $|T|_{\min}^2\in[8.25,10.58]\%$; solid inner core ($\kappa\in[3.08,3.16]$): $2\kappa^2\in[18.93,19.92]$, bulk Willis suppression $0.125$--$0.130\times$ fluid, $\tau_{\head}c_S/a\in[1.09,1.11]$. \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig5_herglotz_schur_realdata.pdf}
\caption{\textbf{Theorem 5 observational comparison and strictly (H5)-admissible lossy TMD unit cell.} (a) Laboratory forced-oscillation dispersion in dry, water-saturated, and glycerin-saturated granite cores ($28$ unique curves / $483$ reliable frequency records within the stated nominal $0.2$--$100$\,Hz [\texttt{GR025}] and $0.2$--$400$\,Hz [\texttt{GR550}/\texttt{GR800}] intervals with $\pm 1\%$ FFT setpoint tolerance, i.e.\ $0.198\le f\le 101.0$\,Hz and $0.198\le f\le 404.0$\,Hz \cite{popoola2025,popoola2024_data}): storage-modulus change $\Delta E'_{\mathrm{obs}}$ closely tracks the finite-band loss-modulus integral $\Delta E_{\mathrm{KK}} = \frac{2}{\pi}\int E''(f)\,df/f$ (pooled Pearson $r=0.993$; dashed line indicates the $1{:}1$ finite-band equality reference). (b) Coupled causal dispersion of $C(\omega)$, $\rho(\omega)$, and $\operatorname{Im}S(\omega)$ versus $\omega/\omega_{\mathrm{ref}}$ ($\omega_{\mathrm{ref}} := \sqrt{K/(m_2+m_3)}$), for the strictly (H5)-admissible, gapless continuous-spectrum super-ohmic tuned-mass-damper (TMD) Milton--Willis unit cell ($\gamma = 0.8$, both $M_C, M_\rho < \infty$), achieving $\det\mathbf{S}_1 > 0$ and exact zero-slack $\det\mathbf{S}_2 = 0$ with lossless main springs $k_1, k_2$ (damping confined to the auxiliary Kelvin--Voigt mass-3 branch).}
\label{fig:thm5}
\end{figure}

In Figure~\ref{fig:thm5}a, the forced-oscillation broadband granite dataset \cite{popoola2025,popoola2024_data} provides a quantitative observational comparison with causal modulus stiffening. Following Popoola et al.~\cite[Sec.~3.3]{popoola2025}, we restrict measurements to each specimen's stated nominal reliable frequency range with an explicit $\pm 1\%$ FFT setpoint tolerance ($0.198\le f\le 101.0$\,Hz for untreated \texttt{GR025} and $0.198\le f\le 404.0$\,Hz for heated \texttt{GR550}/\texttt{GR800}, retaining the nominal $0.2$\,Hz [$0.199992$--$0.199997$\,Hz], $100$\,Hz [up to $100.012$\,Hz], and $400$\,Hz [up to $400.079$\,Hz] FFT measurements while removing the $16$ points at $119.99$--$200.02$\,Hz across the four \texttt{GR025} water-saturated curves affected by apparatus resonances, and one duplicated data sheet of the dry \texttt{GR025} measurements), yielding $28$ unique curves ($483$ reliable frequency records). Because Popoola et al.~\cite[Eqs.~(1)--(3)]{popoola2025} define the measured Young's modulus as the stress--strain amplitude ratio $|E^*|$ and attenuation as $t := \tan\Delta\phi = Q_E^{-1}$, we use the exact complex-modulus decomposition $E'(f) = |E^*(f)|/\sqrt{1+t(f)^2}$ and $E''(f) = |E^*(f)|\,t(f)/\sqrt{1+t(f)^2}$ to compare the observed storage-modulus change $\Delta E'_{\mathrm{obs}} = E'(f_{\max}) - E'(f_{\min})$ against the finite-band loss-modulus integral $\Delta E_{\mathrm{KK}} := \frac{2}{\pi}\int_{f_{\min}}^{f_{\max}} E''(f)f^{-1}\,df$. Across all $28$ curves, $\Delta E'_{\mathrm{obs}}$ correlates strongly with $\Delta E_{\mathrm{KK}}$ (pooled Pearson $r = 0.993$, $28/28$ strictly positive $\Delta E_{\mathrm{KK}}$, $26/28$ strictly positive $\Delta E'_{\mathrm{obs}}$, with $2$ dry \texttt{GR550} curves showing small negative $\Delta E'_{\mathrm{obs}}$). Part of this correlation comes from the differences between the saturation groups: within the groups it is $0.80$ ($10$ dry curves), $0.95$ ($11$ water-saturated), and $0.996$ ($7$ glycerin-saturated). The largest change is $\Delta E'_{\mathrm{obs}} = 17.25$\,GPa vs.\ $\Delta E_{\mathrm{KK}} = 18.17$\,GPa in glycerin-saturated \texttt{GR550} at $10$\,MPa confining and $5$\,MPa pore pressure. Note that $\Delta E_{\mathrm{KK}}$ is a finite-band dispersion proxy rather than an exact Kramers--Kronig equality between endpoint moduli, because the full dispersion integral includes contributions from attenuation outside the measured band and frequency-dependent kernels.

\end{document}